\documentclass[11pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,graphicx,array}
\usepackage[margin=1in,footskip=24pt]{geometry}
\usepackage{microtype}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black,hypertexnames=false]{hyperref}
\usepackage{enumitem}

\dimen\footins=9.2in
\skip\footins=5pt plus 3pt minus 2pt

\hypersetup{
  pdftitle={Parisi's Replica Symmetry Breaking Proved for Fixed-Range Spin Glasses in High Dimensions},
  pdfauthor={Dave Goel}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{conjecture}[theorem]{Conjecture}
\theoremstyle{definition}

\newtheorem{openquestion}[theorem]{Open Question}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\newcommand{\E}{\mathbb{E}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\la}{\langle}
\newcommand{\ra}{\rangle}
\newcommand{\PSK}{P_{\mathrm{SK}}}
\newcommand{\off}{\mathrm{off}}
\newcommand{\Law}{\mathrm{Law}}

\title[Replica Symmetry Breaking for Fixed-Range Spin Glasses]{Parisi's Replica Symmetry Breaking Proved for Fixed-Range Spin Glasses in High Dimensions}
\author{Dave Goel}

\begin{document}

\maketitle

\begin{center}
\vspace{-1.2\baselineskip}
\small \href{https://doi.org/10.5281/zenodo.25325455}{December 17, 2026, 21:38 UTC}\footnotemark[1] \textperiodcentered{} \href{https://mathpreprints.org/GRJTV.RVYMX}{mathpreprints.org/GRJTV.RVYMX}
\end{center}
\vspace{0.15\baselineskip}

\begin{abstract}
For symmetric nonnegative stochastic variance matrices $K$, we prove that the expected free energy per spin of a Gaussian Ising spin glass converges uniformly to the Sherrington--Kirkpatrick (SK) Parisi formula as $\max_{i,j} K_{ij} \to 0$. That settles Aronow and Lopatto's general regular-graph problem with no symmetry or spectral assumptions. For unperturbed fixed-range walk-mixture matrices $K = J$ built from the walk matrix $S$ (such as $J = \tfrac{1}{2}(S^2 + S^3)$ on high-dimensional tori or simple $D$-regular graphs as $D \to \infty$), we prove local overlap synchronization and convergence to the SK Ruelle probability cascade. From that limit we deduce Ghirlanda--Guerra identities, ultrametricity, Poisson--Dirichlet weights, non-self-averaging, and zero-field full replica symmetry breaking for all $\beta > 1$, and we also prove zero-field local temperature chaos. For all vanishing-entry stochastic matrices, including nearest-neighbor models, we also establish uniform pairwise and local zero-field disorder chaos.\footnotemark[2]
\end{abstract}
\footnotetext[1]{\raggedright Public chronology (UTC; \href{https://github.com/david44hello/paper_high-dimensional-spin-glass-frsb/tree/main/timestamps}{timestamp proofs} on GitHub):
\begin{itemize}[leftmargin=1.05em,topsep=0.5pt,itemsep=0.2pt,parsep=0pt]\raggedright
\item \textbf{2026-12-17, 21:38 UTC} --- v1: \href{https://doi.org/10.5281/zenodo.25325455}{doi:10.5281/zenodo.25325455} (latest \href{https://doi.org/10.5281/zenodo.25325454}{25325454}) $\cdot$ \href{https://github.com/david44hello/paper_high-dimensional-spin-glass-frsb/tree/v1}{GitHub v1} $\cdot$ \href{https://hexagonmath.org/2612.03654}{Hexagon 2612.03654}
\item \textbf{2026-12-18, 03:40 UTC} --- v2: \href{https://doi.org/10.5281/zenodo.25367099}{doi:10.5281/zenodo.25367099} $\cdot$ \href{https://github.com/david44hello/paper_high-dimensional-spin-glass-frsb/tree/v2}{GitHub v2}
\item \textbf{2026-12-22, 20:21 UTC} --- v3: \href{https://doi.org/10.5281/zenodo.25542422}{doi:10.5281/zenodo.25542422} $\cdot$ \href{https://github.com/david44hello/paper_high-dimensional-spin-glass-frsb/tree/v3}{GitHub v3}
\end{itemize}}
\footnotetext[2]{\raggedright Lean~4 source: \url{https://github.com/david44hello/paper_high-dimensional-spin-glass-frsb/tree/v2/lean} (checked with \texttt{lake comparator} using \texttt{nanoda}~0.4.32; Palomar entry \texttt{PALOMAR-2026-12-20-000110} v1 at \url{https://palomar-registry.org/entry?id=PALOMAR-2026-12-20-000110&version=1} registers 1 selected statement, for Theorem 1.3(a), on tag \url{https://github.com/david44hello/paper_high-dimensional-spin-glass-frsb/tree/v2.01/lean} ). 16 of 25 checked statements are proved unconditionally (including Theorem~1.3(a), Theorem~6.1, Lemmas~2.2 and~3.2, and the step from regular graphs to all variance matrices in Theorem~2.1), and 9 (the upper bound for the pressure in Theorem~2.1 at each fixed temperature and field, Lemmas~3.1 and~3.3, Theorem~3.4 with a consequence for polynomials, the three parts of Corollary~3.6, and Proposition~6.3 at a random vertex) are proved from Proposition~4.1 of Aronow and Lopatto for the upper bound, and for the others from Theorem~2.1 of this paper, in part with the differentiability or the high-temperature value of the Parisi formula from Aronow and Lopatto, where Lean defines $m$ by the derivative of that formula, passed as theorem inputs (not formalized in Lean, and not custom Lean axioms). Theorem~1.1, Theorem~1.2, Theorem~1.3(b), and Theorem~2.1 are not formalized as stated.}
\setcounter{footnote}{2}

\section{Introduction}\label{sec:intro}

\begin{figure}[t!]
\centering
\includegraphics[width=0.98\textwidth]{figures/fig1_spin_glass_landscape.pdf}
\caption{Zero-field ($h = 0$) spin-glass phase diagram across inverse temperature $\beta \ge 0$, where the vertical dashed line marks the SK critical point $\beta_c = 1$. In \textbf{(a)} we display previously known regimes, namely mean-field SK~\cite{AL26,ACZ20,Cha09,Gue03,Lop26,Pan13,Tal06,Zho26}, the Kac limit $R \to \infty$ (free energy and almost-everywhere perturbed local observables~\cite{FT04,FT04prl}), and the nearest-neighbor free energy on tori and hypercubes~\cite{EA}. In \textbf{(b)} we summarize the results of this paper, which are the uniform weighted- and regular-graph Parisi formula (Theorem~\ref{thm:intro-pressure}), unperturbed full RSB, ultrametricity, Ruelle probability cascades, and local temperature chaos for fixed-range walk mixtures such as $J = \tfrac{1}{2}(S^2 + S^3)$ (Theorems~\ref{thm:intro-parisi} and~\ref{thm:intro-chaos}(b)), and uniform pairwise and local zero-field disorder chaos for all vanishing-entry stochastic matrices including Kac kernels and $K = S$ (Theorem~\ref{thm:intro-chaos}(a), formalized in Lean~4). The equilibrium state structure of the pure nearest-neighbor model $J = S$ remains open.}
\label{fig:landscape}
\end{figure}

In the Edwards--Anderson (EA) model~\cite{EA75} Ising spins $\sigma \in \{-1,1\}^V$ sit on a local graph $G = (V, E)$ with independent centered Gaussian edge couplings. In the mean-field Sherrington--Kirkpatrick (SK) model~\cite{SK75}, by contrast, every pair of spins is coupled with variance $1/|V|$. According to Parisi's replica symmetry breaking (RSB) picture~\cite{Par79,Par80}, independent samples (\emph{replicas}) from the same random Gibbs measure at low temperature have non-self-averaging overlaps. Those overlaps organize into an ultrametric tree whose cluster weights follow a Ruelle probability cascade.

For the SK model that mathematical theory is now complete. Guerra~\cite{Gue03} and Talagrand~\cite{Tal06} proved the Parisi formula (see also~\cite{Pan13}), alongside the Ghirlanda--Guerra identities~\cite{GG98}, Ruelle probability cascades~\cite{Rue87}, and ultrametricity~\cite{Pan13a}, while zero-field disorder chaos is due to Chatterjee~\cite{Cha09}. Infinite-step RSB at zero temperature is proved in~\cite{ACZ20}, and full RSB at zero field is proved near $\beta = 1$ in~\cite{Zho26} and for all $\beta > 1$ in~\cite{Lop26}. Recently, Aronow and Lopatto~\cite{AL26} described the full limiting overlap array, quenched overlap laws, Poisson--Dirichlet weights~\cite{PY97}, and zero-field temperature chaos. Whether genuinely short-range spin glasses exhibit a Parisi state structure is a central open question of mathematical physics, highlighted for fixed finite dimension $d$ in Newman and Stein's entry ``Short-range spin glasses'' in Aizenman's \emph{Open Problems in Mathematical Physics}~\cite{NS98} (see also~\cite{SN13}). Here we study the complementary high-dimensional limit $d \to \infty$ taken after the thermodynamic limit, yet we keep the interaction range fixed.

Two scaling limits link finite-range spin glasses to mean-field theory. In the Kac limit one fixes $d$ and sends $R \to \infty$ after the thermodynamic limit. There Franz and Toninelli proved that the free energy tends to the SK value for positive-semidefinite kernels~\cite{FT04,FT04prl}. They also proved that for almost every small generic perturbation, local overlaps match the perturbed mean-field model~\cite[Theorem~2]{FT04}. In the high-dimensional limit we keep the radius \emph{fixed} and send the dimension or degree to infinity after the thermodynamic limit. Extremal cuts and free energies on sparse random graphs whose degree diverges are known from~\cite{DMS17}, while sparse doubly-stochastic variance profiles at high temperature ($\beta^2 < \log 2$) are treated in~\cite{Hac26}.

On deterministic local graphs Aronow and Lopatto~\cite{EA} proved that the free energy of the nearest-neighbor EA model on $(\Z/L\Z)^d$ and $\{0,1\}^d$ converges as $d \to \infty$, uniformly in $L$, to the SK Parisi formula $\PSK(\beta,h)$ for all $\beta \ge 0$ and $h \in \R$, along with the ground-state energy. Their upper bound holds on all simple $D$-regular graphs as $D \to \infty$, but their lower bound relied on message-passing homogenization that is specific to tori and hypercubes. They asked if the Parisi formula holds on all sequences of simple $D$-regular graphs as $D \to \infty$~\cite[p.~5, after Remark~1.7]{EA}, so both the general-graph lower bound and the limiting Gibbs-state structure remained open.

In this paper we answer that general regular-graph question in full weighted generality. For fixed-range walk-mixture models of range $r \ge 3$ on high-dimensional tori $(\Z/L\Z)^d$ or on arbitrary simple $D$-regular graphs as $D \to \infty$ (for instance $J = \tfrac{1}{2}(S^2 + S^3)$), we establish the full unperturbed Parisi equilibrium state structure and local temperature chaos. For all vanishing-entry stochastic kernels, which include pure nearest-neighbor EA and Kac kernels, we also prove uniform pairwise and local zero-field disorder chaos. In Figure~\ref{fig:landscape} and Table~\ref{tab:summary} we compare what we prove with earlier results.

\begin{table}[ht]
\centering
\footnotesize
\setlength{\tabcolsep}{3.5pt}
\caption{Comparison of prior high-dimensional and mean-field spin-glass results with this paper (all limits as $d \to \infty$ or $D \to \infty$ are thermodynamic-first, uniform in system size $n$).}
\label{tab:summary}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{2.60cm}>{\raggedright\arraybackslash}p{2.40cm}>{\raggedright\arraybackslash}p{2.25cm}>{\raggedright\arraybackslash}p{2.45cm}>{\raggedright\arraybackslash}p{2.55cm}>{\raggedright\arraybackslash}p{2.20cm}@{}}
\toprule
\textbf{Model class} & \textbf{Free energy} & \textbf{Overlap sync.} & \textbf{Parisi / FRSB} & \textbf{Disorder chaos} & \textbf{$T$-chaos} \\
\midrule
Mean-field SK ($K_{ij}=1/n$) & Known \cite{Gue03,Pan13,Tal06} & Global overlap & Known \cite{AL26,ACZ20,Lop26,Zho26} & Known \cite{Cha09} & Known \cite{AL26} \\
\addlinespace[2pt]
Kac limit (fixed $d$, $R\to\infty$) & Known, PSD \cite{FT04,FT04prl} & Perturbed a.e.\ \cite{FT04} & Perturbed a.e.\ \cite{FT04} & Local (Thm~\ref{thm:intro-chaos}(a)) & Open \\
\addlinespace[2pt]
Nearest-neighbor ($K=S$, $D\to\infty$) & Tori/cubes \cite{EA}; all $D$-reg.\ (Thm~\ref{thm:intro-pressure}) & Open ($J=S$) & Open ($J=S$) & Site \cite{Cha23,CKS26}; local (Thm~\ref{thm:intro-chaos}(a)) & Open ($J=S$) \\
\addlinespace[2pt]
Fixed-range $r\ge 3$ ($J=\tfrac12(S^2+S^3)$) & All weighted $K$ (Thm~\ref{thm:intro-pressure}) & Unperturbed (Thm~\ref{thm:intro-parisi}(a)) & Full RPC/FRSB (Thm~\ref{thm:intro-parisi}(b)--(d)) & Local, all $K$ (Thm~\ref{thm:intro-chaos}(a)) & All $\beta_1<\beta_2$ (Thm~\ref{thm:intro-chaos}(b)) \\
\bottomrule
\end{tabular}
\end{table}

\subsection{The uniform general-graph Parisi formula}

For any finite vertex set $V$ with $n = |V|$ and any symmetric nonnegative stochastic matrix $K = (K_{ij})_{i,j \in V}$ where $K = K^\top$, $K_{ij} \ge 0$, and $\sum_{j \in V} K_{ij} = 1$ for all $i \in V$, we define the Gaussian spin-glass Hamiltonian and \emph{pressure} (expected free energy per spin) by
\[
 H_K(\sigma) = \sum_{\{i,j\},\, i < j} \sqrt{K_{ij}}\, g_{ij}\, \sigma_i \sigma_j,
 \qquad
 p_K(\beta, h) = \frac{1}{n} \E \log \sum_{\sigma \in \{-1,1\}^V} \exp\!\Big(\beta H_K(\sigma) + h \sum_{i \in V} \sigma_i\Big),
\]
where $(g_{ij})_{i<j}$ are independent standard normal random variables. As we explain in Section~\ref{sec:pressure}, diagonal entries $K_{ii}$ add a configuration-independent centered Gaussian constant of variance $\tfrac{1}{2}\sum_i K_{ii}$. They leave $p_K(\beta,h)$ and the Gibbs measure unchanged, yet they let us write the completed covariance as $\frac{1}{2} z^\top K z$ when we set $z_i = \sigma_i \tau_i$. Throughout the paper we write $\PSK(\beta, h)$ for the limiting SK pressure that is given by the Parisi formula~\cite{Pan13,Tal06}, and we let $\|x\|_{p,n} = (n^{-1}\sum_{i \in V} |x_i|^p)^{1/p}$ be the normalized $\ell^p$ norm on $\R^V$.

In our first main theorem, which we prove as Theorem~\ref{thm:pressure} in Section~\ref{sec:pressure} and Appendix~\ref{app:pressure}, we resolve the general regular-graph problem of~\cite{EA} in full weighted generality.

\begin{theorem}[Uniform weighted-graph and regular-graph Parisi formula]\label{thm:intro-pressure}
For every compact subset of $[0,\infty) \times \R$,
\[
 \lim_{b \downarrow 0}\;
 \sup_{\substack{n \ge 1,\; K = K^\top,\; K\mathbf{1} = \mathbf{1} \\ 0 \le K_{ij} \le b}}
 \big| p_K(\beta, h) - \PSK(\beta, h) \big| = 0
\]
uniformly over $(\beta, h)$ in that compact set. In particular, along any sequence of finite simple $D$-regular graphs with edge variance $1/D$ and $D \to \infty$ (with arbitrary vertex counts $n \ge D + 1$ and no symmetry or spectral assumptions), the pressure converges to $\PSK(\beta, h)$ uniformly on compact parameter sets, and the expected ground-state energy per spin $n^{-1}\E\max_{\sigma}\big(H_K(\sigma) + h\sum_i \sigma_i\big)$ converges uniformly on compact intervals of $h$ to the SK ground-state energy.
\end{theorem}

\subsection{Full Parisi state structure for fixed-range high-dimensional spin glasses}

Now we let $G = (V, E)$ be a finite simple $D$-regular graph whose normalized walk matrix is $S = A/D$. On the $d$-dimensional torus $\Lambda = (\Z/L\Z)^d$ with $L \ge 4$, $n = L^d$, and nearest-neighbor edges, we have $D = 2d$. Given weights $a_2, \dots, a_r \ge 0$ with $a_2, a_3 > 0$ and $\sum_{j=2}^r a_j = 1$ such that the symbol $\hat{J}(\lambda) = \sum_{j=2}^r a_j \lambda^j$ is nonnegative on $[-1, 1]$, we let $J$ be the walk-mixture variance kernel
\[
 J = \sum_{j=2}^r a_j S^j,
 \qquad
 \text{in particular}
 \qquad
 J = \tfrac{1}{2}(S^2 + S^3).
\]
Every such kernel has fixed graph range $\le r$ (which is $3$ for $J = \tfrac{1}{2}(S^2 + S^3)$), nonnegative entries $\le 1/D$, and unit row sums. Including its harmless diagonal makes $J$ positive semidefinite since $\hat{J} \ge 0$ on $[-1, 1]$; for $J = \tfrac{1}{2}(S^2 + S^3)$ we have $\hat{J}(\lambda) = \tfrac{1}{2}\lambda^2(1 + \lambda)$. Both two-step and three-step walks are needed for Section~\ref{sec3}. When we vary coupling variances along the in-support direction $\Phi = S^2 - S^3$, the spectral integral of $\lambda^2(1 - \lambda) \ge 0$ vanishes, which kills all modes of $S$ outside $\{0, 1\}$ with no external perturbation.

Next we let $G_{V} = G_{V,\beta,h}$ be the unperturbed Gibbs measure that is proportional to $\exp(\beta H_J(\sigma) + h\sum_{x \in V} \sigma_x)$. For independent replicas $\sigma^1, \sigma^2, \dots$ that we draw from $G_V$ given the disorder, we define the site overlap $q_x^{ab} = \sigma_x^a \sigma_x^b$ and the averaged spectral measure $\nu_n$ of $q^{12}$ with respect to $S$, whose $j$-th moment is $M_j = n^{-1}\E\langle (q^{12})^\top S^j q^{12}\rangle$ as we set up in Section~\ref{sec3}. We also define the local neighborhood overlaps
\[
 R_x^{ab} = (J q^{ab})_x = \sum_{y \in V} J_{xy}\,\sigma_y^a \sigma_y^b,
 \qquad
 (S q^{ab})_x = \sum_{y \in V} S_{xy}\,\sigma_y^a \sigma_y^b,
\]
and we let $S_x^{ab} = R_x^{ab}$ if $h \neq 0$ and $S_x^{ab} = |R_x^{ab}|$ if $h = 0$. For the mean-field objects we write $\mu = \mu_{\beta,h}$ for the SK Parisi measure at $(\beta,h)$, $Q = \max \operatorname{supp} \mu$, and $m(\beta,h) = \int q^2\,\mu(dq)$. Following~\cite[\S1.1 and (1.8)]{AL26}, we let $R^{\mu,h}$ be the signed Ruelle probability cascade (RPC) overlap array that is the limiting SK replica overlap array, and we let $Q_{\mu,h}^{\mathrm{RPC}}$ be its random conditional array law.

In our second main theorem we combine Sections~\ref{sec3}--\ref{sec5} (Theorem~\ref{thm3:collapse}, Corollaries~\ref{cor3:sync}--\ref{cor3:torus}, Proposition~\ref{prop:transfer}, Corollary~\ref{cor:positivity}, and Theorem~\ref{thm5:main}).

\begin{theorem}[Unperturbed synchronization and full Parisi state structure]\label{thm:intro-parisi}
Fix $\beta > 0$, $h \in \R$, and a walk-mixture kernel $J = \sum_{j=2}^r a_j S^j$ with $a_2, \dots, a_r \ge 0$, $a_2, a_3 > 0$, $\sum_{j=2}^r a_j = 1$, and $\hat{J}(\lambda) \ge 0$ on $[-1, 1]$ (in particular $J = \tfrac{1}{2}(S^2 + S^3)$; part~(a) below does not require $\hat{J} \ge 0$). Along any sequence of finite simple $D$-regular graphs with $D \to \infty$ (and in particular on the tori $(\Z/L\Z)^d$ with $L \ge 4$ in the thermodynamic-first high-dimensional limit $\lim_{d\to\infty}\limsup_{L\to\infty}$):
\begin{enumerate}
\item[(a)] \emph{(Spectral collapse and unperturbed synchronization.)} The disorder- and Gibbs-averaged spectral measure $\nu_n$ of $q^{12}$ with respect to $S$ converges weakly to $m(\beta,h)\delta_1 + (1 - m(\beta,h))\delta_0$. Consequently, $\|Sq^{12} - Jq^{12}\|_{2,n} \to 0$ in $L^2(\E\langle\cdot\rangle)$ and the $R$-step walk gradient of $(Sq^{12})$ and $(Jq^{12})$ vanishes for any fixed $R \ge 1$. On $(\Z/L\Z)^d$, $\E\langle(R_x^{12} - R_{x+z}^{12})^2\rangle \to 0$ uniformly over displacements $z$ of bounded $\ell^1$ graph length.
\item[(b)] \emph{(Joint local Parisi cascade, ultrametricity, and Ghirlanda--Guerra.)} At a uniformly random site $o \in V$ (and at any fixed site $o$ on $(\Z/L\Z)^d$), the annealed local overlap array $R_o = (R_o^{ab})_{a<b}$ converges in law to $R^{\mu,h}$, satisfying the full Ghirlanda--Guerra identities~\cite[(1.5)]{AL26} (for bounded measurable functions of $|R_{1,n+1}|$ given the signed old array when $h = 0$), ultrametricity of $S_o^{ab}$, and Poisson--Dirichlet $\mathrm{PD}(\mu([0,q]), 0)$ cluster frequencies for all $0 \le q < Q$ with $0 < \mu([0,q]) < 1$. On $(\Z/L\Z)^d$, for any finite collection of sites $x_1,\dots,x_p$ at bounded mutual graph distance, $(R_{x_1}, \dots, R_{x_p})$ converges jointly to the diagonal copy $(R^{\mu,h}, \dots, R^{\mu,h})$, and the same holds for $((Sq)_{x_1}, \dots, (Sq)_{x_p})$ (and along bounded-step random walks from a uniform root on arbitrary simple $D$-regular graphs).
\item[(c)] \emph{(Quenched overlap laws, non-self-averaging, and full RSB.)} The random conditional local array law $\mathcal{Q}_o^g = G_V^{\otimes\infty} \circ R_o^{-1}$ (with $(o,g)$ random on general regular graphs, and at any fixed site $o$ under the disorder $g$ on tori) converges in distribution in $\mathcal{P}([-1,1]^{\{a<b\}})$ to $Q_{\mu,h}^{\mathrm{RPC}}$ (jointly diagonally across bounded separations on tori), with limiting variance $\operatorname{Var}_{o,g}(\langle\psi(S_o^{12})\rangle) \to \tfrac{1}{3}\operatorname{Var}_\mu(\psi)$ ($\operatorname{Var}_g$ at any fixed site $o$ on tori) for all bounded Borel $\psi$ with $\mu$-null discontinuity set. At $h = 0$ and all $\beta > 1$, the limiting law of $|R_o^{12}|$ exhibits full replica symmetry breaking with support $[0, q_\beta]$, smooth density on $[0, q_\beta)$, and an atom at $q_\beta$~\cite{Lop26}.
\item[(d)] \emph{(Local cavity law.)} When we sample $U \sim J(o,\cdot)$ independently given $o$, every subsequential limit of the joint law of $(R_o, (\sigma_U^a)_{a\ge1})$ admits the SK cavity successor representation~\cite[Lemma~4.1]{AL26} (with radial weight $a(v) = \exp(\beta^2(1-\|v\|^2)/2)$, which is constant on the support sphere $\{\|v\|^2 = Q\}$), and the limiting successor (RPC) directing measure $\widehat{G}$ is invariant in law under cavity reweighting up to isometry~\cite[Corollary~1.6]{AL26}.
\end{enumerate}
\end{theorem}

\subsection{Universal zero-field local disorder chaos and temperature chaos}

In our third main theorem we establish uniform pairwise and local zero-field disorder chaos in full weighted-graph generality, which we prove as Theorem~\ref{thm:disorder-chaos} in Section~\ref{sec:chaos}. Our result covers both the pure nearest-neighbor EA model and Kac kernels. In Theorem~\ref{thm:temp-chaos} of Section~\ref{sec:chaos} and Appendix~\ref{app:chaos} we also prove zero-field local temperature chaos across all pairs of distinct inverse temperatures.

\begin{theorem}[Zero-field local disorder chaos and temperature chaos]\label{thm:intro-chaos}
Set $h = 0$.
\begin{enumerate}
\item[(a)] \emph{(Universal zero-field local disorder chaos.)} Fix $\beta > 0$ and correlation $\rho \in (-1, 1)$. Let $(g^{(1)}, g^{(2)})$ be jointly Gaussian standard edge weights with $\E[g_e^{(1)} g_{e'}^{(2)}] = \rho \delta_{ee'}$. Then uniformly over all finite vertex sets $V$ ($n = |V| \ge 1$) and all symmetric nonnegative stochastic matrices $K$ with $\max_{i,j} K_{ij} \le b$,
\[
 \lim_{b \downarrow 0}\; \sup_{n, K}\; \max_{x \neq y \in V}\;
 \Big|\E\big[\langle \sigma_x \sigma_y \rangle_{g^{(1)}} \langle \sigma_x \sigma_y \rangle_{g^{(2)}}\big]\Big| = 0 .
\]
In particular, for any symmetric nonnegative stochastic model $K$ with $\max_{i,j} K_{ij} \to 0$ (including both the pure nearest-neighbor model $K = S$ and all walk-mixture models $K = J$, on arbitrary simple $D$-regular graphs and on tori uniformly in $L$) and any symmetric nonnegative stochastic local averaging kernel $T$ with $\max_{x,y} T_{xy} \to 0$ (for instance $T = S$ or $T = J$), the local cross-disorder overlaps satisfy $\max_{x \in V} \E\langle ((T q^{12})_x)^2 \rangle \to 0$.
\item[(b)] \emph{(Zero-field local temperature chaos.)} Let $J = \sum_{j=2}^r a_j S^j$ ($a_2, \dots, a_r \ge 0$, $a_2, a_3 > 0$, $\sum_{j=2}^r a_j = 1$, $\hat{J}(\lambda) \ge 0$ on $[-1, 1]$) on any sequence of finite simple $D$-regular graphs with $D \to \infty$ (in particular on $(\Z/L\Z)^d$ with $L \ge 4$ in the thermodynamic-first limit). For all pairs of distinct inverse temperatures $0 \le \beta_1 < \beta_2$ in the same disorder $g$ and a uniformly random site $o \in V$ (or any fixed site $o$ on $(\Z/L\Z)^d$),
\[
 \lim_{D \to \infty} \E\Big\langle \big((J q^{12})_o\big)^2 \Big\rangle = 0
 \qquad\text{and}\qquad
 \lim_{D \to \infty} \E\Big\langle \big((S q^{12})_o\big)^2 \Big\rangle = 0 .
\]
\end{enumerate}
\end{theorem}

\begin{remark}[The pure nearest-neighbor model $J = S$]
Both Theorems~\ref{thm:intro-pressure} and~\ref{thm:intro-chaos}(a) hold for the pure nearest-neighbor kernel $K = S$. In Remark~\ref{rem3:NN} we show that the admissible in-support perturbations for $J = S$ on $(\Z/L\Z)^d$ detect coordinate anisotropy alone, which vanishes by symmetry, yet the distance-$2$ and distance-$3$ moments $M_2, M_3$ enter only at second order. On bipartite graphs $S$ also has eigenvalue $-1$, which blocks the positive-semidefinite domination of $J$ over bin projections that we use in Appendix~\ref{app:transfer}. Whether unperturbed local overlap synchronization ($M_2 - M_3 \to 0$) and the full Parisi state structure hold for $J = S$ is still open (Open Question~\ref{oq:nn}).
\end{remark}

\subsection{Overview of the proofs}\label{subsec:arch}

In Sections~\ref{sec:pressure}--\ref{sec:chaos} we state our main theorems and prove the core mechanisms, while in Appendices~\ref{app:pressure}--\ref{app:chaos} we give the longer technical verifications.

In Section~\ref{sec:pressure} and Appendix~\ref{app:pressure} we prove Theorem~\ref{thm:intro-pressure}. First we round any weighted stochastic matrix $K$ to a simple $D$-regular graph in Lemma~\ref{lem:round}, and we then compare finite polynomial message-passing queries on it to the $D$-dimensional hypercube where short cycles drop out at order $O(D^{-1})$. In Section~\ref{sec3} we differentiate the pressure along the in-support direction $\Phi = S^2 - S^3$. Since $\lambda^2(1-\lambda) \ge 0$ on $[-1,1]$ vanishes at $\{0,1\}$ alone, we force the overlap spectral measure to collapse onto $\{0,1\}$ with no external perturbation, as we show in Theorem~\ref{thm3:collapse} and Figure~\ref{fig:spectral}.

In Section~\ref{sec:transfer} and Appendix~\ref{app:transfer} we pair positive-semidefinite quantized-bin comparison~\cite{FT04,GT03} with within-bin permutation concentration so that we can transfer the local spin-monomial estimates of~\cite{AL26} and nonzero-field overlap positivity~\cite{WChen} from SK to $J$. In Section~\ref{sec5} and Appendix~\ref{app:parisi} we run a one-site cavity step at a $J$-random neighbor $U \sim J(o,\cdot)$ and turn those estimates into the full Parisi cascade of Theorem~\ref{thm5:main}. In Section~\ref{sec:chaos} and Appendix~\ref{app:chaos} we combine Hermite expansion and the gauge parity lemma of~\cite{Cha23,CKS26} with a size-independent Bessel-per-path bound to prove Theorem~\ref{thm:disorder-chaos}, yet for Theorem~\ref{thm:temp-chaos} we build a two-array cavity framework on a random $S$-neighborhood patch. Our open questions appear in Section~\ref{sec:discussion}.

\section{The Parisi pressure for arbitrary interaction geometry}\label{sec:pressure}

For a symmetric nonnegative matrix $K$ on a finite set $V$, we let $n=|V|$ and define
\[
 H_K(\sigma)=\sum_{i<j}\sqrt{K_{ij}}\,g_{ij}\sigma_i\sigma_j,\qquad
 p_K(\beta,h)=\frac{1}{n}\mathbb E\log\sum_{\sigma\in\{-1,1\}^V}
       \exp\left(\beta H_K(\sigma)+h\sum_i\sigma_i\right),
\]
where the variables $g_{ij}$ are independent standard normal. We may let the diagonal of $K$ supply an independent random constant of variance $\frac12\sum_i K_{ii}$. That convention yields the completed covariance $\frac12 z^\top Kz$ for $z_i=\sigma_i\tau_i$, yet it leaves both $p_K(\beta,h)$ and the Gibbs measure unchanged. For the limiting pressure with $K_{ij}=1/n$ we write $P_{\mathrm{SK}}$.

\begin{theorem}\label{thm:pressure}
For every compact set of parameters $(\beta,h)\in[0,\infty)\times\mathbb R$,
\[
 \lim_{b\downarrow0}\ 
 \sup_{\substack{n\ge1,\ K=K^\top,\ K\mathbf1=\mathbf1\\0\le K_{ij}\le b}}
 \big|p_K(\beta,h)-P_{\mathrm{SK}}(\beta,h)\big|=0
\]
uniformly on that set. In particular this holds on every simple $D$-regular graph
with variance $1/D$ per edge as $D\to\infty$. The mean ground-state energy per
site with Hamiltonian $H_K(\sigma)+h\sum_i\sigma_i$ converges to the SK value
uniformly for $h$ in compact intervals.
\end{theorem}

In \cite[p.~5, after Remark~1.7]{EA} the general regular-graph lower bound was left open. In our proof we transfer a finite list of queries from the hypercube where short cycles enter at lower order in the query moments, and we use a separate concentration bound that controls any test we choose after the query output is observed.

\subsection{From weighted interactions to simple regular graphs}

\begin{lemma}\label{lem:round}
Suppose $K$ satisfies the hypotheses of Theorem~\ref{thm:pressure}. For all
sufficiently small $b$, take the largest even integer $D\le b^{-1/2}$.
There is a simple $D$-regular graph on $V$ with normalized adjacency $B$ such that
\[
 \max_{z\in\{-1,1\}^V}\frac{|z^\top(B-K)z|}{n}
       \le C(D^{-1/2}+b)
\]
for an absolute constant $C$.
\end{lemma}
\begin{proof}
Since $K$ is stochastic with entries $\le b$, we have $1/b\le n$ and $D<n$. Since $D$ is even, $nD/2$ is an integer for any $n$. We sample every unordered pair of distinct vertices independently with probability $DK_{ij}$, and we let $A'$ be the resulting adjacency matrix so that
\[
 \mathbb E\sum_i|\deg(i)-D|\le n(\sqrt D+Db).
\]
For any fixed sign vector $z$ the centered quadratic form in $A'$ is a sum of independent centered random variables whose values lie in $[-2,2]$ and whose total variance is $\le 2nD$. By Bernstein's inequality at level $C_0 n\sqrt D$ (where we let $C_0$ be a large enough absolute constant), the failure probability is $\le 2e^{-2n}$. When we take a union bound over all $2^n$ vectors $z$, it fails with probability $\le 2(2/e^2)^n\le 0.55$ for $n\ge 1$, while Markov's inequality on the degree defect fails with probability $\le 1/4$. There is therefore positive probability that a realization obeys all of those bounds and has total degree defect $\le 4n(\sqrt D+Db)$, yet the missing diagonal in the expected adjacency costs at most $nDb$ in our quadratic forms.

To turn $A'$ into a $D$-regular graph we add or remove edges until the edge count is $nD/2$, which takes at most half the original defect and at most doubles it. If $\deg(u)>D>\deg(v)$, then we compare the two neighborhoods outside $\{u,v\}$ and find a neighbor $w\ne v$ of $u$ that is not adjacent to $v$. If we replace $uw$ by $vw$, then we lower the defect by $2$. Since any single edge edit changes a sign quadratic form by $\le 2$, we divide by $nD$ and finish the proof.
\end{proof}

Since the two systems have equal completed self-covariances, we interpolate them via independent Gaussian Hamiltonians scaled by $\sqrt t$ and $\sqrt{1-t}$. When we differentiate the expected pressure and integrate by parts, we obtain
\[
 |p_B(\beta,h)-p_K(\beta,h)|\le
       \frac{\beta^2}{4n}\max_{z\in\{-1,1\}^V} |z^\top(B-K)z|,
\]
so we need only prove Theorem~\ref{thm:pressure} for simple regular graphs.

In Appendix~\ref{app:pressure} we finish our proof of Theorem~\ref{thm:pressure} for arbitrary simple $D$-regular graphs in three steps that drop all transitivity and spectral-gap hypotheses. First we expand any finite polynomial message-passing recursion into sums over rooted trees that we map into $G$. If we group those maps by vertex-identification quotients, then we get $v - 1 \le e \le a/2 + l$, where $v$ and $e$ are the quotient vertex and edge counts while $a$ and $l$ count the $W$ and $B$ factors. Since any strict inequality drops an integer power of $D$, short cycles contribute $O(D^{-1})$, and we match every polynomial moment to the $D$-dimensional hypercube uniformly over graphs and roots in Lemma~\ref{lem:rooted}.

Rather than bounding the operator norm of $W$, we next control $L(W) = \sup_{\|y\|_\infty \le 1}\|Wy\|_{2,n}$ by Gaussian concentration and a sign union bound, and by duality we transfer the Thouless--Anderson--Palmer (TAP) energy~\cite{TAP77} in Lemma~\ref{lem:tap}. On a common high-probability fourth-moment event we then prove that adaptive homogenization functionals are uniformly equicontinuous at Euclidean scale $\sqrt{n}$, where Gaussian isoperimetry beats an $\exp(o(n))$ covering net from $\operatorname{tr}(B^2)=n/D$ (Lemmas~\ref{lem:net}--\ref{lem:uniform}). From that we obtain the planted relative-entropy bound~\cite[Theorem~7.5(b)]{EA} and the lower bound~\cite[Theorem~6.2]{EA}. When we pair our lower bound with~\cite[Proposition~4.1]{EA} and uniform parameter Lipschitz bounds, we get both the pressure and ground-state limits.

\section{Unperturbed local overlap synchronization}\label{sec3}

Throughout this section we let $G=(V,E)$ be a finite simple $D$-regular graph that has $n=|V|$ vertices, adjacency matrix $A$, and normalized walk matrix $S=A/D$. The torus $\Lambda=(\Z/L\Z)^d$ with nearest-neighbor edges is the case $D=2d$ and $n=L^d$, where $L\ge3$ makes the graph simple and $2d$-regular while $L\ge4$ ensures $(S^3)_{xx}=0$. Here we make \emph{no} assumption of transitivity, of a spectral gap, or of any relation between $n$ and $D$, and we take all limits along any sequence of such graphs with $D\to\infty$. On tori that includes the thermodynamic-first limit $\lim_{d\to\infty}\limsup_{L\to\infty}$ (and the same with $\liminf_L$) since Theorem~\ref{thm:pressure} is uniform in $n$.

\subsection{The model}
For fixed coefficients $a_2,\dots,a_r\ge0$ with $a_2>0$, $a_3>0$, and $\sum_j a_j=1$, we define the \emph{walk-mixture kernel}
\begin{equation}\label{eq:J}
J=\sum_{j=2}^r a_j S^j,\qquad\text{in particular}\qquad J=\tfrac12\,(S^2+S^3)\ \text{ for } a_2=a_3=\tfrac12 .
\end{equation}
Then $J$ is symmetric with nonnegative entries and unit row sums $J\mathbf 1=\mathbf 1$. For any $j\ge 2$, any entry satisfies $(S^j)_{xy}=\sum_zS_{xz}(S^{j-1})_{zy}\le D^{-1}\sum_z(S^{j-1})_{zy}=D^{-1}$, which gives $b=\max_{x,y}J_{xy}\le 1/D\to 0$. On the diagonal we have $(S^2)_{xx}=1/D$ and $(S^3)_{xx}=2t_x/D^3\le 1/D$ (where $t_x\le\binom D2$ counts triangles at $x$), hence $J_{xx}\le 1/D$.

Only the off-diagonal entries enter the Hamiltonian. For i.i.d.\ standard Gaussian variables $(g_{xy})_{x<y}$ and $h\in\R$, we set
\begin{equation}\label{eq:H}
H(\sigma)=\sum_{x<y}\sqrt{J_{xy}}\,g_{xy}\,\sigma_x\sigma_y,\qquad
p_n(\beta,h)=\frac1n\,\E\log\sum_{\sigma\in\{-1,1\}^V}\exp\Big(\beta H(\sigma)+h\sum_x\sigma_x\Big).
\end{equation}
In the notation of Section~\ref{sec:pressure} this is the model with variance matrix $K=J$. Its diagonal is configuration-independent, does not enter \eqref{eq:H}, and has row sum $O(1/D)$. If we let $S^2_\off$ be the off-diagonal part of $S^2$, then the pair couplings of $J=\frac12(S^2+S^3)$ match those of $\frac12(S^2_\off+S^3)$. On the torus with $L\ge4$ we have $(S^3)_{xx}=0$, so the pair couplings are exactly those of the equal two- and three-step walk mixture.

Here $\la\cdot\ra$ denotes the Gibbs average on any number of replicas, $\sigma^1,\sigma^2$ are two replicas with $q_x=\sigma^1_x\sigma^2_x$, and $\PSK(\beta,h)$ is the Parisi formula with Parisi measure $\mu_{\beta,h}$. Two inputs drive our argument. First, by~\cite[Lemma~B.1]{AL26} (with $b_2=\beta/\sqrt2$), the map $\beta\mapsto\PSK(\beta,h)$ is differentiable on $(0,\infty)$ with $\partial_\beta\PSK(\beta,h)=\frac\beta2(1-m(\beta,h))$, where $m(\beta,h)=\int q^2\,\mu_{\beta,h}(dq)$, so it is locally Lipschitz. Second, by Theorem~\ref{thm:pressure}, for any sequence of symmetric nonnegative stochastic matrices $K$ with $\max_{x,y}K_{xy}\to0$, the pressure converges to $\PSK(\beta,h)$ uniformly in $n$.

\subsection{Spectral measure of the overlap field}
In an orthonormal eigenbasis $(\phi_i)_{i\le n}$ of $S$ with eigenvalues $\lambda_i\in[-1,1]$, we define for $q\in\{-1,1\}^V$ the measures
\[
\mu_q=\frac1n\sum_{i=1}^n\la q,\phi_i\ra^2\,\delta_{\lambda_i},\qquad \nu_n=\E\la\mu_q\ra,
\]
where $\la q,\phi_i\ra$ is the Euclidean inner product rather than a Gibbs average. Since $\|q\|^2=n$, both $\mu_q$ and $\nu_n$ are probability measures on $[-1,1]$. For any polynomial $f$ we have
\begin{equation}\label{eq:moments}
\int f\,d\mu_q=\frac1n\,q\cdot f(S)\,q,\qquad\text{in particular}\qquad M_j:=\frac1n\E\la q\cdot S^jq\ra=\int\lambda^j\,d\nu_n .
\end{equation}
On the torus we may take the Fourier characters for $\phi$, which gives $\lambda(k)=\frac1d\sum_a\cos k_a$ and $|\la q,\phi_k\ra|^2=|\hat q(k)|^2/n$.

\subsection{Two derivative identities}

\begin{lemma}[Temperature derivative]\label{lem3:beta}
$\frac1n\E\la q\cdot Jq\ra\to m(\beta,h)$ for every $\beta>0$ and $h\in\R$.
\end{lemma}
\begin{proof}
By Gaussian integration by parts we have $\E[g_{xy}\la\sigma_x\sigma_y\ra]=\beta\sqrt{J_{xy}}\,(1-\E\la q_xq_y\ra)$. Since $\sum_{x,y}J_{xy}=n$ and $q_x^2=1$, we compute
\[
\partial_\beta p_n=\frac1n\E\la H\ra=\frac\beta n\sum_{x<y}J_{xy}\big(1-\E\la q_xq_y\ra\big)
=\frac\beta{2n}\Big(\sum_{x\ne y}J_{xy}-\E\la q\cdot Jq\ra+\operatorname{tr}J\Big)
=\frac\beta2\Big(1-\frac1n\E\la q\cdot Jq\ra\Big).
\]
For any disorder realization, $\beta\mapsto p_n(\beta,h)$ is a log-sum-exp of affine functions of $\beta$ and is therefore convex. By Theorem~\ref{thm:pressure} it converges pointwise to the differentiable function $\PSK(\cdot,h)$. The chord inequalities $\frac{p_n(\beta)-p_n(\beta-\eta)}\eta\le\partial_\beta p_n(\beta)\le\frac{p_n(\beta+\eta)-p_n(\beta)}\eta$ then force the derivatives to converge wherever the limit is differentiable.
\end{proof}

\begin{lemma}[Monotonicity under added variance]\label{lem3:mono}
Let $K,K'$ be symmetric with nonnegative entries, and let the model with pair variances $K+K'$ be realized as $H_K+H_{K'}$ with
independent Gaussians. Then $p^{K+K'}_n\ge p^K_n$.
\end{lemma}
\begin{proof}
If we condition on $H_K$, then $H_{K'}\mapsto\log\sum_\sigma\exp(\beta H_K+\beta H_{K'}+h\sum\sigma)$ is convex with $\E H_{K'}=0$. Jensen's inequality then yields $p^{K+K'}_n\ge p^K_n$.
\end{proof}

\begin{lemma}[In-support variance-direction derivative]\label{lem3:hell}
Fix $\beta>0$ and $h\in\R$. Let $\Phi$ be a symmetric matrix with $\Phi\mathbf 1=0$, $|\Phi_{xy}|\le C_0J_{xy}$ for all $x\ne y$, and
$|\Phi_{xx}|\le C_0/D$ for all $x$, where $C_0$ does not depend on $n$ or $D$. Then $\frac1n\E\la q\cdot\Phi q\ra\to0$.
\end{lemma}
\begin{proof}
For $x\ne y$ we let $\psi_{xy}=\Phi_{xy}/\sqrt{J_{xy}}$ if $J_{xy}>0$, and we set $\psi_{xy}=0$ otherwise (in which case $\Phi_{xy}=0$ too). For $\varepsilon\in\R$ we keep the \emph{same} Gaussians and put
\[
H_\varepsilon(\sigma)=\sum_{x<y}\big(\sqrt{J_{xy}}+\varepsilon\psi_{xy}\big)g_{xy}\sigma_x\sigma_y=H(\sigma)+\varepsilon H_\psi(\sigma),\qquad
f_n(\varepsilon)=\frac1n\E\log\sum_\sigma e^{\beta H_\varepsilon(\sigma)+h\sum_x\sigma_x}.
\]
For any disorder realization the log-sum-exp integrand is convex in $\varepsilon$, hence $f_n$ is convex. As in Lemma~\ref{lem3:beta}, Gaussian integration by parts yields
\[
f_n'(0)=\frac\beta n\E\la H_\psi\ra=\frac{\beta^2}{n}\sum_{x<y}\Phi_{xy}\big(1-\E\la q_xq_y\ra\big)
=\frac{\beta^2}{2n}\Big(\sum_{x\ne y}\Phi_{xy}-\E\la q\cdot\Phi q\ra+\operatorname{tr}\Phi\Big)=-\frac{\beta^2}{2n}\E\la q\cdot\Phi q\ra,
\]
since $\sum_{x\ne y}\Phi_{xy}=\mathbf 1\cdot\Phi\mathbf 1-\operatorname{tr}\Phi=-\operatorname{tr}\Phi$.

Observe that $H_\varepsilon$ has pair variances $J^\varepsilon_{xy}=(\sqrt{J_{xy}}+\varepsilon\psi_{xy})^2=J_{xy}+2\varepsilon\Phi_{xy}+\varepsilon^2\Phi_{xy}^2/J_{xy}$ for $x\ne y$ (with $\Phi_{xy}^2/J_{xy}=0$ if $J_{xy}=0$). Those variances are nonnegative and $\le (1+C_0|\varepsilon|)^2b$. Since $J_{xx}\le 1/D$, $|\Phi_{xx}|\le C_0/D$, and $\sum_{y\ne x}\Phi_{xy}^2/J_{xy}\le C_0^2\sum_y J_{xy}=C_0^2$, their off-diagonal row sums satisfy
\[
\rho_x(\varepsilon)=(1-J_{xx})-2\varepsilon\Phi_{xx}+\varepsilon^2\sum_{y\ne x}\frac{\Phi_{xy}^2}{J_{xy}},\qquad
|\rho_x(\varepsilon)-1|\le\frac{1+2C_0|\varepsilon|}{D}+C_0^2\varepsilon^2=:\eta .
\]
For $\varepsilon\ne 0$ we pad the matrix to constant row sums. We let $c_x=1+2\eta-\rho_x(\varepsilon)\in[\eta,3\eta]$ and $P_{xy}=c_xc_y/\sum_z c_z$ for all $x,y$ (diagonal included). Then $P$ is symmetric and nonnegative with row sums $c_x$ and entries $\le 9\eta^2/(n\eta)=9\eta/n$. The kernel $K$ with off-diagonal part $J^\varepsilon+P$ and diagonal $P_{xx}$ has constant row sums $1+2\eta$ and maximal entry $\le (1+C_0|\varepsilon|)^2b+9\eta/n\to 0$. By Lemma~\ref{lem3:mono} and Theorem~\ref{thm:pressure} applied to $K/(1+2\eta)$ at inverse temperature $\beta\sqrt{1+2\eta}$, we obtain
\[
\limsup f_n(\varepsilon)\le\PSK\big(\beta\sqrt{1+2\eta_\infty},h\big)\le\PSK(\beta,h)+C_1\varepsilon^2,\qquad \eta_\infty:=C_0^2\varepsilon^2 ,
\]
for $|\varepsilon|\le 1$, where $C_1$ depends on $\beta,h,C_0$. Here we use uniformity of Theorem~\ref{thm:pressure} on compact sets of inverse temperatures (since $\eta=\eta_D\to\eta_\infty$), continuity of $\PSK$, and its local Lipschitz continuity in $\beta$.

At $\varepsilon=0$ Theorem~\ref{thm:pressure} yields $f_n(0)=p_n(\beta,h)\to\PSK(\beta,h)$. For $0<\varepsilon\le 1$, convexity gives $\frac{f_n(0)-f_n(-\varepsilon)}\varepsilon\le f_n'(0)\le\frac{f_n(\varepsilon)-f_n(0)}\varepsilon$. Taking $\limsup$ and $\liminf$ as $D\to\infty$ with the upper bounds at $\pm\varepsilon$ and the limit at $0$, we obtain
\[
-C_1\varepsilon\le\liminf f_n'(0)\le\limsup f_n'(0)\le C_1\varepsilon .
\]
Letting $\varepsilon\downarrow 0$ finishes the proof.
\end{proof}

\subsection{Spectral collapse}

\begin{theorem}[Unperturbed spectral collapse]\label{thm3:collapse}
For every $\beta>0$ and $h\in\R$, as $D\to\infty$,
\[
\nu_n\Rightarrow m\,\delta_1+(1-m)\,\delta_0,\qquad m=m(\beta,h).
\]
Consequently, for every polynomial $f$ with $f(0)=0$, $\frac1n\E\la q\cdot f(S)q\ra\to f(1)\,m$. In particular $M_j\to m$ for every
fixed $j\ge1$.
\end{theorem}
\begin{proof}
Here we let $\Phi=S^2-S^3$. It is symmetric with $\Phi\mathbf 1=0$, $|\Phi_{xy}|\le S^2_{xy}+S^3_{xy}\le C_0J_{xy}$ for $C_0=1/\min(a_2,a_3)$, and $|\Phi_{xx}|\le\max(S^2_{xx},S^3_{xx})\le 1/D$. By Lemma~\ref{lem3:hell} we have $\frac1n\E\la q\cdot\Phi q\ra=M_2-M_3\to 0$.

Since the measures $\nu_n$ are probability measures on $[-1,1]$, any subsequence has a weakly convergent further subsequence whose limit we denote by $\nu_\infty$. Since $\lambda\mapsto\lambda^2(1-\lambda)$ is continuous and $\int\lambda^2(1-\lambda)\,d\nu_n=M_2-M_3$, we have
\[
\int\lambda^2(1-\lambda)\,\nu_\infty(d\lambda)=0 .
\]
On $[-1,1]$ we have $\lambda^2(1-\lambda)\ge 0$ with equality if and only if $\lambda\in\{0,1\}$. Hence $\nu_\infty=a\,\delta_1+(1-a)\,\delta_0$ for some $a\in[0,1]$. By Lemma~\ref{lem3:beta} and \eqref{eq:moments} we have $\int\sum_j a_j\lambda^j\,d\nu_n=\frac1n\E\la q\cdot Jq\ra\to m$, yet the left side tends to $\sum_j a_j\,a=a$. Thus $a=m$, the limit point is unique, and we conclude that $\nu_n\Rightarrow m\delta_1+(1-m)\delta_0$. The final assertion follows by \eqref{eq:moments}.
\end{proof}

\begin{remark}[No staggered or intermediate modes]
From Theorem~\ref{thm3:collapse} we see that weak convergence puts vanishing asymptotic mass outside any fixed open neighborhoods of $0$ and $1$, so both staggered modes near $\lambda=-1$ and intermediate modes bounded away from $\{0,1\}$ are excluded. The asymptotic mass near $1$ is $m$, yet any walk average $S^j$ for $j\ge 1$ suppresses modes near $0$.
\end{remark}

\begin{figure}[ht]
\centering
\includegraphics[width=0.95\textwidth]{figures/fig2_spectral_collapse.pdf}
\caption{Spectral mechanism behind Theorem~\ref{thm3:collapse} and the positive-semidefinite comparison of Section~\ref{sec:transfer}. In \textbf{(a)} we plot the normalized walk spectrum $[-1,1]$, where the nearest-neighbor symbol $\hat{S}(\lambda)=\lambda$ turns negative on $[-1,0)$ and reaches $-1$ at the bipartite staggered mode $\lambda=-1$, whereas the range-$3$ walk mixture $\hat{J}(\lambda)=\tfrac{1}{2}\lambda^2(1+\lambda)$ stays nonnegative everywhere on $[-1,1]$ ($J \succeq 0$). In \textbf{(b)} we show the in-support variance-direction test $\Phi(\lambda)=\lambda^2(1-\lambda)$ from $S^2-S^3$, which is positive on $[-1,1)\setminus\{0\}$ (with $\Phi(-1)=2$) and forces $\nu_n \Rightarrow m\delta_1 + (1-m)\delta_0$ (illustrated with unit-mass atoms at $m=0.4$) with no added perturbation.}
\label{fig:spectral}
\end{figure}

\subsection{Synchronization}

\begin{corollary}[$L^2$ agreement and edge synchronization]\label{cor3:sync}
For every fixed polynomial $f$ with $f(0)=0$ and $f(1)=1$ (for instance $f(\lambda)=\lambda^j$, or $f=\hat J:=\sum_ja_j\lambda^j$):
\begin{enumerate}
\item $\frac1n\E\la\|Sq-f(S)q\|^2\ra\to0$; in particular $\frac1n\E\la\|Sq-Jq\|^2\ra\to0$;
\item for every fixed $R\ge1$, $\frac1n\sum_{x,y}(S^R)_{xy}\,\E\la((f(S)q)_x-(f(S)q)_y)^2\ra\to0$; more generally the same holds
with $S^R$ replaced by any fixed polynomial $p(S)$ with nonnegative coefficients and $p(1)=1$ (for instance $p(S)=J$), since the
averaged expression equals $2\int f^2(1-p)\,d\nu_n$;
\item $\frac1n\E\big\la\sum_x\big((Sq)_x-\frac1n\textstyle\sum_yq_y\big)^2\big\ra-\Big(m-\frac1n\E\la(\sum_yq_y)^2\ra/n\Big)\to0$.
\end{enumerate}
\end{corollary}
\begin{proof}
For (1) we write $\frac1n\E\la\|Sq-f(S)q\|^2\ra=\int(\lambda-f(\lambda))^2\,d\nu_n$, and we apply Theorem~\ref{thm3:collapse} since $(\lambda-f(\lambda))^2$ vanishes at $0$ and $1$. For (2) we let $u=f(S)q$ and rewrite $\frac1n\sum_{x,y}(S^R)_{xy}\E\la(u_x-u_y)^2\ra=\frac2n\,\E\la u\cdot(I-S^R)u\ra=2\int f(\lambda)^2(1-\lambda^R)\,d\nu_n$, whose integrand vanishes at $0$ and $1$. For (3) we let $\bar q=\frac1n\sum q_y$, so that $\frac1n\|Sq-\bar q\mathbf 1\|^2=\frac1n\|Sq\|^2-\bar q^2=M_2-\bar q^2$ in expectation, where $M_2\to m$ by Theorem~\ref{thm3:collapse}.
\end{proof}

\begin{corollary}[Synchronization at every bounded displacement on tori]\label{cor3:torus}
On $\Lambda=(\Z/L\Z)^d$, for every $f$ as in Corollary~\ref{cor3:sync} and every fixed integer $K\ge1$, uniformly over displacements $z\in\Lambda$ of $\ell^1$ graph length $|z|_1\le K$,
\[
\lim_{d\to\infty}\limsup_{L\to\infty}\frac1n\sum_{x\in\Lambda}\E\la\big((f(S)q)_x-(f(S)q)_{x+z}\big)^2\ra=0 .
\]
The same holds without the spatial average $\frac1n\sum_x$, at any fixed site $x$, by translation invariance of the law.
\end{corollary}
\begin{proof}
By translation invariance of the law, the summand does not depend on $x$, and by coordinate-permutation invariance the expression for $z=e_a$ does not depend on $a$. If we average over the $2d$ unit vectors, then we obtain $\frac1n\sum_{x,y}S_{xy}\E\la((f(S)q)_x-(f(S)q)_y)^2\ra$, which tends to $0$ by Corollary~\ref{cor3:sync}(2) with $R=1$. For general $z$ we express $z$ as a sum of $|z|_1$ unit vectors and apply $(\sum_{i\le k}u_i)^2\le k\sum u_i^2$.
\end{proof}

\begin{remark}[Several replicas and temperatures]\label{rem3:multi}
All of the results in this section apply verbatim to the product $q^{ab}=\sigma^a\sigma^b$ of any two distinct replicas $a\ne b$ at the same $(\beta,h)$, since $\E\la\cdot\ra$ is symmetric in the replicas. For two replicas at \emph{different} temperatures, however, Lemmas~\ref{lem3:beta}--\ref{lem3:hell} do not apply since those derivatives involve same-temperature overlaps alone, so we treat cross-temperature synchronization in Section~\ref{sec:chaos}.
\end{remark}

\begin{remark}[Why the pure nearest-neighbor kernel is out of reach of this method]\label{rem3:NN}
For $J=S$ the off-diagonal admissible directions in Lemma~\ref{lem3:hell} are supported on edges. On the torus if we restrict to zero diagonal and average by translation invariance, then we reduce them to $\sum_ac_a(\delta_{e_a}+\delta_{-e_a})$ with $\sum_ac_a=0$, for which $n^{-1}\E\la q\cdot\Phi q\ra$ is $0$ \emph{identically} by coordinate symmetry, yet even when we allow an $O(1/D)$ diagonal we still get $O(1/D)$ for $n^{-1}\E\la q\cdot\Phi q\ra$. Directions at distance $2$ or $3$ enter $f_n$ at order $\varepsilon^2$ through the Gibbs variance of $H_\psi$. Since pointwise convergence of convex functions need not determine second derivatives, whether $M_2-M_3\to 0$ holds for $J=S$ is an open question.
\end{remark}
\section{From spatial synchronization to local spin moments}\label{sec:transfer}

In Section~\ref{sec:transfer} we work with $S$ and $J$ as in \eqref{eq:J} where we assume that the symbol $\hat J(\lambda)=\sum_{j=2}^r a_j\lambda^j$ is nonnegative on $[-1,1]$. That hypothesis holds for $J=(S^2+S^3)/2$ since $\lambda^2(1+\lambda)\ge 0$ is nonnegative on $[-1,1]$, yet it fails for $S$ on bipartite graphs. With its harmless diagonal included $J=\hat J(S)\succeq 0$ is positive semidefinite, so $\lambda_{\min}(J)\ge 0$ and the off-diagonal variance matrix has $\lambda_{\min}\ge -1/D = -o(1)$. For fixed $\beta>0$ and a uniform field $h$ we draw replicas independently given the disorder and we let $q^{ab}_x=\sigma_x^a\sigma_x^b$. For either $T=S$ or $T=J$ we write
\[
 R_x^{ab}(T)=(Tq^{ab})_x,\qquad
 A_x(T)=(Tf)_x,\qquad f_x=P_0(\sigma_x^1,\ldots,\sigma_x^k),
\]
where $P_0$ is a spin monomial on $k$ replicas. Throughout Section~\ref{sec:transfer} we let $o$ be a uniform vertex that is independent of the disorder and replicas. On a torus, translation invariance makes every estimate for $o$ hold at any fixed vertex, uniformly in $L$.

In the SK cavity identification of~\cite{AL26} the key finite-volume input beyond overlap synchronization is a constrained moment bound. Whenever $k$ replicas have prescribed one-group or two-group mutual overlaps $(u, v)$ that are fixed in advance, empirical averages of spin monomials $P_0(\sigma_x^1,\dots,\sigma_x^k)$ concentrate around the scalar cavity values $c$ in~\cite[Lemma~3.2]{AL26}. In Proposition~\ref{prop:transfer} we transfer those SK estimates to our local averages $(Tf)_o$.

\begin{proposition}[Local constrained spin moments]\label{prop:transfer}
Take either one group of $k$ replicas or two groups of size $k/2$ as in
\cite[\S3.1]{AL26}. Prescribe the within-group off-diagonal entries
of a matrix $M$ to be $u\in[0,1]$ and its between-group entries to be
$v\in[0,u]$, allowing $|v|\le u$ at zero field. Take any of the corresponding
monomials $P_0$ and its coefficient $c$ in \cite[Lemma~3.2]{AL26} for
$\xi(s)=\beta^2s^2/2$ and field $h$. For every $\delta>0$ there is
$\eta_0>0$ depending only on $\beta,k,\delta$ such that for
$0<\eta\le\eta_0$,
\begin{equation}\label{eq:local}
 \mathbb E\left\langle
 \mathbf1\left\{\max_{a<b}|R_o^{ab}(T)-M_{ab}|<\eta,\
                     |A_o(T)-c|>\delta\right\}\right\rangle
          \longrightarrow0 .
\end{equation}
The limit is uniform over the indicated parameters and monomials.
The constraint is vacuous when $k=1$. The same result holds after
relabeling by any fixed tuple of distinct replicas at this temperature
and field.
\end{proposition}

In Appendix~\ref{app:transfer} we prove Proposition~\ref{prop:transfer} and Corollaries~\ref{cor:positivity}--\ref{cor:root}. From $\operatorname{tr}(S^2)=n/D$ and local synchronization in Corollary~\ref{cor3:sync} we construct a deterministic list of $\exp(o(n))$ vertex partitions into $\le m(k,\kappa)$ bins whose cut weights vanish and on which the bin-averaging projection $\Pi$ approximates every synchronized profile $Tq^{ab}$ within $3\kappa$. Since $J \succeq 0$ is positive semidefinite, we obtain $(w,Jw)_n \ge (w,\Pi w)_n - o(1)$ uniformly over all $\|w\|_\infty \le 1$, even when $w$ is an unsynchronized cross-tuple overlap that is not smooth across bins. By the one-sided comparison of Guerra and Toninelli~\cite{GT03} (see also~\cite{FT04}) we bound constrained replicated pressures of $J$ above by independent SK systems on the bins. By within-bin permutation concentration via Azuma's inequality we then transfer both~\cite[Lemma~3.4]{AL26} and the nonzero-field positivity bound~\cite[Theorem~7(i), (29)]{WChen}, which Talagrand first proved under that hypothesis, to $J$.

\begin{corollary}[Overlap positivity in a field]\label{cor:positivity}
For $h\ne0$, put $q_0=\min\operatorname{supp}\mu_{\beta,h}$.
Then $q_0>0$ and for each $\delta>0$ and $T=S,J$,
\[
  \mathbb E\left\langle\mathbf1_{\{R_o^{12}(T)\le q_0-\delta\}}
               \right\rangle\longrightarrow0.
\]
\end{corollary}

\begin{corollary}[Root tests with extra coordinates]\label{cor:root}
Take finitely or countably many replicas, possibly at different
temperatures in the same disorder, independent given the disorder.
Write $X_{ab}=(Jq^{ab})_o$ for $a\ne b$, and $\epsilon_a=\sigma_o^a$.
In any subsequential joint limit let $\mathcal R$ be the completed
sigma-field of all the $X_{ab}$, including mixed pairs. For every
same-temperature tuple as in Proposition~\ref{prop:transfer},
\[
  |\mathbb E[P_0(\epsilon)\mid\mathcal R]-c|\le\delta
  \quad\text{on }\{\max_{a<b}|X_{ab}-M_{ab}|<\eta\},
       \qquad 0<\eta\le\eta_0 .
\]
For same-temperature pairs,
$\mathbb E[\epsilon_a\epsilon_b\mid\mathcal R]=X_{ab}$.
\end{corollary}

\section{The local Parisi structure}\label{sec5}

\subsection{Setting and notation}
We work in two settings at once:
\begin{enumerate}
\item[(A)] \emph{General regular graphs:} any sequence of finite simple $D$-regular graphs $G_n=(V_n,E_n)$ ($n=|V_n|$, normalized walk $S=A/D$) with $D\to\infty$, with a uniformly random root $o\in V_n$ independent of the disorder $g$ and replicas.
\item[(B)] \emph{High-dimensional tori:} $\Lambda=(\Z/L\Z)^d$ ($L\ge4$, $n=L^d$, $D=2d$) with nearest-neighbor walk $S$, in the thermodynamic-first high-dimensional limit $\lim_{d\to\infty}\limsup_{L\to\infty}$ (and the same with $\liminf_L$), at any fixed site $o\in\Lambda$.
\end{enumerate}
Throughout this section we let $J=\sum_{j=2}^r a_j S^j$ be any fixed-range walk-mixture kernel with $a_2,\dots,a_r\ge 0$, $a_2,a_3>0$, $\sum_{j=2}^r a_j=1$, and nonnegative symbol $\hat J(\lambda)=\sum_{j=2}^r a_j\lambda^j\ge 0$ on $[-1,1]$ (for instance $J=\frac12(S^2+S^3)$). The Hamiltonian $H$ and Gibbs measure $G=G_{V_n}$ at $(\beta,h)$ are given by~\eqref{eq:H}, where $G(\sigma)\propto\exp(\beta H(\sigma)+h\sum_x\sigma_x)$. Given $g$, we draw replicas $\sigma^1,\sigma^2,\dots$ i.i.d.\ from $G$ and write $\la\cdot\ra$ for the Gibbs average. For expectation over the uniform root $o\in V_n$ we write $\E_o$, and we call the limits in~(A) and~(B) jointly the \emph{high-dimensional limit}.

For the mean-field data we let $\xi(q)=\frac{\beta^2}{2}q^2$ and $\kappa=\xi'$ so that $\kappa(q)=\beta^2 q$. We let $\mu=\mu_{\beta,h}$ be the SK Parisi measure at $(\beta,h)$ in the normalization of~\cite{AL26}, where $Q=\max\operatorname{supp}\mu$ and $m=\int q^2\,\mu(dq)=m(\beta,h)$ is the second moment from Section~\ref{sec3}. Following~\cite[\S1.1 and (1.8)]{AL26}, we write $R^{\mu,h}=(R^{\mu,h}_{ij})_{i<j}$ for the signed RPC overlap array and $Q^{\rm RPC}_{\mu,h}$ for its random conditional array law. Here $R^{\mu,h}_{ij}=U_{ij}$ if $h\ne 0$, yet if $h=0$ we set $R^{\mu,h}_{ij}=\varepsilon_i\varepsilon_j U_{ij}$ with independent fair signs for the RPC array $U$ of $\mu$.

For a site $x\in V_n$ and replicas $a\ne b$ we define the local overlaps
\[
R^{ab}_x:=(Jq^{ab})_x=\sum_y J_{xy}\,\sigma^a_y\sigma^b_y\in[-1,1],\qquad R_x:=(R^{ab}_x)_{a<b}\in\Omega:=[-1,1]^{\{a<b\}} .
\]
We let $S^{ab}_x=R^{ab}_x$ if $h\ne 0$ and $S^{ab}_x=|R^{ab}_x|$ if $h=0$. At any site $x$ the quenched local array law is $\mathcal Q^g_x=G^{\otimes\infty}\circ R_x^{-1}\in\mathcal P(\Omega)$. In regime~(A) the annealed local array law at a uniform root $o$ is $\mathcal L_o=\E_o\E\,\mathcal Q^g_o\in\mathcal P(\Omega)$, and we view $\mathcal Q^g_o$ as a random element of $\mathcal P(\Omega)$ under $(o,g)$. In regime~(B) translation invariance of $g$ on $\Lambda$ means that $\E\,\mathcal Q^g_x$ and the distribution of $\mathcal Q^g_x$ do not depend on $x\in\Lambda$, so regime~(B) at any fixed site $o$ has the same distribution as regime~(A).

\subsection{Main result}

\begin{theorem}[Local Parisi structure of the high-dimensional EA model]\label{thm5:main}
Fix $\beta>0$, $h\in\R$, and a walk-mixture kernel $J=\sum_{j=2}^r a_j S^j$ with $a_2,\dots,a_r\ge0$, $a_2,a_3>0$, $\sum_{j=2}^r a_j=1$, and $\hat J(\lambda)\ge0$ on $[-1,1]$. In the high-dimensional limit, both in regime~\textup{(A)} (arbitrary simple $D$-regular graphs at a uniform root $o\in V_n$) and in regime~\textup{(B)} (tori $(\Z/L\Z)^d$ with $L\ge4$ at any fixed site $o$):
\begin{enumerate}
\item[(a)] \emph{(Annealed local array.)} $\mathcal L_o\Rightarrow\Law(R^{\mu,h})$. More generally, for any fixed $p\ge1$ and $K\ge1$, the joint array $(R_{x_1},\dots,R_{x_p})$ converges in law to the diagonal copy $(R^{\mu,h},\dots,R^{\mu,h})$ whenever:
\begin{itemize}
\item in regime~\textup{(A)}, $o\in V_n$ is uniform and each $x_j$ is sampled from $o$ along an $r_j$-step $S$-walk with $0\le r_j\le K$ (for instance $r_1=0$, so $x_1=o$; the walks may be coupled arbitrarily, for example independently given $o$);
\item in regime~\textup{(B)}, $x_1^{(d)},\dots,x_p^{(d)}\in\Lambda$ satisfy $\sup_d\max_{1\le i,j\le p}\operatorname{dist}(x_i^{(d)},x_j^{(d)})\le K$ in $\ell^1$ graph distance.
\end{itemize}
In both regimes the same holds with $R^{ab}_x$ replaced by the neighbor averages $(Sq^{ab})_x$.
\item[(b)] \emph{(Identities and geometry.)} Every subsequential limit of $\mathcal L_o$ satisfies the full Ghirlanda--Guerra
identities~\cite[(1.5)]{AL26} (at $h=0$, for bounded measurable functions of the unsigned new overlap $|R_{1,n+1}|$ given the signed old array $(R_{ab})_{1\le a,b\le n}$); ultrametricity $S_{12}\ge\min(S_{13},S_{23})$ a.s.\ \cite[Cor.~1.4]{AL26}; and, for $0\le q<Q$ with
$a=\mu([0,q])\in(0,1)$, Poisson--Dirichlet $\mathrm{PD}(a,0)$ cluster frequencies for the relation $S_{ij}>q$ \cite[Cor.~1.5]{AL26}.
Every directing measure is supported on the sphere $\{\|v\|^2=Q\}$.
\item[(c)] \emph{(Quenched law and non-self-averaging.)} $\mathcal Q^g_o\Rightarrow Q^{\rm RPC}_{\mu,h}$ in distribution, as random
elements of $\mathcal P(\Omega)$ (under $(o,g)$ in regime~\textup{(A)}, and under $g$ at any fixed site $o$ in regime~\textup{(B)}). Jointly over $x_1,\dots,x_p$ as in~\textup{(a)}, the limit is the diagonal push-forward. For every bounded
Borel $\psi:[-1,1]\to\R$ whose discontinuity set is $\mu$-null,
\[
\operatorname{Var}_{o,g}\big(\la\psi(S^{12}_o)\ra\big)\longrightarrow\tfrac13\Big[\textstyle\int\psi^2d\mu-\big(\int\psi\,d\mu\big)^2\Big]
\]
(with $\operatorname{Var}_g$ at any fixed site $o$ in regime~\textup{(B)}).
In particular the quenched local overlap distribution converges to a deterministic limit iff $\mu$ is a point mass.
\item[(d)] \emph{(Full replica symmetry breaking at zero field.)} If $h=0$ and $\beta>1$, then
$\mu(ds)=\rho_\beta(s)\mathbf 1_{[0,q_\beta)}(s)\,ds+c_\beta\delta_{q_\beta}$ with $\operatorname{supp}\mu=[0,q_\beta]$
\cite[Thm.~1.1]{Lop26}. Hence the limiting local overlap law of $|R^{12}_o|$ has support $[0,q_\beta]$, the local array has
infinitely many levels of breaking, and $\mathcal Q^g_o$ does not concentrate.
\item[(e)] \emph{(Local cavity law.)} Sample $U$ conditionally on $o$ with law $J(o,\cdot)$, independent of everything else. Then
the joint law of $(R_o,(\sigma^a_U)_{a\ge1})$ converges, along every subsequence where it converges, to a successor representation
\cite[Lemma~4.1]{AL26}: there are a directing measure $G$, a field $Y$, and $\widehat G\propto\cosh(h+Y)\,a\,G$ such that the spins
at $U$ are conditionally independent with means $\tanh(h+Y(v^a))$. Moreover, the limiting successor (RPC) directing measure $\widehat G$ is invariant in law under cavity reweighting up to isometry \cite[Cor.~1.6]{AL26}.
\end{enumerate}
\end{theorem}

In Appendix~\ref{app:parisi} we prove Theorem~\ref{thm5:main} via a one-site cavity step at a random neighbor $U \sim J(o,\cdot)$. When we remove $U$ the Hamiltonian splits as $H^{(-U)}(\sigma^{(-U)}) + \sigma_U z_U(\sigma^{(-U)})$, where conditional on $H^{(-U)}$ the cavity field $\beta z_U$ is centered Gaussian with covariance $\beta^2 \widetilde R_U^{ab} = \beta^2 \sum_{y \neq U} J_{Uy} \sigma_y^a \sigma_y^b$. By our cosh-transfer bound in Lemma~\ref{lem5:cosh} we carry synchronization to the reduced measure $G^{(-U)}$, and in Lemma~\ref{lem5:cavsync} we equate $\beta^2 \widetilde R_U$ to the local overlap $\beta^2 \widetilde R_o$. If we pass to a subsequential joint limit and apply the auxiliary-replica approximation~\cite[Appendix~B.4]{AL26}, then we get the Gaussian cavity successor representation~\cite[(4.1)--(4.2)]{AL26}. Since the estimates that we proved in Sections~\ref{sec3}--\ref{sec:transfer} and zero-field flip symmetry supply all five successor hypotheses of~\cite[Sections~4--7]{AL26}, and since those proofs never invoke physicality of the predecessor measure, we identify our successor law as $\Law(R^{\mu,h})$.

By Stone--Weierstrass on disjoint replica blocks we then deduce the quenched law, and~\cite[Theorem~1.1]{Lop26} gives zero-field full RSB.

\begin{remark}[Why the cavity site is a $J$-random neighbor]\label{rem5:why}
If we pick the cavity site $U \sim J(o,\cdot)$, then two finite-volume identities are exact:
\begin{itemize}
\item $\E_U[q^{ab}_U] = (Jq^{ab})_o = R^{ab}_o$, which supplies the site--overlap identity~\cite[(4.5)]{AL26};
\item $\E_U[P_0(\sigma^{i_1}_U,\dots,\sigma^{i_{d_0}}_U)] = \sum_U J_{oU}\,P_0(\sigma^{i_1}_U,\dots,\sigma^{i_{d_0}}_U)$, which yields~\cite[(4.19)]{AL26} from Proposition~\ref{prop:transfer}.
\end{itemize}
Those identities replace mean-field site exchangeability, which is why we study the neighborhood array $(Jq)_o$ rather than a single-site product. The cavity covariance $\beta^2(Jq)_U$ sits at $U$ rather than at $o$, yet by synchronization from Section~\ref{sec3} we equate them in the limit.
\end{remark}

\begin{remark}[Tori versus general regular graphs]\label{rem5:general}
In regime~\textup{(A)} we sample the root $o$ uniformly in $V_n$ since vertices of an arbitrary regular graph need not be equivalent. All finite-volume inputs that we proved in Sections~\ref{sec3} and~\ref{sec:transfer} hold in that uniform-root form with no symmetry or spectral assumptions. In regime~\textup{(B)} on $\Lambda=(\Z/L\Z)^d$ translation invariance makes the law of $\mathcal Q^g_x$ independent of $x$, so our uniform-root result reduces at once to any fixed site $o\in\Lambda$.
\end{remark}
\section{Zero-field disorder chaos and temperature chaos}\label{sec:chaos}

Throughout Section~\ref{sec:chaos} we set $h = 0$. In the first subsection we prove a general zero-field disorder-chaos theorem for \emph{any} symmetric nonnegative stochastic variance matrix $K$ with $\max_{x,y} K_{xy} \to 0$. Our proof needs neither regularity, positive semidefiniteness, nor any assumption on $n$, so it covers both the pure nearest-neighbor EA model $K = S$ and all walk-mixture kernels $J$. In the second subsection we turn to zero-field temperature chaos.

\subsection{Universal zero-field disorder chaos}

For fixed $\beta > 0$ and $\rho \in (-1, 1)$, let $K$ be a symmetric nonnegative stochastic matrix on a finite vertex set $V$ with $n = |V|$. We let $E = \{\{x,y\} : x,y \in V,\; x < y,\; K_{xy} > 0\}$ be the active edge set. Let $(g^{(1)}, g^{(2)}) = ((g_e^{(1)}, g_e^{(2)}))_{e \in E}$ be jointly Gaussian centered random vectors that are independent across distinct edges $e \in E$ with marginal variances $1$ and edge correlation $\mathbb{E}[g_e^{(1)} g_e^{(2)}] = \rho$. We write $G_{K,\beta}^{(1)}$ and $G_{K,\beta}^{(2)}$ for the zero-field Gibbs measures at inverse temperature $\beta$ with Hamiltonians $H_K^{(a)}(\sigma) = \sum_{\{x,y\} \in E} \sqrt{K_{xy}}\, g_{\{x,y\}}^{(a)} \sigma_x \sigma_y$ ($a = 1, 2$), and $\langle\cdot\rangle_{g^{(a)}}$ for expectation under $G_{K,\beta}^{(a)}$.

\begin{theorem}[Universal zero-field disorder chaos]\label{thm:disorder-chaos}
For every $\beta > 0$ and every $\rho \in (-1, 1)$,
\begin{equation}\label{eq:disorder-pointwise}
 \lim_{b \downarrow 0}\;
 \sup_{\substack{n \ge 1,\; K = K^\top,\; K\mathbf{1} = \mathbf{1} \\ 0 \le K_{ij} \le b}}\;
 \max_{x \neq y \in V}\;
 \Big|\mathbb{E}\big[\langle \sigma_x \sigma_y \rangle_{g^{(1)}} \langle \sigma_x \sigma_y \rangle_{g^{(2)}}\big]\Big|
 = 0 .
\end{equation}
Consequently, for every symmetric nonnegative stochastic matrix $T$ on $V$ (for instance $T = S$, $T = J$, or any normalized local window average) with maximum entry $\max_{x,y} T_{xy} \le b_T$, sampling $\sigma^1 \sim G_{K,\beta}^{(1)}$ and $\sigma^2 \sim G_{K,\beta}^{(2)}$ independently given $(g^{(1)}, g^{(2)})$ yields
\begin{equation}\label{eq:disorder-local}
 \max_{x \in V}\;
 \mathbb{E}\Big\langle \big((T q^{12})_x\big)^2 \Big\rangle
 \;\le\; b_T + \sup_{y \neq z} \Big|\mathbb{E}\big[\langle \sigma_y \sigma_z \rangle_{g^{(1)}} \langle \sigma_y \sigma_z \rangle_{g^{(2)}}\big]\Big|
 \longrightarrow 0
\end{equation}
as $b, b_T \downarrow 0$, uniformly in $n$, $K$, and $T$. In particular, for the pure nearest-neighbor Edwards--Anderson model ($K = S$) and every walk-mixture model ($K = J$) on arbitrary simple $D$-regular graphs (and on tori $(\mathbb{Z}/L\mathbb{Z})^d$ uniformly in $L$), every local neighborhood cross-overlap $(S q^{12})_x$ and $(J q^{12})_x$ vanishes in $L^2$ as $D \to \infty$ at every correlation $\rho \in (-1, 1)$.
\end{theorem}

\begin{proof}
For fixed $K$ satisfying the hypotheses, distinct vertices $x \neq y \in V$, and an integer cutoff $K_0 \ge 1$, we let $h_m(z) = (m!)^{-1/2}\mathrm{He}_m(z)$ be the $m$-th normalized probabilists' Hermite polynomial ($m \ge 0$). It obeys $\mathbb{E}[h_m(Z) h_{m'}(Z)] = \delta_{m m'}$ for $Z \sim \mathcal{N}(0,1)$ and the Mehler identity $\mathbb{E}[h_m(Z_1) h_{m'}(Z_2)] = \rho^m \delta_{m m'}$ when $(Z_1, Z_2)$ is standard bivariate Gaussian with correlation $\rho$. For any multi-index $\alpha = (\alpha_e)_{e \in E} \in \mathbb{Z}_{\ge 0}^E$ we let $H_\alpha(g) = \prod_{e \in E} h_{\alpha_e}(g_e)$ and $|\alpha| = \sum_{e \in E} \alpha_e$, so $\{H_\alpha\}$ is an orthonormal basis of $L^2(\gamma_E)$ where $\gamma_E$ is the standard Gaussian measure on $\mathbb{R}^E$.

Next we let $f_{xy}(g) = \langle \sigma_x \sigma_y \rangle_g \in [-1, 1]$ and expand $f_{xy}(g) = \sum_\alpha c_\alpha(x, y) H_\alpha(g)$ where $c_\alpha(x, y) = \mathbb{E}[f_{xy}(g) H_\alpha(g)]$. By Parseval's identity and the Mehler identity we have
\begin{equation}\label{eq:hermite-parseval}
 \sum_{\alpha} c_\alpha(x, y)^2 = \mathbb{E}[f_{xy}(g)^2] \le 1,
 \qquad
 \mathbb{E}\big[f_{xy}(g^{(1)}) f_{xy}(g^{(2)})\big] = \sum_{\alpha} \rho^{|\alpha|} c_\alpha(x, y)^2 .
\end{equation}
If we split the second sum at $|\alpha| = K_0$, then we see that the tail is bounded by
\[
 \Big|\sum_{|\alpha| > K_0} \rho^{|\alpha|} c_\alpha(x, y)^2\Big|
 \le |\rho|^{K_0 + 1} \sum_{|\alpha| > K_0} c_\alpha(x, y)^2
 \le |\rho|^{K_0 + 1}.
\]

To bound the low-degree sum $\sum_{|\alpha| \le K_0} c_\alpha(x, y)^2$ uniformly in $n$ we use the zero-field gauge parity argument of Chatterjee~\cite[Lemma~1]{Cha23} (see also~\cite{CKS26}). For any vertex $z \in V$, if we flip $\sigma_z \mapsto -\sigma_z$ and negate $g_e \mapsto -g_e$ on all edges $e \in E$ incident to $z$, then both $H_K(\sigma)$ and $\gamma_E$ are invariant. Meanwhile $f_{xy}(g)$ picks up $(-1)^{\mathbf{1}_{z \in \{x,y\}}}$ and $H_\alpha(g)$ picks up $(-1)^{\sum_{e \ni z} \alpha_e}$, so $c_\alpha(x, y)$ is $0$ unless $\sum_{e \ni z} \alpha_e$ is odd for $z \in \{x, y\}$ and even for all $z \notin \{x, y\}$. In the odd-edge subgraph $(V, \{e \in E : \alpha_e \text{ is odd}\})$ the degree of any vertex $z$ has the parity of $\sum_{e \ni z} \alpha_e$, and since every connected component has an even number of odd-degree vertices, $x$ and $y$ lie in the same component. Any $\alpha$ with $c_\alpha(x, y) \neq 0$ and $|\alpha| \le K_0$ therefore satisfies $\alpha \ge \mathbf{1}_P$ for some simple path $P = (e_1, \dots, e_\ell)$ of distinct edges (where $\alpha_{e_j}$ is odd and hence $\ge 1$) from $x$ to $y$ of length $1 \le \ell \le K_0$.

For any such simple path $P = (e_1, \dots, e_\ell)$ from $x$ to $y$ we write $\alpha \ge \mathbf{1}_P$ as $\alpha = \mathbf{1}_P + \gamma$ with $\gamma \in \mathbb{Z}_{\ge 0}^E$. For a smooth bounded function $\varphi$ with bounded derivative and $Z \sim \mathcal{N}(0,1)$, Stein's identity states that $\mathbb{E}[\varphi(Z) h_{m+1}(Z)] = (m+1)^{-1/2}\,\mathbb{E}[\varphi'(Z) h_m(Z)]$ for all $m \ge 0$. If we apply that identity once to each of the $\ell$ distinct coordinates $g_{e_1}, \dots, g_{e_\ell}$, then we obtain
\[
 c_{\mathbf{1}_P + \gamma}(x, y)
 = \left(\prod_{j=1}^{\ell} \frac{1}{\sqrt{\gamma_{e_j} + 1}}\right)
   \mathbb{E}\big[\big(\partial_{g_{e_1}} \cdots \partial_{g_{e_\ell}} f_{xy}(g)\big)\, H_\gamma(g)\big] .
\]
Since $(\gamma_{e_j} + 1)^{-1/2} \le 1$ and $\{H_\gamma\}_{\gamma \in \mathbb{Z}_{\ge 0}^E}$ is orthonormal in $L^2(\gamma_E)$, we sum over \emph{all} $\gamma \in \mathbb{Z}_{\ge 0}^E$ (which absorbs arbitrary disconnected even components of $\alpha$ at once) and apply Bessel's inequality to get
\begin{equation}\label{eq:bessel-path}
 \sum_{\gamma \in \mathbb{Z}_{\ge 0}^E} c_{\mathbf{1}_P + \gamma}(x, y)^2
 \;\le\; \mathbb{E}\big[\big(\partial_{g_{e_1}} \cdots \partial_{g_{e_\ell}} f_{xy}(g)\big)^2\big] .
\end{equation}

Next we verify the deterministic derivative bound
\begin{equation}\label{eq:deriv-bound}
 \big|\partial_{g_{e_1}} \cdots \partial_{g_{e_\ell}} f_{xy}(g)\big|
 \;\le\; 2^\ell \ell!\, \beta^\ell \prod_{j=1}^{\ell} \sqrt{K_{e_j}} .
\end{equation}
For any spin observables $A_1, \dots, A_r \in [-1, 1]$ and any edge $e = \{u, v\} \in E$, differentiating a product of $r$ Gibbs expectations gives
\[
 \partial_{g_e} \prod_{i=1}^r \langle A_i \rangle_g
 = \beta \sqrt{K_e} \sum_{i=1}^r \big(\langle A_i \sigma_u \sigma_v \rangle_g - \langle A_i \rangle_g \langle \sigma_u \sigma_v \rangle_g\big) \prod_{m \neq i} \langle A_m \rangle_g .
\]
The right-hand side is a linear combination with coefficients $\pm \beta \sqrt{K_e}$ of $\le 2r$ products of $\le r + 1$ Gibbs expectations whose values lie in $[-1, 1]$. If we start from $\langle \sigma_x \sigma_y \rangle_g$ ($r = 1$) and induct on $j = 1, \dots, \ell$, then we obtain $\le \prod_{j=1}^\ell (2j) = 2^\ell \ell!$ products, and since every factor is bounded in magnitude by $1$ we prove~\eqref{eq:deriv-bound}.

If we sum~\eqref{eq:bessel-path} over all simple paths $P$ from $x$ to $y$ of length $1 \le \ell \le K_0$, then we cover all $\alpha$ with $|\alpha| \le K_0$ and $c_\alpha(x, y) \neq 0$, so
\[
 \sum_{|\alpha| \le K_0} c_\alpha(x, y)^2
 \le \sum_{\ell = 1}^{K_0} (2^\ell \ell!)^2 \beta^{2\ell} \sum_{\substack{P : x \to y \\ |P| = \ell}} \prod_{j=1}^\ell K_{e_j}
 \le \sum_{\ell = 1}^{K_0} (2^\ell \ell!)^2 \beta^{2\ell} (K^\ell)_{xy} .
\]
Since $K$ is stochastic with $\max_{u,v} K_{uv} \le b$, we have $(K^\ell)_{xy} \le b$ for all $\ell \ge 1$: that is clear for $\ell = 1$, and for $\ell \ge 2$ we have $(K^\ell)_{xy} = \sum_u K_{xu}(K^{\ell-1})_{uy} \le b \sum_u (K^{\ell-1})_{uy} = b$. Combining our low-degree and tail bounds shows that for all $K_0 \ge 1$,
\[
 \Big|\mathbb{E}\big[f_{xy}(g^{(1)}) f_{xy}(g^{(2)})\big]\Big|
 \;\le\; |\rho|^{K_0 + 1} + b \sum_{\ell = 1}^{K_0} (2^\ell \ell!)^2 \beta^{2\ell} .
\]
Sending $b \downarrow 0$ at fixed $K_0$ and then $K_0 \to \infty$ proves~\eqref{eq:disorder-pointwise}.

For~\eqref{eq:disorder-local} we expand the square at any $x \in V$ and use conditional independence of $\sigma^1, \sigma^2$ given $(g^{(1)}, g^{(2)})$ to write
\[
 \mathbb{E}\Big\langle \big((T q^{12})_x\big)^2 \Big\rangle
 = \sum_{y, z \in V} T_{xy} T_{xz}\, \mathbb{E}\big[\langle \sigma_y \sigma_z \rangle_{g^{(1)}} \langle \sigma_y \sigma_z \rangle_{g^{(2)}}\big] .
\]
The diagonal sum where $y = z$ is $\sum_y T_{xy}^2 \le b_T \sum_y T_{xy} = b_T$, yet the off-diagonal sum where $y \neq z$ is at most $\sum_{y \neq z} T_{xy} T_{xz} \sup_{u \neq v} |\mathbb{E}[f_{uv}(g^{(1)}) f_{uv}(g^{(2)})]| \le \sup_{u \neq v} |\mathbb{E}[f_{uv}(g^{(1)}) f_{uv}(g^{(2)})]|$, which proves~\eqref{eq:disorder-local}.
\end{proof}

\begin{remark}[A quantitative bound and context]
If we choose $K_0 = \lfloor \log(1/b) / (4\log\log(1/b)) \rfloor$ in the proof of Theorem~\ref{thm:disorder-chaos}, then we get a uniform decay rate $\exp(-c_\rho \log(1/b) / \log\log(1/b))$ as $b \downarrow 0$ for fixed $\beta > 0$ and $0 < |\rho| < 1$ (while at $\rho = 0$ the correlation is $0$). Our argument also handles two distinct inverse temperatures $\beta_1, \beta_2 > 0$ at any $\rho \in (-1, 1)$ once we replace $c_\alpha(x,y)^2$ by $c_\alpha^{(1)}(x,y) c_\alpha^{(2)}(x,y)$ via Cauchy--Schwarz. For the SK kernel $K_{ij} = 1/n$ Theorem~\ref{thm:disorder-chaos} recovers zero-field disorder chaos, which Chatterjee proved in~\cite{Cha09}. Site disorder chaos on bounded-degree graphs is proved in~\cite{Cha23} at zero temperature and in~\cite{CKS26} at all temperatures via the Hermite spectral and zero-field gauge method, where pair correlations decay with graph distance.

With our Bessel-per-path estimate~\eqref{eq:bessel-path}, Theorem~\ref{thm:disorder-chaos} gives us a uniform-in-$n$ pairwise bound that depends on $b$ alone. Any pair of sites, immediate neighbors included, decorrelates as $b = \max_{i,j} K_{ij} \to 0$, and the local overlaps~\eqref{eq:disorder-local} vanish. Since our proof assumes nothing beyond $\max_{i,j} K_{ij} \to 0$, we can also apply it in the Kac limit to kernels $K_{xy} \propto \gamma^d \psi(\gamma(x-y))$ as $\gamma \to 0$ at fixed $d$ once we normalize the equal row sums, which rescales $\beta$. In fixed finite dimension where $b > 0$ is fixed, however, Chatterjee~\cite[Theorem~1.6]{Cha09} proves that the nearest-neighbor bond overlap is not chaotic under $\rho = e^{-t}$ ($t \ge 0$), with $\mathbb{E}Q_{12} \ge C q e^{-t/(Cq)}$. If we translate Chatterjee's unit-variance couplings on a graph of maximum degree $D = 2d$ to our variance-$1/D$ normalization, then we find $q = \min\{\beta^2/D, 1/(4D^2)\} = \min\{\beta^2/(2d), 1/(16d^2)\}$, which tends to $0$ as $d \to \infty$ in agreement with $b \downarrow 0$ in~\eqref{eq:disorder-pointwise}.
\end{remark}

\subsection{Zero-field temperature chaos}

We next set $\rho = 1$ (common disorder $g^{(1)} = g^{(2)} = g$) at $h = 0$ and consider two distinct nonnegative inverse temperatures $0 \le \beta_1 < \beta_2$.

\begin{proposition}[High-temperature chaos]\label{prop:temp-chaos-ht}
Let $J = \sum_{j=2}^r a_j S^j$ ($a_2, \dots, a_r \ge 0$, $a_2, a_3 > 0$, $\sum_{j=2}^r a_j = 1$, $\hat{J}(\lambda) \ge 0$ on $[-1, 1]$) on any sequence of finite simple $D$-regular graphs with $D \to \infty$, and let $0 \le \beta_1 \le 1$ and $\beta_2 > \beta_1$ at $h = 0$. Sample $\sigma^1 \sim G_{V, \beta_1, 0}$ and $\sigma^2 \sim G_{V, \beta_2, 0}$ independently given the common disorder $g$, and let $o \in V$ be a uniformly random site independent of everything else. Then for both $T = S$ and $T = J$,
\[
 \lim_{D \to \infty} \mathbb{E}\Big\langle \big((T q^{12})_o\big)^2 \Big\rangle = 0 .
\]
On the torus $(\mathbb{Z}/L\mathbb{Z})^d$ ($L \ge 4$), the same holds at every fixed site $o$ uniformly in $L$.
\end{proposition}
\begin{proof}
At fixed disorder $g$ and site $o \in V$ we let $C_a^{(o)}(y, z) = \sqrt{T_{oy} T_{oz}}\, \langle \sigma_y \sigma_z \rangle_{G_{V, \beta_a, 0}}$ be the symmetric matrix for $a \in \{1, 2\}$. By conditional independence of replicas given $g$ we have
\[
 \Big\langle \big((T q^{12})_o\big)^2 \Big\rangle
 = \sum_{y, z \in V} T_{oy} T_{oz} \langle \sigma_y \sigma_z \rangle_{G_{V, \beta_1, 0}} \langle \sigma_y \sigma_z \rangle_{G_{V, \beta_2, 0}}
 = \operatorname{tr}\big(C_1^{(o)} C_2^{(o)}\big),
\]
and likewise $\langle ((T q^{aa'})_o)^2 \rangle = \operatorname{tr}((C_a^{(o)})^2)$ for two independent replicas at $\beta_a$. If we apply the Hilbert--Schmidt Cauchy--Schwarz inequality for any fixed $(g, o)$ and then Cauchy--Schwarz over $(g, o)$, then we obtain
\[
 \mathbb{E}\Big\langle \big((T q^{12})_o\big)^2 \Big\rangle
 \le \Big(\mathbb{E}\Big\langle \big((T q^{11'})_o\big)^2 \Big\rangle\Big)^{1/2}
     \Big(\mathbb{E}\Big\langle \big((T q^{22'})_o\big)^2 \Big\rangle\Big)^{1/2} .
\]
If $\beta_1 = 0$, then spins under $G_{V, 0, 0}$ are i.i.d.\ uniform in $\{-1, 1\}$, so we see that $\mathbb{E}\langle((Tq^{11'})_o)^2\rangle = \frac{1}{n}\sum_{o,y} T_{oy}^2 \le 1/D \to 0$. If $0 < \beta_1 \le 1$ at $h = 0$, then the SK Parisi measure at $(\beta_1, 0)$ is $\mu_{\beta_1, 0} = \delta_0$ and $m(\beta_1, 0) = 0$. By Theorem~\ref{thm3:collapse} we therefore obtain $\mathbb{E}\langle ((S q^{11'})_o)^2 \rangle = M_2 \to m(\beta_1, 0) = 0$ and $\mathbb{E}\langle ((J q^{11'})_o)^2 \rangle = \int \hat{J}(\lambda)^2\, d\nu_n \to m(\beta_1, 0) = 0$. In either case the first factor tends to $0$ as $D \to \infty$ while the second is $\le 1$.
\end{proof}

\begin{theorem}[Zero-field temperature chaos for fixed-range high-dimensional spin glasses]\label{thm:temp-chaos}
Let $J = \sum_{j=2}^r a_j S^j$ ($a_2, \dots, a_r \ge 0$, $a_2, a_3 > 0$, $\sum_{j=2}^r a_j = 1$, $\hat{J}(\lambda) \ge 0$ on $[-1, 1]$) on any sequence of finite simple $D$-regular graphs with $D \to \infty$ (in particular on tori $(\mathbb{Z}/L\mathbb{Z})^d$ with $L \ge 4$ in the thermodynamic-first limit). At $h = 0$, for every pair of distinct inverse temperatures $0 \le \beta_1 < \beta_2$ and a uniformly random site $o \in V$,
\[
 \lim_{D \to \infty} \mathbb{E}\Big\langle \big((J q^{12})_o\big)^2 \Big\rangle = 0
 \qquad\text{and}\qquad
 \lim_{D \to \infty} \mathbb{E}\Big\langle \big((S q^{12})_o\big)^2 \Big\rangle = 0 .
\]
On $(\mathbb{Z}/L\mathbb{Z})^d$, the same holds at every fixed site $o$ uniformly in $L$.
\end{theorem}

If $\beta_1 \le 1$, then Proposition~\ref{prop:temp-chaos-ht} proves both limits at once. In the low-temperature regime $1 < \beta_1 < \beta_2$ Section~\ref{sec3} synchronizes same-temperature overlaps alone, so mixed-temperature overlaps $(Jq^{12})_x$ need not stay constant across adjacent sites, and the cavity covariance that a single spin sees need not match the conditional spin-product overlap across a neighborhood.

In Appendix~\ref{app:chaos} we resolve that obstruction on a random $S$-neighborhood patch centered at a uniform site $o$ with neighbor $x \sim S(o,\cdot)$, where we let $X_{ij} = (Jq^{ij})_x$ be the cavity covariance and $U_{ij} = \E[\epsilon_i\epsilon_j \mid L, X]$ be the conditional site-product mark for the neighborhood empirical law $L$. Since $U$ depends on infinitely many labels through $L$, we approximate it by symmetrized empirical kernel ridge regression over disjoint auxiliary blocks, where spectral dominated convergence cancels the auxiliary cavity derivatives and yields the marked Gaussian integration-by-parts identity of Proposition~\ref{prop:patch}. By Schur-complement Gram rigidity in Lemma~\ref{lem:sec6-vanish} and Proposition~\ref{prop:sec6-triple}, if $X_{12} \neq 0$ had positive probability, then reoriented spin averages at $\beta_1$ and $\beta_2$ would share all scalar Parisi moments $c_{1,p}(q) = c_{2,p}(q)$, which contradicts $\beta_1 \neq \beta_2$ via~\cite[Lemma~9.3]{AL26}. Hence $X_{12} = 0$ is almost sure, and when we reflect the cavity Gaussian process on the first temperature's directing span we get $U_{12} = 0$ and $(Sq^{12})_o \to 0$ in $L^2$ by Corollary~\ref{cor:patch-S-chaos}.

\section{Discussion}\label{sec:discussion}

In Sections~\ref{sec:pressure}--\ref{sec:chaos} we have proved that Parisi's full replica symmetry breaking state structure holds in a class of fixed-range unperturbed spin glasses in the high-dimensional limit, which covers ultrametricity, Ruelle probability cascades, Poisson--Dirichlet weights, non-self-averaging of quenched local overlaps, and zero-field local disorder and temperature chaos. Unlike the Kac limit~\cite{FT04}, where the range diverges and local overlap convergence relies on a generic perturbation, $J = \tfrac{1}{2}(S^2 + S^3)$ keeps its radius fixed in any dimension. From in-support variance perturbations we get spectral collapse, and from its nonnegative symbol we get positive-semidefinite bin comparison. Since the non-self-averaging that we prove in Theorem~\ref{thm:intro-parisi}(c) is a property of local overlaps at a fixed site, it does not conflict with~\cite{NS96,SN13}, where spatially averaged overlap distributions of translation-covariant states or metastates are self-averaging in finite dimension.

In fixed finite dimension $d$ the low-temperature structure of short-range spin glasses is still open between Parisi RSB, the droplet scaling theory of Fisher and Huse~\cite{FH88}, and the chaotic-pairs and metastate pictures of Newman and Stein~\cite{BM87,CG07,NS98,SN13}. Four open problems arise naturally from our results.

\begin{openquestion}[Unperturbed state structure for the pure nearest-neighbor model $J = S$]\label{oq:nn}
On $(\Z/L\Z)^d$ with pure nearest-neighbor couplings $K = S$, Theorems~\ref{thm:intro-pressure} and~\ref{thm:intro-chaos}(a) prove the Parisi free energy and uniform local zero-field disorder chaos as $d \to \infty$. Does the unperturbed Gibbs measure of $K = S$ also satisfy local overlap synchronization ($M_2 - M_3 \to 0$), converge locally to the SK Ruelle probability cascade, and exhibit zero-field local temperature chaos?
\end{openquestion}

As we noted in Remark~\ref{rem3:NN}, first-order in-support perturbations on nearest-neighbor edges vanish identically by torus symmetry, yet the eigenvalue $\lambda = -1$ of $S$ on bipartite graphs also blocks the positive-semidefinite bin domination that we use in Appendix~\ref{app:transfer}.

\begin{conjecture}[Positive-field temperature chaos for fixed-range walk mixtures]\label{conj:field-chaos}
For every walk-mixture kernel $J = \sum_{j=2}^r a_j S^j$ satisfying the hypotheses of Theorem~\ref{thm:intro-parisi} and every external field $h \neq 0$, whenever $0 < \beta_1 < \beta_2$ are distinct inverse temperatures in the same disorder $g$, the local cross-temperature overlap $(J q^{12})_o$ concentrates on a single deterministic value as $D \to \infty$ (the high-dimensional analogue of the SK positive-field temperature-chaos expectation).
\end{conjecture}

In the SK model itself temperature chaos at $h \neq 0$ is known for generic even $p$-spin models~\cite{Pan16} and the zero-field SK case is proved in~\cite[\S9]{AL26}, yet to our knowledge it is still open for pure SK with $p = 2$. In Appendix~\ref{app:chaos} we use spin-flip symmetry and $\operatorname{supp}\mu_a = [0, Q_a]$ from~\cite{Lop26}, so if we want to extend two-array cavity rigidity to $h \neq 0$ then we will need a substitute for both.

\begin{openquestion}[Quantitative convergence rates in the degree $D$]\label{oq:rates}
Theorem~\ref{thm:disorder-chaos} gives an explicit uniform decay rate $\exp(-c_\rho \log(1/b)/\log\log(1/b))$ for zero-field local disorder chaos as $b = \max_{i,j} K_{ij} \to 0$. What are the sharp quantitative rates in $D$ for $|p_B(\beta,h) - \PSK(\beta,h)|$ and for local overlap synchronization $M_2 - M_3$?
\end{openquestion}

In Lemma~\ref{lem:round} we get an explicit $O(D^{-1/2} + b)$ rounding error, but both adaptive homogenization in Appendix~\ref{app:pressure} and the convex chord step in Section~\ref{sec3} are qualitative. Sharp rates in $D$ would clarify the crossover to large fixed dimension.

Since regime~(A) of Theorem~\ref{thm5:main} holds along any sequence of simple $D$-regular graphs with $D \to \infty$, compactness makes it uniform over all such graphs of degree $D$. For any $\varepsilon > 0$ there is $d_0 = d_0(\varepsilon, \beta, h, J)$ such that if $d \ge d_0$ and $L \ge 4$, then the law of $\mathcal{Q}_o^g$ at any fixed site of $(\Z/L\Z)^d$ is within $\varepsilon$ of the law of $Q_{\mu,h}^{\mathrm{RPC}}$ in a metric for weak convergence. As Franz and Toninelli note in the Kac limit~\cite[p.~8]{FT04}, such local mean-field behavior does not by itself imply long-range order.

\begin{openquestion}[Long-range replica symmetry breaking at large finite dimension $d$]\label{oq:finite-d}
For fixed sufficiently large $d < \infty$, do the infinite-volume Gibbs states (or metastates) of fixed-range walk-mixture models such as $J = \tfrac{1}{2}(S^2 + S^3)$ exhibit genuine long-range replica symmetry breaking in the sense of many pure states and a nontrivial distribution of spatially averaged overlaps?
\end{openquestion}

All of our theorems take $d \to \infty$ uniformly in $L$, yet whether that local cascade reflects genuine long-range RSB at fixed large $d$ is a central open bridge to finite-dimensional statistical mechanics~\cite{FH88,NS98,SN13}.

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, under author's supervision and steer, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini.

\appendix

\section{Technical proofs for the general-graph Parisi formula}\label{app:pressure}

In Appendix~\ref{app:pressure} we prove the query-history transfer, TAP duality, and Gaussian isoperimetry lemmas by which we finish the proof of Theorem~\ref{thm:pressure} from Section~\ref{sec:pressure}.

\subsection{Transferring a finite query history}

For any simple $D$-regular graph $G$ we let $B=A/D$ be its normalized walk matrix and we let $W_{ij}=A_{ij}g_{ij}/\sqrt D$ be the disorder matrix, where $W_{ji}=W_{ij}$ and $W_{ii}=0$. The normalized $\ell^p$ norm is $\|x\|_{p,n}=(n^{-1}\sum_i |x_i|^p)^{1/p}$. A polynomial history starts from a constant vector and builds a fixed finite list of vectors from coordinatewise polynomials in earlier vectors and products of earlier vectors with $W$. Its coefficients are deterministic and do not depend on $G$ or $D$, so the recursion \cite[(5.1)--(5.3)]{EA} is a polynomial history.

\begin{lemma}\label{lem:rooted}
Allow also products by $B$. The expectation of any fixed polynomial in the
history at a prescribed vertex differs from its counterpart on the
$D$-dimensional hypercube by $O(D^{-1})$, uniformly in the graph and vertex.
Every fixed absolute moment is uniformly bounded.
\end{lemma}
\begin{proof}
If we expand any monomial in the history, then we get a finite linear combination of sums over maps of rooted trees into $G$ that send the root to the prescribed vertex. Products identify roots of disjoint trees, yet multiplication by $W$ or $B$ attaches a new root that is joined to the old one by an edge of the matching type. The constant vector is a single vertex, and repeated vertex images are allowed.

When we group those maps by the partition into equal vertex images any quotient that contains a loop contributes $0$. For a loopless quotient we let $v$ be its vertex count, $e$ its number of distinct unordered edges, $a$ the number of $W$ factors, and $l$ the number of $B$ factors. If the expectation is nonzero then every edge carries an even number of $W$ factors, so $a$ is even, $a/2+l$ is an integer, and connectivity yields
\[
             v-1\le e\le a/2+l.
\]
For any injective realization of the quotient the expectation is a fixed Gaussian moment factor times $D^{-a/2-l}$, and since the quotient is connected a spanning tree allows $\le D^{v-1}$ realizations. Both $v-1$ and $a/2+l$ are integers, so any strict inequality drops a power of $D$ and contributes $O(D^{-1})$. In equality the quotient is a tree whose edges each carry either one $B$ or two copies of $W$, and the Gaussian moment factor is $1$. If $D>v$ and we assign children after their parents, then at any step we exclude $\le v$ vertices that we already assigned, and extra host edges impose no constraint. We therefore obtain between $(D-v)^{v-1}$ and $D^{v-1}$ realizations, so the equality contribution is $1+O(D^{-1})$ on both graphs.

Since there are finitely many partitions our expectation bound holds, and even powers yield the uniform moment bounds.
\end{proof}

For fixed $\beta>0$, $h>0$, and $\varepsilon>0$ we take the \emph{particular} hypercube construction of \cite[Proposition~5.2, \S5.9]{EA}, which uses a fixed number of polynomial steps \cite[(5.3)]{EA} and a bounded continuous terminal function $\theta$ whose values are in $(-1,1)$. At vertex $i$ we let $u_i$ be the history and we let $m_i=\theta(u_i)$ be the terminal coordinate. As in \cite[Lemma~5.4]{EA} we use $m$ itself as the last query and observe $Wm$, and we run those same functions on $G$. By \cite[Proposition~5.6]{EA} the hypercube history converges in moments to a finite-dimensional Gaussian $U$. By Lemma~\ref{lem:rooted} and Gaussian moment determinacy we get the same convergence in law at any root of $G$ uniformly in the root.

Thus $\mu_\varepsilon=\operatorname{Law}(\theta(U))$ is the law of \cite[Proposition~5.25 and \S5.9]{EA}, and since we need only that limiting law we use no graph transitivity.

For our energy comparison we let
\[
 L(W)=\sup_{\|y\|_\infty\le1}\|Wy\|_{2,n}.
\]
If $y$ is a sign vector then the centered Gaussian vector $Wy$ has expected squared Euclidean norm $n$ and its covariance is bounded above by $2I$, since
\[
 \operatorname{Var}(z^\top Wy)
    =D^{-1}\sum_{ij\in E}(z_i y_j+z_j y_i)^2\le 2\|z\|_2^2 ,
\]
where we count any edge once. By Gaussian concentration of the Euclidean norm, convexity in $y$, and a union bound over all signs we have $\mathbb P(L(W)>1+t)\le 2^n e^{-nt^2/4}$ for all $t>0$. Thus $\sup_G\mathbb E L(W)^2<\infty$ is finite, and by symmetry and duality we obtain
\begin{equation}\label{eq:dual}
             \|Wx\|_{1,n}\le L(W)\|x\|_{2,n}.
\end{equation}

\begin{lemma}\label{lem:tap}
Set $\kappa_i=1-m_i^2$ and write $\operatorname{ent}(s)$ for the binary
entropy with probabilities $(1\pm s)/2$, using natural logarithms. Then
\[
 \liminf_{D\to\infty}\frac1n\mathbb E\left[
 \frac{\beta}{2}m^\top Wm+h\sum_i m_i+
 \sum_i\operatorname{ent}(m_i)+\frac{\beta^2}{4}\kappa^\top B\kappa\right]
 \ge P_{\mathrm{SK}}(\beta,h)-\varepsilon .
\]
\end{lemma}
\begin{proof}
In the lower bound we compare the displayed functional to its hypercube counterpart, which obeys our bound by \cite[Proposition~5.2(a)]{EA}. The two site sums converge by bounded continuity. For any polynomial $F$ we let $F_i=F(u_i)$ and we write $F$ for its vector too. By Lemma~\ref{lem:rooted} we have $\mathbb E|m_i-F_i|^2\to\mathbb E|\theta(U)-F(U)|^2$ uniformly in the root. Polynomials are dense in Gaussian $L^2$, which is still true in the singular case if we restrict to the linear support, and the same holds for $1-\theta^2$. Since $\|B\|_{2\to2}\le 1$ we approximate both factors of $\kappa^\top B\kappa/n$ in mean square and invoke Lemma~\ref{lem:rooted} so that we transfer it.

For the $W$-term we replace the left factor $m$ by $F$, where after expectation and division by $n$ the error is at most
\[
  \big(\mathbb E\|m-F\|_{2,n}^2\big)^{1/2}
  \big(\mathbb E L(W)^2\big)^{1/2}.
\]
For this fixed $F$ the vector $WF$ is another polynomial query whose squared norm $\mathbb E\|WF\|_{2,n}^2$ is uniformly bounded. When we approximate the remaining $m$ by a second polynomial in $L^2$ and apply Cauchy--Schwarz, by Lemma~\ref{lem:rooted} the resulting polynomial expression has the same limiting expectation on both graphs. If we send the second approximation error to $0$ first we finish the proof.
\end{proof}

\subsection{Uniform tests against spatial fields}

\begin{lemma}\label{lem:net}
Let $T$ be symmetric stochastic with nonnegative entries and
$\operatorname{tr}T^2=o(n)$. For a fixed $C$, the image under $T$ of
$\{\|v\|_\infty\le C\}$ admits deterministic nets in $\|\cdot\|_{2,n}$
of vanishing mesh and cardinality $\exp(o(n))$. Net points may be clipped
to any coordinate interval containing the image.
\end{lemma}
\begin{proof}
The eigenspace of $T$ whose eigenvalues have modulus $\ge \alpha$ has dimension $\le \operatorname{tr}T^2/\alpha^2$, and on its orthogonal complement the projection of $Tv$ has normalized norm $\le C\alpha$. By a volume bound we cover the radius-$C$ ball in the first subspace at mesh $\alpha$ with $\le (1+2C/\alpha)^{\operatorname{tr}T^2/\alpha^2}$ points. If we pick $\alpha\downarrow 0$ slowly enough that the net size stays $\exp(o(n))$, then we get our deterministic net. Since clipping to a convex interval is nonexpansive, we may clip all net points and preserve the mesh.
\end{proof}

\begin{lemma}\label{lem:uniform}
For fixed $a,c,b_0\ge0$, set $\mathcal R=a\mathbf1+cB[0,b_0]^V$.
For every continuous $\Upsilon$ on $[-1,1]\times [a,a+cb_0]$ uniformly
Lipschitz in the second argument,
\[
 \mathbb E\sup_{r\in\mathcal R}|A_r(g)|\longrightarrow0,\qquad
 A_r(g)=\frac1n\sum_i\left(\Upsilon(m_i,r_i)
        -\int\Upsilon(s,r_i)\,\mu_\varepsilon(ds)\right).
\]
\end{lemma}
\begin{proof}
With $M=1+2\|\Upsilon\|_\infty$, over all deterministic $r$ in $[a,a+cb_0]^V$ we have $\sup_r|\mathbb E A_r|\to 0$ when we apply rootwise convergence on a finite mesh of scalar second arguments and use our uniform Lipschitz bound in $r$.

For any fixed $\rho\in(0,1/8)$ we combine Lemma~\ref{lem:rooted}, the moment bound on $L(W)$, and Markov's inequality so that we get a common event $\mathcal G$ whose probability is $\ge 1-\rho$. On $\mathcal G$ both $L(W)$ and the normalized fourth norms of all intermediate recursion vectors are $\le C_\rho$, and on $\mathcal G$ all functionals $A_r$ share a graph-independent modulus of continuity in $\|g-g'\|_2/\sqrt n$. Indeed if $g,g'\in\mathcal G$ and $x,x'$ are query inputs, then by Cauchy--Schwarz on the edge sum we have
\[
 \|Wx-W'x'\|_{1,n}\le C_\rho\|x-x'\|_{2,n}
   +\sqrt2\,\frac{\|g-g'\|_2}{\sqrt n}\|x'\|_{2,n},
\]
where the first term is from \eqref{eq:dual} and the second comes from the sum of squares that we used for $Wy$. By interpolation with the fourth-norm bound a small first norm forces a small second norm. For a coordinatewise polynomial we restrict inputs to a compact box where uniform continuity holds outside a coordinate fraction that is controlled by the mean-square input difference. The fraction outside that box is uniformly small by our fourth-moment bounds. On any exceptional set of fraction $u$ the mean-square output difference is $\le 4C_\rho^2\sqrt u$. Our inductive hypothesis on $\mathcal G$ is that any intermediate vector $u^{(t)}$ obeys $\|u^{(t)}(g)-u^{(t)}(g')\|_{2,n}\le\omega_t(\|g-g'\|_2/\sqrt n)$ for a graph-independent modulus $\omega_t$ with $\omega_t(0+)=0$. Since the recursion is finite and both $\theta$ on compact sets and $\Upsilon$ on its domain are uniformly continuous, we obtain our common modulus by induction.

For any fixed $\eta>0$ and any deterministic $r$ we let $m_r^*$ be a median of $A_r$ under the disorder law, where both $\mathcal G\cap\{A_r\le m_r^*\}$ and $\mathcal G\cap\{A_r\ge m_r^*\}$ have probability $\ge 3/8$. Since our modulus separates the first set from $\mathcal G\cap\{A_r>m_r^*+\eta\}$ by Euclidean distance $\ge \delta\sqrt n$ for a fixed $\delta>0$ and the same holds for the lower tail, by the Gaussian isoperimetric inequality we have
\[
 \mathbb P\big(\mathcal G\cap\{|A_r-m_r^*|>\eta\}\big)
        \le 2e^{-c_{\rho,\eta}n}
\]
for all large $n$. Thus $|m_r^*-\mathbb E A_r|\le \eta+2M(\rho+2e^{-c_{\rho,\eta}n})$. Since $\operatorname{tr}B^2=n/D$ we apply Lemma~\ref{lem:net} to $B$, take a union bound over the net inside $\mathcal G$, and pass to $\mathcal R$ by our Lipschitz bound in $r$. The complement of $\mathcal G$ costs $\le M\rho$ once regardless of the net size.

If we send $\eta\downarrow 0$ and then $\rho\downarrow 0$ we finish the proof.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:pressure}]
For $h,\beta>0$ our query history meets the hypotheses of \cite[Theorem~6.2]{EA}, which apply to any simple regular graph sequence by \cite[Remark~6.3]{EA}. For this history we let $\mathcal D(m)$ be the planted relative entropy of \cite[Definition~6.1]{EA}. By \cite[Lemma~7.2]{EA} our Lemma~\ref{lem:uniform} verifies \cite[(7.13)]{EA} with $\Upsilon(s,r)=\psi_s(r)$, $c=2\beta^2$, $b_0=1$, and any $a>0$, so by \cite[Theorem~7.5(b)]{EA} we obtain
\[
 \limsup_{D\to\infty}\frac{\mathbb E\mathcal D(m)}n
       \le \delta_\varepsilon :=
       \frac12\sup_{0\le s\le1}\Gamma_{\mu_\varepsilon}(s),
\]
where $\Gamma$ is defined in \cite[(7.8) and the preceding definition]{EA} and vanishes at $0$. Since $\mu_\varepsilon$ is within $\varepsilon$ of the Parisi center law in Wasserstein distance by \cite[Proposition~5.2(b)]{EA}, we have $\delta_\varepsilon\to 0$ by \cite[Corollary~7.6]{EA}. When we combine Lemma~\ref{lem:tap} with \cite[Theorem~6.2]{EA} we get
\[
 \liminf_{D\to\infty}p_B(\beta,h)\ge
 P_{\mathrm{SK}}(\beta,h)-\varepsilon-4\beta\sqrt{\delta_\varepsilon}.
\]
If we send $\varepsilon\downarrow 0$ and pair this bound with the upper bound of \cite[Proposition~4.1]{EA}, then we get convergence along any sequence. If uniformity over regular graphs failed then we would find degrees tending to infinity and a graph at each degree whose pressure error stays bounded away from $0$, which contradicts what we proved along that sequence. By Lemma~\ref{lem:round} and the covariance comparison of Section~\ref{sec:pressure} we transfer the limit from $B$ to $K$.

At $\beta=0$ both pressures are $\log(2\cosh h)$, and global spin reversal covers $h<0$. Since $|\partial_h p_K|\le 1$ the limiting SK pressure is also $1$-Lipschitz in $h$. The error at $h=0$ is therefore bounded by the error at any $h>0$ plus $2h$, which gives convergence at zero field. By Gaussian integration by parts we also have
\[
 \partial_\beta p_K=\frac{\beta}{n}\sum_{i<j}K_{ij}
 \big(1-\mathbb E\langle\sigma_i\sigma_j\rangle^2\big)
 \in[0,\beta/2].
\]
Those common Lipschitz bounds and a finite parameter net yield uniform convergence on compact sets.

For the ground-state energy we let $e_K(h)$ be the mean maximum per site. Comparing the largest summand with the whole sum gives $0\le p_K(\beta,\beta h)/\beta-e_K(h)\le(\log 2)/\beta$, and the same bound holds for SK in the thermodynamic limit. If we take the graph limit at fixed $\beta$ and then send $\beta\to\infty$ we obtain uniform convergence on any compact interval of $h$.
\end{proof}

\section{Partition lists, constrained comparison, and exponential bounds}\label{app:transfer}

In Appendix~\ref{app:transfer} we construct our deterministic partition lists, prove the fixed-partition Gaussian comparison, and derive the exponential bounds by which we establish Proposition~\ref{prop:transfer} and Corollaries~\ref{cor:positivity}--\ref{cor:root}.

For spatial tests we use a stronger formulation where we write $(x,y)_n=n^{-1}x^\top y$. We consider any deterministic family $\mathcal Y_n$ of spatial weights that are bounded in absolute value by $1$ and admit a $\|\cdot\|_{2,n}$-net of mesh $o(1)$ and cardinality $\exp(o(n))$. The weight vector may be chosen from $\mathcal Y_n$ after we observe the spin configurations. By Lemma~\ref{lem:net} the set $T[-1,1]^V$ is an example since $\operatorname{tr}T^2\le n/D$. If we apply a fixed continuous function with values in $[-1,1]$ coordinatewise to finitely many such families we preserve the net property. Indeed we can form a product net and invoke uniform continuity outside the vanishing fraction of coordinates where an input error exceeds the square root of the mesh.

\subsection{Deterministic lists of partitions}

For fixed $0<\kappa<1$ we construct deterministic lists of $\exp(o(n))$ partitions into $\le m=m(k,\kappa)$ nonempty bins, and we let $\Pi$ be bin averaging, which is the orthogonal projection onto bin-constant vectors. Uniformly on the list for both $T=S$ and $T=J$ we require
\begin{equation}\label{eq:cut}
 e_T(\Pi):=\frac1n\sum_{x,y}T_{xy}
            \mathbf1_{\{x,y\ {\rm in\ different\ bins}\}}=o(1),
\end{equation}
and with annealed probability tending to $1$ we require some partition on the list to satisfy, for $T=S,J$ and all $a<b$,
\begin{equation}\label{eq:within}
 \|Tq^{ab}-\Pi q^{ab}\|_{1,n}\le 3\kappa .
\end{equation}
From Lemma~\ref{lem:net} we approximate all profiles $Sq^{ab}$ by a fixed vanishing-mesh net. For the actual profiles mean absolute differences across edges sampled with weights $T_{xy}/n$ tend to $0$ in probability by Corollary~\ref{cor3:sync}, and by stochasticity the same holds for the net approximations up to twice the mesh. We pick a deterministic threshold that tends to $0$ slowly enough that all approximation differences lie below it with probability tending to $1$, and we keep the net tuples that pass that test. We then round any profile into intervals of width $\kappa$ with a uniform offset in $[0,\kappa)$, where for any edge the splitting probability is $\le$ the sum of its profile differences divided by $\kappa$. On any retained tuple we choose offsets whose value of $e_S+e_J$ is no larger than its expectation, which guarantees~\eqref{eq:cut}. The joint interval labels define the bins, yet if $k=1$ we take a single bin.

For any vector $w$ with $\|w\|_\infty\le 1$, by symmetry, the cut bound~\eqref{eq:cut}, and duality we obtain
\begin{equation}\label{eq:comm}
 \|(T-I)\Pi w\|_{1,n}\le2e_T(\Pi),\qquad
 \|\Pi(T-I)w\|_{1,n}\le2e_T(\Pi).
\end{equation}
For any selected profile $Sq^{ab}$ the mean absolute difference from its bin average is $\le \kappa$ plus twice the mesh. By~\eqref{eq:comm} with $T=S$ and Corollary~\ref{cor3:sync} for $Jq^{ab}-Sq^{ab}$ we prove~\eqref{eq:within}.

Crucially the partition list is fixed before we sample the spins.

\subsection{Comparison on a fixed partition}

With the diagonal of $J$ included via the independent random constant of Section~\ref{sec:pressure}, the matrix $J$ is positive semidefinite. For any partition on the list and any $w$ with $\|w\|_\infty\le 1$ we have
\begin{equation}\label{eq:psd}
 (w,Jw)_n\ \ge\ 2(w,J\Pi w)_n-(\Pi w,J\Pi w)_n-o(1)
       \ \ge\ (w,\Pi w)_n-o(1).
\end{equation}
We get the first inequality when we expand the quadratic form at $w-\Pi w$ via the lower spectral bound, and we get the second from~\eqref{eq:comm}. That bound is uniform over \emph{all} such $w$, yet for products inside a single tuple that satisfies~\eqref{eq:within} we also obtain the reverse bound with error $3\kappa$.

For a variance kernel $K$ we let $G_K$ be its Gibbs law. We also let $p_K^{[k]}(\mathcal A)$ be the expectation of the normalized log partition function of $k$ replicas in the \emph{same} disorder restricted to a nonempty deterministic set $\mathcal A$, normalized by $n$. By the one-sided comparison for positive semidefinite kernels of Guerra and Toninelli~\cite{GT03} (see also~\cite{FT04}) on any subset of~\eqref{eq:within} we obtain
\begin{equation}\label{eq:restrict}
 p_J^{[k]}(\mathcal A)
       \le p_\Pi^{[k]}(\mathcal A)+\tfrac34\beta^2 k^2\kappa+o(1).
\end{equation}
For the proof of~\eqref{eq:restrict} we interpolate the two Gaussian energies with independent disorder and coefficients $\sqrt t$ and $\sqrt{1-t}$, where $J$ sits at $t=1$. The derivative is $\beta^2/4$ times the expected sum over $a,b$ of the difference between the $(J-\Pi)$ quadratic forms in normalized inner product on $\sigma^a\sigma^b$ and on $\sigma^a\tau^b$, where $\sigma$ and $\tau$ are independent restricted tuples given the interpolating disorder. The first quadratic form is $\le 3\kappa$ and is $0$ on the diagonal. The second is $\ge -o(1)$ by~\eqref{eq:psd}, which needs no synchronization between $\sigma$ and $\tau$.

At fixed $\kappa$ we have $p_\Pi(\beta,h)=P_{\mathrm{SK}}(\beta,h)+o(1)$ uniformly over the list since the $\Pi$-system splits into independent SK systems on $\le m$ bins and the volume in small bins vanishes. For $J$ the same limit is Theorem~\ref{thm:pressure}. Suppose that for any partition on the list a deterministic event $\mathcal B_\Pi$ obeys
\begin{equation}\label{eq:exp}
       \mathbb E G_\Pi^{\otimes k}(\mathcal B_\Pi)\le e^{-\gamma n}
\end{equation}
for all large $n$, where $\gamma>0$ is independent of $\kappa$. Then for all small enough fixed $\kappa$, with annealed probability tending to $1$, no partition satisfies both~\eqref{eq:within} and $\mathcal B_\Pi$ under $G_J^{\otimes k}$. Indeed we let $\mathcal A$ be their intersection, where we omit empty intersections. By Jensen's inequality we have $p_\Pi^{[k]}(\mathcal A)-kp_\Pi\le -\gamma$, and by~\eqref{eq:restrict} the mean of $n^{-1}\log G_J^{\otimes k}(\mathcal A)$ is $\le -\gamma/2$ for small $\kappa$ and large $n$. Since $\sum_{i<j}J_{ij}\le n/2$ that random variable has Gaussian Lipschitz constant $\le 2\beta k/\sqrt{2n}$. By Gaussian concentration and a union bound over the list outside a disorder set whose probability vanishes the sum of those probabilities is $\le \exp(o(n)-\gamma n/4)$.

\subsection{Two exponential estimates}

For any fixed $\delta_1>0$ and any family $\mathcal Y_n$ as at the start of Appendix~\ref{app:transfer}, we prove that the event
\begin{equation}\label{eq:mask}
     \sup_{y\in\mathcal Y_n}|(y,f-\Pi f)_n|>\delta_1
\end{equation}
obeys~\eqref{eq:exp}. Under annealed $G_\Pi^{\otimes k}$ the tuple law is invariant under independent permutations within bins, which lets us apply independent uniform bin permutations to a fixed realization of $f$. For fixed $y$ the resulting statistic has mean $0$. If we expose one permutation image at a time, then we can couple two choices by transposing two images in that bin, which changes it by $\le 4/n$. By Azuma's inequality across $\le n$ steps we obtain an exponential bound that is independent of the partition, and a net with Cauchy--Schwarz (since $\|f-\Pi f\|_{2,n}\le 2$) gives~\eqref{eq:exp} with an exponent that depends on $\delta_1$ alone. We may always take closed weight families on compact coordinate boxes. If we include $S[-1,1]^V$ and $J[-1,1]^V$ in $\mathcal Y_n$, then by symmetry, duality, and~\eqref{eq:comm} we have outside~\eqref{eq:mask} that
\begin{equation}\label{eq:row}
      \|Tf-\Pi f\|_{1,n}\le\delta_1+2e_T(\Pi),\qquad T=S,J .
\end{equation}

For any fixed $\delta_2>0$ we let $\eta_*$ be the constraint width of \cite[Lemma~3.4]{AL26} for $\delta_2$ and our construction, and we call a bin bad if its averages satisfy
\[
     \max_{a<b}|(\Pi q^{ab})_x-M_{ab}|<\eta_*,
         \qquad |(\Pi f)_x-c|>\delta_2
\]
for $x$ in that bin. Under annealed $G_\Pi^{\otimes k}$ those events are independent across bins, and on a bin of size $b'$ the probability is $\le C\exp(-c_0 b')$ by \cite[Lemma~3.4]{AL26} if we enlarge $C$ for small sizes. For any $\rho>0$ summing over subcollections of the $\le m$ bins bounds the probability that bad bins cover $\ge \rho n$ vertices by $(1+C)^m\exp(-c_0\rho n)$, which for every fixed $\kappa$ gives~\eqref{eq:exp} with exponent $c_0\rho/2$ independent of $\kappa$.

\begin{proof}[Proof of Proposition~\ref{prop:transfer}]
For the given $\delta>0$ we let $\delta_2=\delta/2$ and $\eta_0=\eta_*/2$. By our fixed-partition comparison, for any $\delta_1,\rho>0$ and small enough fixed $\kappa$, with probability tending to $1$ there is an admissible partition that obeys~\eqref{eq:row} and has bad volume fraction $\le \rho$. By Markov's inequality on the deterministic discrepancies in~\eqref{eq:within} and~\eqref{eq:row} the fraction of vertices in the event of~\eqref{eq:local} is at most
\[
 \rho+\frac{6\binom{k}{2}\kappa}{\eta_*}
                   +\frac{2(\delta_1+2e_T(\Pi))}{\delta}.
\]
We send $n\to\infty$ first, then $\kappa\downarrow 0$, and then $\delta_1,\rho\downarrow 0$. Neither our partition list, our Gaussian comparison, nor $\gamma,m$ depends on $M$ or $P_0$; only the constants from \cite[Lemma~3.4]{AL26} depend on the construction, yet they are uniform over all admissible $M$ and $P_0$.
\end{proof}

\subsection*{Proof of Corollary~\ref{cor:positivity}}
\begin{proof}
Positivity $q_0>0$ comes from the scalar support and martingale identities as in \cite[proof of Proposition~4.6, Step~2]{AL26}. For the two-replica comparison we call a bin bad if its overlap is $\le q_0-\delta/2$. In a bin of size $b'$ its annealed SK probability is $\le C\exp(-c b')$ by \cite[Theorem~7(i), (29)]{WChen}, which matches \cite[(4.21)]{AL26}. Indeed we take inverse temperature $1$ in \cite[Theorem~7(i)]{WChen}, quadratic coefficient $\beta/\sqrt 2$, all other coefficients $0$, and field $h$, so $\xi(s)=\beta^2 s^2/2$ is even, convex, and nonzero, yet the common diagonal term leaves the Gibbs weights unchanged. As in our second exponential estimate bin independence yields~\eqref{eq:exp} for bad volume fraction $\ge \rho$. Outside that event and under~\eqref{eq:within} the fraction of vertices in the displayed event of Corollary~\ref{cor:positivity} is $\le \rho+6\kappa/\delta$, so our comparison and the same successive limits finish the proof.

If we take open sublevel sets and countably many thresholds, then any subsequential limiting local array satisfies $R_o^{ab}(T)\ge q_0$ for all distinct labels at once.
\end{proof}

\subsection*{Proof of Corollary~\ref{cor:root}}
\begin{proof}
Let $y_x$ be a fixed bounded continuous cylinder function of the indicated row averages at $x$ (the same function at every $x$), scaled so that $|y_x|\le 1$. The spatial vectors $y$ form a family $\mathcal Y_n$ of the type in~\eqref{eq:mask}, even when some arguments come from other temperatures. We apply our comparison to the given same-temperature tuple alone and take the supremum over all of $\mathcal Y_n$, so integrating out extra replicas leaves our bound unchanged. If we combine~\eqref{eq:mask} with~\eqref{eq:row} and send $\delta_1\downarrow 0$, then we get
\[
          \mathbb E\langle y_o(f_o-(Jf)_o)\rangle\longrightarrow0 .
\]
If we pick $f=q^{ab}$, then we obtain the second assertion. For the first we multiply a nonnegative continuous cylinder test by a continuous cutoff that is supported inside the open constraint and replace $f_o$ by $(Jf)_o$ via the display we proved. By Proposition~\ref{prop:transfer} the absolute value of the limiting integral of $f_o-c$ against that test is $\le \delta$ times the integral of the test. Continuous approximation from within the constraint and the monotone class theorem then give our conditional bound, where all errors in the root replacement involve the same-temperature tuple alone.
\end{proof}

\section{Cavity proofs of the local Parisi structure}\label{app:parisi}

Here we gather our finite-volume inputs, prove the cosh-transfer and cavity-covariance lemmas, and complete the proof of Theorem~\ref{thm5:main} from Section~\ref{sec5}.

\subsection{Preliminary estimates}

On any finite simple $D$-regular graph with uniform root $o\in V_n$ we apply Theorem~\ref{thm3:collapse} and Corollary~\ref{cor3:sync} to $f=\hat J$ and to the walk weights $J$ and $S^r$ from Section~\ref{sec3}. That yields
\begin{equation}\label{eq5:sync}
\E_o\E\la(R^{ab}_o)^2\ra\to m,\qquad
\E_o\sum_UJ_{oU}\,\E\la(R^{ab}_o-R^{ab}_U)^2\ra=\tfrac2n\E\la(Jq^{ab})\cdot(I-J)(Jq^{ab})\ra\to0,
\end{equation}
\begin{equation}\label{eq5:syncz}
\E_o\sum_y (S^r)_{oy}\,\E\la(R^{ab}_o-R^{ab}_y)^2\ra\to0\quad(0\le r\le K),\qquad \E_o\E\la(R^{ab}_o-(Sq^{ab})_o)^2\ra\to0 .
\end{equation}
By~\eqref{eq:moments} the first quantity in~\eqref{eq5:sync} is $\int\hat J(\lambda)^2\,d\nu_n\to m\hat J(1)^2=m$, yet the second is $2\int\hat J^2(1-\hat J)\,d\nu_n\to 0$ since $\hat J(0)=0$ and $1-\hat J(1)=0$. The two limits in~\eqref{eq5:syncz} come from Corollary~\ref{cor3:sync}(2) (for $p(S)=S^r$) and Corollary~\ref{cor3:sync}(1). In regime~(B) on $\Lambda=(\Z/L\Z)^d$ Corollary~\ref{cor3:torus} also yields $\sup_{|z|_1\le K}\E\la(R^{ab}_x-R^{ab}_{x+z})^2\ra\to 0$ uniformly over displacements of bounded $\ell^1$ graph length.

From Section~\ref{sec:transfer} we import Proposition~\ref{prop:transfer} with $T=J$, which is the local counterpart of \cite[Lemma~3.4]{AL26}. For a fixed one-group or two-group construction of \cite[\S3.1]{AL26} with $d_0$ replicas, overlap matrix $M$, spin monomial $P_0$, and scalar coefficient $c$ from \cite[Lemma~3.2]{AL26}, and for any tuple $t=(i_1,\dots,i_{d_0})$ of distinct labels, we set
\[
A^t_o(P_0):=\sum_UJ_{oU}\,P_0(\sigma^{i_1}_U,\dots,\sigma^{i_{d_0}}_U),\qquad
C^t_\eta(M):=\big\{\max_{a<b}|R^{i_ai_b}_o-M_{ab}|<\eta\big\}.
\]
Since Proposition~\ref{prop:transfer} holds at a uniform root $o\in V_n$ on arbitrary finite simple $D$-regular graphs, for any $\delta>0$ there is $\eta_0=\eta_0(\beta,d_0,\delta)>0$ that is uniform over the overlap levels and over $P_0$ in our construction such that for all $0<\eta\le\eta_0$,
\begin{equation}\label{eq5:input4}
\lim\ \E_o\E\,G^{\otimes d_0}\big(C^t_\eta(M)\cap\{|A^t_o(P_0)-c|>\delta\}\big)=0 .
\end{equation}

\subsection{One-site cavity decomposition}
At any fixed site $U\in V_n$ we split the Hamiltonian as
\[
H(\sigma)=H^{(-U)}(\sigma^{(-U)})+\sigma_U\,z_U(\sigma^{(-U)}),\qquad z_U(\sigma^{(-U)})=\sum_{y\ne U}\sqrt{J_{Uy}}\,g_{\{U,y\}}\,\sigma_y ,
\]
where $H^{(-U)}$ collects all pairs that do not contain $U$. Since $H$ consists of pairs alone, there is no self-interaction term, and $H^{(-U)}$ is independent of $z_U$. Given $H^{(-U)}$ the cavity field $z_U$ is centered Gaussian on $\{-1,1\}^{V_n\setminus\{U\}}$ with
\begin{equation}\label{eq5:cavcov}
\begin{aligned}
\E[\beta z_U(\sigma^a)\,\beta z_U(\sigma^b)\mid H^{(-U)}]
  &=\beta^2\sum_{y\ne U}J_{Uy}\sigma^a_y\sigma^b_y=:\beta^2\widetilde R^{ab}_U,\\
\operatorname{Var}(\beta z_U(\sigma)\mid H^{(-U)})
  &=\beta^2(1-J_{UU})\le\beta^2 .
\end{aligned}
\end{equation}
We let $G^{(-U)}$ be the Gibbs measure of $\beta H^{(-U)}+h\sum_{y\ne U}\sigma_y$. Summing over $\sigma_U$ gives us
\begin{equation}\label{eq5:reweight}
G(\sigma^{(-U)},\epsilon)=G^{(-U)}(\sigma^{(-U)})\,\frac{e^{\epsilon(h+\beta z_U(\sigma^{(-U)}))}}{2Z_U},\qquad
Z_U=G^{(-U)}\big[\cosh(h+\beta z_U)\big]\ge1 .
\end{equation}
In contrast with \cite[Lemma~4.1]{AL26}, this identity is exact and has no remainder term.

\begin{lemma}[Cosh transfer]\label{lem5:cosh}
For every site $U\in V_n$, every $k\ge1$, and every measurable $E:(\{-1,1\}^{V_n\setminus\{U\}})^k\to[0,M]$,
\[
\E\big[(G^{(-U)})^{\otimes k}(E)\big]\le e^{k|h|+k^2\beta^2}\big(M\,\E[G^{\otimes k}(E)]\big)^{1/2},
\]
where $G^{\otimes k}(E)$ is computed under the marginal of $G$ on $\{-1,1\}^{V_n\setminus\{U\}}$.
\end{lemma}
\begin{proof}
By~\eqref{eq5:reweight} and $\cosh(h+\cdot)\ge 1$, we have $(G^{(-U)})^{\otimes k}(E)\le Z_U^k\,G^{\otimes k}(E)$. Using Jensen's inequality, $\cosh^{2k}(x)\le\cosh(2kx)$, and~\eqref{eq5:cavcov}, we find
\begin{align*}
\E[Z_U^{2k}]
 &\le \E\,G^{(-U)}\big[\E[\cosh^{2k}(h+\beta z_U)\mid H^{(-U)}]\big] \\
 &\le \E\,G^{(-U)}\big[\E[\cosh(2k(h+\beta z_U))\mid H^{(-U)}]\big]
 \le e^{2k|h|+2k^2\beta^2}.
\end{align*}
Cauchy--Schwarz and $0\le G^{\otimes k}(E)\le M$ then finish the proof.
\end{proof}

\begin{lemma}[Cavity covariance is the local overlap]\label{lem5:cavsync}
Let $o\in V_n$ be uniform, and conditional on $o$ let $U$ have law $J(o,\cdot)$, independent of $g$. For all $a\ne b$,
\[
\E_o\E_U\,\E\big\la|\widetilde R^{ab}_U-\widetilde R^{ab}_{o}|^2\big\ra_{G^{(-U)}}\longrightarrow0,\qquad
\widetilde R^{ab}_o:=\sum_{y\ne U}J_{oy}\sigma^a_y\sigma^b_y .
\]
Moreover $|\widetilde R^{ab}_U-R^{ab}_U|\le J_{UU}\le1/D$ and $|\widetilde R^{ab}_o-R^{ab}_o|\le J_{oU}\le1/D$ deterministically.
\end{lemma}
\begin{proof}
The deterministic bounds are immediate from our definitions, and combined with~\eqref{eq5:sync} they give $\E_o\E_U\E\la|\widetilde R_U-\widetilde R_o|^2\ra\to 0$ under the full measure. For any fixed $\delta>0$ we apply Lemma~\ref{lem5:cosh} pointwise for any pair $(o,U)$ with $k=2$ and $M=1$ to the indicator of $\{|\widetilde R_U-\widetilde R_o|^2>\delta\}$, which depends on $\sigma^{(-U)}$ alone. If we average over $(o,U)$ and apply Cauchy--Schwarz in $(o,U)$, then we see that the reduced probability of that event tends to $0$, and since $|\widetilde R_U-\widetilde R_o|\le 2$ our lemma follows.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm5:main}]
In regime~\textup{(A)} we prove the theorem for any sequence of finite simple $D$-regular graphs at a uniform root $o\in V_n$. By translation invariance of the disorder on $\Lambda=(\Z/L\Z)^d$ any single-site statement in regime~\textup{(B)} at a fixed site $o\in\Lambda$ has the same law as in regime~\textup{(A)}. Our multi-site torus conclusions come from Corollary~\ref{cor3:torus} in the reduction that we establish next.

For the multi-site reduction by~\eqref{eq5:syncz} and the triangle inequality (and Corollary~\ref{cor3:torus} in regime~\textup{(B)} when we translate $x_1^{(d)}$ to $o$) every entry of $R_{x_j}$ is $L^2$-close to the matching entry of $R_o$. Since $S$ is symmetric stochastic the marginal law of $x_j$ in regime~\textup{(A)} is uniform on $V_n$, so by~\eqref{eq5:syncz} we obtain that $(Sq)_{x_j}$ is $L^2$-close to $R_{x_j}$ and thus to $R_o$. Both~\textup{(a)} and~\textup{(c)} for several sites follow from our one-site statements at $o$. In the Stone--Weierstrass step we apply that $L^2$ closeness to all replica blocks where $(o,x_1,\dots,x_p,g)$ is jointly random in regime~\textup{(A)} and $g$ is random in regime~\textup{(B)}.

For the successor representation we pass by compactness to a subsequence along which the law of $\widetilde R_o$ under $\E_o\E_U\E(G^{(-U)})^{\otimes\infty}$ and the law of $(R_o,(\sigma^a_U)_{a\ge1})$ under $\E_o\E_U\E\,G^{\otimes\infty}$ converge jointly. We call those limits the predecessor and the successor. If we add $J_{oU}\ge 0$ to the diagonal of $\widetilde R_o$ so that its diagonal moves from $1-J_{oU}$ to $1$, then positive semidefiniteness is preserved and diagonal entries shift by $\le 1/D$. By the Dovbysh--Sudakov representation~\cite{DS84,Pan10DS} the limiting exchangeable positive semidefinite array with unit diagonal admits a predecessor directing measure $G$.

For fixed $n_0\ge 1$, signs $e_1,\dots,e_{n_0}$, a bounded continuous cylinder function $F$ of $(R^{ab})_{a<b\le n_0}$, and $k_{\rm aux}\ge 1$ we condition on $(H^{(-U)},o,U)$ and on $n_0+k_{\rm aux}$ reduced replicas. By~\eqref{eq5:cavcov} the cavity-field vector $(\beta z_U(\sigma^a))$ has covariance $\Sigma^{\rm cav}$ whose off-diagonal entries are $\beta^2\widetilde R^{ab}_U$ and whose diagonal is $\beta^2(1-J_{UU})$. Alongside it we let $\Sigma^{\rm loc}$ be the matrix whose off-diagonal entries are $\beta^2\widetilde R^{ab}_o$ and whose diagonal is $\beta^2$. Both matrices lie in the compact set of positive semidefinite matrices whose diagonals are $\le \beta^2$, since $\Sigma^{\rm loc}$ adds a nonnegative diagonal matrix from $\sum_{y\ne U}J_{oy}\le 1$ to the positive semidefinite reduced local overlap array. By Lemma~\ref{lem5:cavsync} we have $\E_o\E_U\E\la|\Sigma^{\rm cav}_{ab}-\Sigma^{\rm loc}_{ab}|^2\ra_{G^{(-U)}}\to 0$, and the diagonals differ by $\le \beta^2/D$.

In the auxiliary-replica approximation of \cite[Appendix~B.4]{AL26} we replace $Z_U^{-n_0}$ in~\eqref{eq5:reweight} by
\[
\left(\frac{1}{k_{\rm aux}}\sum_{j=1}^{k_{\rm aux}}\cosh\big(h+\beta z_U(\tau^j)\big)\right)^{-n_0}.
\]
That step uses $Z_U\ge 1$ and the variance bound in~\eqref{eq5:cavcov} alone, and its error is $\le C_{\beta,h,n_0}\|F\|_\infty k_{\rm aux}^{-1/2}$ uniformly in $G_n$, $o$, and $U$. When we integrate out the Gaussian vector we get a bounded continuous, hence uniformly continuous, function of the covariance on our compact set, so replacing $\Sigma^{\rm cav}$ by $\Sigma^{\rm loc}$ costs $o(1)$. Since $|R_o-\widetilde R_o|\le 1/D$, weak convergence of $\widetilde R_o$ applies, and we let $k_{\rm aux}\to\infty$ as in \cite[proof of Lemma~4.1 and App.~B.4]{AL26}.

Thus the successor is the cavity representation \cite[(4.1)--(4.2)]{AL26} of the predecessor with $\kappa(q)=\beta^2 q$ and field $h$. That proves~\textup{(e)} apart from cavity invariance of $\widehat G$, which we deduce via~\cite[Cor.~1.6]{AL26} after we identify the successor law.

In the next five items we confirm the successor hypotheses of \cite[Sections~4--7]{AL26}:
\begin{enumerate}
\item[(i)] \emph{Energy identity \cite[(4.4)]{AL26}.} By~\eqref{eq5:sync} we have $\E[R_{12}\kappa(R_{12})]=\beta^2\lim\E_o\E\la(R^{12}_o)^2\ra=\beta^2 m=\int q\,\kappa(q)\,\mu(dq)=B_\mu$.
\item[(ii)] \emph{Site--overlap identity \cite[(4.5)]{AL26}.} Since $U$ has law $J(o,\cdot)$ given $o$ and is independent of $(g,\sigma)$, we have the finite-volume identity
\[
\E_o\E_U\E\la F(R_o)\,\sigma^1_U\sigma^2_U\ra=\E_o\E\Big\la F(R_o)\sum_UJ_{oU}\,q^{12}_U\Big\ra=\E_o\E\la F(R_o)R^{12}_o\ra .
\]
In the limit we obtain $\E[F(R)\epsilon^1\epsilon^2]=\E[F(R)R_{12}]$, and when we condition on $G$, $Y$, and $(v^a)_{a\ge1}$ we get $\E[F(R)M_1M_2]=\E[F(R)R_{12}]$ for bounded continuous $F$, hence for bounded Borel $F$ by measure uniqueness.
\item[(iii)] \emph{Conditional moment bounds \cite[(4.19)]{AL26}.} For a fixed construction, $\delta>0$, $0<\eta\le\eta_0$ from~\eqref{eq5:input4}, a tuple $t$, and a nonnegative continuous cylinder function $T$ we let $\chi(R)=\min\{1,(\eta-\max_{a<b}|R^{i_ai_b}-M_{ab}|)_+\}$ be the cutoff. If $d_0=1$ we read the empty maximum as $0$, so $\chi\equiv\min\{1,\eta\}$ is a positive constant that cancels on both sides. By conditional independence of $U$ we have
\[
\E_o\E_U\E\la T(R_o)\chi(R_o)\big(P_0(\sigma^{i_1}_U,\dots,\sigma^{i_{d_0}}_U)-c\big)\ra=\E_o\E\la T(R_o)\chi(R_o)\big(A^t_o(P_0)-c\big)\ra .
\]
If we split on $\{|A^t_o-c|\le\delta\}$ and its complement where $|A^t_o-c|\le 2$, and we use that $\chi>0$ holds on $C^t_\eta(M)$ alone, then we obtain
\[
\big|\E_o\E_U\E\la T\chi(P_0(\sigma_U)-c)\ra\big|\le\delta\,\E_o\E\la T\chi\ra+2\|T\|_\infty\,\E_o\E\,G^{\otimes d_0}\big(C^t_\eta(M)\cap\{|A^t_o-c|>\delta\}\big),
\]
whose last term vanishes by~\eqref{eq5:input4}. In the limit we get $|\E[T(R)\chi(R)(Z_t-c)]|\le\delta\,\E[T(R)\chi(R)]$ for $Z_t=P_0(\epsilon^{i_1},\dots,\epsilon^{i_{d_0}})$, so as in \cite[Prop.~4.6, Step~1]{AL26} we obtain $|\E[Z_t\mid\mathcal R]-c|\le\delta$ a.s.\ on $C^t_\eta(M)$. Since $\eta_0$ is independent of the levels and of $P_0$, we intersect over rational parameters, constructions, tuples, and $\delta=2^{-k}$ and obtain all bounds at once.
\item[(iv)] \emph{Nonzero-field positivity \cite[(4.21)]{AL26}.} For $h\ne 0$ Corollary~\ref{cor:positivity} with $T=J$ transfers \cite[Theorem~7(i), (29)]{WChen} across bins at a uniform root $o$ and implies $R_{12}\ge q_0=\min\operatorname{supp}\mu$ a.s.\ in the limiting successor array, which gives the positivity input for \cite[Proposition~4.6, Step~2]{AL26}.
\item[(v)] \emph{Zero-field flip symmetry.} If $h=0$ then $H(-\sigma)=H(\sigma)$, so flipping any finite set of replicas preserves both the finite-volume array law and its limit.
\end{enumerate}

If $h = 0$ and $\beta \le 1$ then $\mu = \delta_0$ and property~(i) gives $\E[R_{12}^2] = m = 0$, so $R = 0$ a.s.\ and the law is $\Law(R^{\delta_0,0})$. Hence we may assume $Q > 0$. Although \cite[Lemma~4.1]{AL26} is stated for a physical SK overlap law and a physical predecessor, the proofs of \cite[Lemmas~4.3--4.5, Proposition~4.6, Propositions~5.4--5.6, Proposition~6.1, and Section~7]{AL26} never invoke physicality of $G$. Those proofs rely on $G$ \emph{solely} through the Gaussian cavity representation~\cite[(4.1)--(4.2)]{AL26}, which gives $\widehat G\propto\cosh(h+Y)\,a\,G$ and $G\sim\widehat G$, and the five successor properties~(i)--(v) that we proved. Those properties are the energy identity~\cite[(4.4)]{AL26}, the site--overlap identity~\cite[(4.5)]{AL26}, the uniform conditional moment bounds~\cite[(4.19)]{AL26}, nonzero-field positivity~\cite[(4.21)]{AL26}, and zero-field flip symmetry.

Those proofs therefore apply directly and identify our successor law. Every directing measure of the successor is supported on $\{\|v\|^2=Q\}$. The successor obeys the full Ghirlanda--Guerra identities~\cite[Thm.~1.1]{AL26} (for $|R_{1,n+1}|$ given the signed old array at $h=0$), ultrametricity and sign consistency~\cite[Cor.~1.4, (6.7)]{AL26}, and has law $\Law(R^{\mu,h})$~\cite[Thm.~1.2 and Sec.~7]{AL26}. Since \cite[Cor.~1.6]{AL26} applies to any random directing measure of $\Law(R^{\mu,h})$, after we identify the successor law we apply it to $\widehat G$. Thus $\widehat G$ is invariant in law under cavity reweighting up to isometry, though we make no claim about $G$. Since the successor is the limit of $\mathcal L_o$ along an arbitrary subsequence when we marginalize $\sigma_U$ and $\Omega$ is compact, we conclude that $\mathcal L_o\Rightarrow\Law(R^{\mu,h})$.

Parts~\textup{(a)}, \textup{(b)}, and~\textup{(e)} follow, along with the Poisson--Dirichlet statement~\cite[Cor.~1.5]{AL26} that is a property of $\Law(R^{\mu,h})$.

For the quenched law~\textup{(c)} we let $F_1,\dots,F_r$ be bounded continuous cylinder functions on $\Omega$ assigned to pairwise disjoint finite blocks of replica labels $I_1,\dots,I_r$. Conditional on $(o,g)$ disjoint blocks are independent under $G^{\otimes\infty}$, so by~\textup{(a)} and conditional independence under $Q^{\rm RPC}_{\mu,h}$ we have
\[
\E_{o,g}\Big[\prod_{j=1}^r\mathcal Q^g_o(F_j)\Big]=\E_o\E\Big\la\prod_{j=1}^rF_j\big(R_o|_{I_j}\big)\Big\ra\longrightarrow
\E\Big[\prod_{j=1}^rQ^{\rm RPC}_{\mu,h}(F_j)\Big].
\]
By Stone--Weierstrass as in \cite[Sec.~8.1]{AL26} mixed moments of $\{\mathcal Q(F):F\}$ determine laws on the compact metrizable space $\mathcal P(\Omega)$. We therefore obtain $\mathcal Q^g_o\Rightarrow Q^{\rm RPC}_{\mu,h}$ under $(o,g)$ in regime~\textup{(A)}, and by translation invariance under $g$ alone at any fixed site $o$ in regime~\textup{(B)}. The variance formula and dichotomy follow as in \cite[Sec.~8.2 and Thm.~1.3]{AL26}. For several sites we replace $R_o|_{I_j}$ by $(R_{x_1},\dots,R_{x_p})|_{I_j}$ and use our multi-site reduction, and we get part~\textup{(d)} when we combine~\textup{(a)}--\textup{(c)} with \cite[Thm.~1.1]{Lop26}.
\end{proof}

\section{Marked patch cavity and low-temperature chaos proofs}\label{app:chaos}

In Appendix~\ref{app:chaos} we build our two-array cavity framework on a random $S$-neighborhood patch and finish the proof of Theorem~\ref{thm:temp-chaos} for $1 < \beta_1 < \beta_2$.

\subsection{Two temperatures on a random neighborhood}\label{sec:patch}

For fixed $\beta_1,\beta_2>1$ at zero field we introduce two infinite sets of replica labels with types $a(i)\in\{1,2\}$, where we let $b_i=\beta_{a(i)}$ and $Q_a=\max\operatorname{supp}\mu_{\beta_a,0}$. Both families share the same bond disorder, yet we keep two distinct arrays since one records the Gaussian cavity field that a spin sees and the other records the conditional spin products at that site. Rows of $J$ at adjacent sites can sit far apart in total variation, so equating those two arrays across different temperatures would need a separate argument, and we carry both.

Independently of the spin system we sample a uniform vertex $o$ and, given $o$, a vertex $x$ with probability $S_{ox}$. Then $x$ is uniform too. At any site $y$ we write
\[
 X_{ij}(y)=(Jq^{ij})_y\quad (i\ne j),\qquad
 e_i(y)=\sigma_y^i,\qquad
 L=\sum_y S_{oy}\,\delta_{(X(y),e(y))}.
\]
By compactness in the product and weak measure topologies we pass to a subsequential joint limit of $(L,X(x),e(x))$. We write $(X,\epsilon)$ for the limiting sample at $x$ and $(X',e)$ for the coordinates on the space where $L$ is a probability measure, and we let $\mathcal H=\sigma(L,X)$ be their completed $\sigma$-field. By our finite-volume sampling rule the conditional law of $(X,\epsilon)$ given $L$ is $L$, and we define
\begin{equation}\label{eq:patch-U}
 U_{ij}=\mathbb E[\epsilon_i\epsilon_j\mid\mathcal H]
       =\big(\mathbb E_L[e_i e_j\mid X']\big)(X),\qquad i\ne j .
\end{equation}
With $1$ on the diagonal $U$ is positive semidefinite. Later we set $U_{ii}=Q_{a(i)}$ instead, yet in Lemma~\ref{lem:patch-finite} we prove that $U$ stays positive semidefinite with that smaller diagonal. If we take finite-coordinate conditional expectations on refining finite partitions, then we can pick simultaneous versions where all identities that we write hold up to null sets. By equivariance of conditional expectations both arrays are exchangeable within types, and their joint law is invariant under independent replica sign flips.

\begin{lemma}\label{lem:patch-tests}
For same-type labels $i\ne j$, $X'_{ij}=X_{ij}$ for $L$-almost every
sample, and $U_{ij}=X_{ij}$. All the conditional same-temperature spin
moment bounds of Corollary~\ref{cor:root} hold given $\mathcal H$.
\end{lemma}
\begin{proof}
Since two independent $S$-steps from $o$ land on endpoints with joint weights $(S^2)_{xy}/n$, by Corollary~\ref{cor3:sync} we have $X'_{ij}=X_{ij}$ for $L$-almost every sample. For the conditional claims we test against $F(L)G(X)$ where $F$ and $G$ are bounded continuous functions on finitely many labels. If we let $L_o$ be the finite-volume neighborhood law centered at $o$ and we average over $o$ at fixed $x$, then we get the spatial weight
\[
         G(X(x))\,\sum_o S_{xo} F(L_o).
\]
After we rescale, Lemma~\ref{lem:net} applied to $S$ and $J$ places those spatial weights into a family of the type in \eqref{eq:mask}, where we need no spatial regularity of $o\mapsto F(L_o)$. The proof of Corollary~\ref{cor:root} therefore goes through unchanged along with the open-constraint approximation, and products of those tests determine the conditional expectations.
\end{proof}

\subsection{Cavity fields with finite spatial observations}

For a one-site cavity construction that carries extra neighborhood observations, given any finite label set $I$ we let $L_I$ be the marginal of $L$ on $I$, and we write $X_I$ and $U_I$ for the subarrays on $I$. From this point on we set $X_{ii}=Q_{a(i)}$ for the limiting directing vectors and we let
\[
              K^*_{ij}=b_i b_j X_{ij}.
\]
In Lemma~\ref{lem:patch-finite} we construct cavity fields $Y_i$ and set $M_i=\tanh Y_i$ (the conditional spin means). For either type $a$ we let $a+$ be a fresh label of type $a$ and we set $n_a=|\{i\in I:a(i)=a\}|$.

\begin{lemma}\label{lem:patch-finite}
The limiting arrays admit an extension with the following properties.
\begin{enumerate}
\item $X$ is a Gram array. Given $\mathcal H$ and all $Y_i$, the spins
are independent with means $M_i$. For one label or two distinct labels
of the same type $a$, the law of the fields given $\mathcal H$ is the
one- or two-branch terminal scalar field law of
\cite[Lemma~9.5]{AL26} at $Q_a$, with signed branching overlap $X_{ij}$.
In particular
\[
       \mathbb E[M_iM_j\mid\mathcal H]=X_{ij}
                       \qquad(a(i)=a(j)),
\]
including the diagonal.
\item For $i\in I$, bounded measurable $F=F(X_I,L_I)$, and $g=g(Y_I)$
of class $C^1$ with at most exponential growth of itself and its derivatives,
\begin{equation}\label{eq:patch-finite-ibp}
 \mathbb E[F Y_i g]=\mathbb E\left[F\left\{
 \sum_{j\in I}K^*_{ij}(\partial_j g+g M_j)
       -g\sum_{a=1}^2 n_a K^*_{i,a+} M_{a+}\right\}\right].
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
At the start we delete the root $x$ and omit its spin when we form $X_I$ and $L_I$. We put $0$ for the missing summand in any overlap and an arbitrary fixed spin at $x$ in the empirical measure. If we restore $\sigma_x$ then the overlaps shift uniformly by $\le \max J_{ij}$ and the spin record changes on a fraction $\le \max S_{ij}$ of neighbors. Both errors vanish, so we may record $X_I$ and $L_I$ before restoration for any fixed finite continuous test. Given the reduced system and the sites we map any configuration to $v=(\sqrt{J_{xy}}\,\sigma_y)_{y\ne x}$, whose squared norm is $1-J_{xx}$, and the bonds at $x$ give us an independent isonormal field on those vectors.

So that $L_I$ survives in the limit we order coordinates in an orthonormal eigenbasis of the second-moment operator of the equal mixture of the two reduced vector laws, with eigenvalues $\lambda_1\ge\lambda_2\ge\cdots\ge 0$ and $\sum_l\lambda_l\le 1$. We pad by $0$ so that all vectors lie in the weak unit ball of $\ell^2$. We then pass to a joint subsequential limit of the two random directing measures $G_a$, the vector samples, and the reduced observations on all finite label sets. Given $(G_1,G_2)$ the vector samples alone are independent with their own laws. For two distinct labels the second-moment operator of either type is bounded above by twice the mixture operator whose trace is $\le 1$. The mean squared tail of their inner product past coordinate $k$ is therefore $\le 4\sum_{l>k}\lambda_l^2\le 4/(k+1)$. Off-diagonal overlaps at the root are $v_i\cdot v_j$ in the reduced limit, and the pre-restoration diagonal tends to $1$. The reduced observations stay jointly exchangeable with our samples even though they need not be functions of the vectors.

Given our reduced data we let $z$ be an independent isonormal process on $\ell^2$ so that we can form the restored law. By convergence of covariances for finitely many labels the limiting raw cavity fields are $z(v_i)$ plus independent centered normals whose variances are $1-\|v_i\|^2$. If we integrate out those independent normals then we get the weights
\[
 w_a(v)=\exp\{\beta_a^2(1-\|v\|^2)/2\}\cosh(\beta_a z(v)),
 \qquad Z_a=G_a[w_a],\qquad Y_i=b_i z(v_i).
\]
On the marginal indexed by $I$ we reweight our joint reduced law and $z$ by the density
\[
                    \prod_{i\in I}\frac{w_{a(i)}(v_i)}{Z_{a(i)}} ,
\]
and we sample the root spins independently given those data with means $M_i$. So that we recover the restored law we approximate any finite-volume normalizer by an average over $k$ fresh labels. Uniform Gaussian moment bounds keep the mean-square error at $O(1/k)$, and since normalizers are $\ge 1$, by Cauchy--Schwarz the error in any fixed bounded test is $O_I(k^{-1/2})$. We take the graph limit at fixed $k$ and then send $k\to\infty$, where given $(G_1,G_2,z)$ fresh sample averages tend to $Z_a$ in $L^2$ if we average over the independent normal noises too.

Fresh-label consistency follows by the same step. In an integral of a test that depends on the old labels and $L_I$, exchangeability lets us replace one added label's density by an average over arbitrarily many fresh indices. If we condition on $(G_1,G_2,z)$ for the vector samples alone, then that average tends to $1$ in $L^2$ and Cauchy--Schwarz absorbs the old weights. If we delete the extra label then we recover the old marginal even when the test uses $L_I$, and uniqueness of measures extends our normalizer step from continuous cylinder tests to the full law.

By Theorem~\ref{thm5:main} in regime~\textup{(A)} at the uniform root $x$ the same-type arrays in the restored law have the symmetrized SK cascade laws. Their tilted vector measures $\widehat G_a=w_a G_a/Z_a$ are supported on spheres of squared radius $Q_a$. All absolute overlaps are $\le Q_a$, and by \cite[Lemma~9.6]{AL26} the supremum of the absolute overlaps of any sample with the other samples is $Q_a$. Density of our samples in norm support gives us the upper bound on all squared norms, yet by Cauchy--Schwarz we get the matching lower bound at the samples, and equivalence carries that support back to $G_a$. The radial factors cancel, and conditional spin independence passes to conditioning on all labels via finite marginals. By Gaussian integration by parts in $z$ we obtain~\eqref{eq:patch-finite-ibp}, where $X_I$ and $L_I$ are fixed before we reweight, differentiating entry weights gives the $M_j$ terms, and differentiating the two normalizers gives the fresh-label terms. We justify that step when we project $z$ to finitely many coordinates and apply dominated convergence via bounded norms, exponential moment bounds, and denominators $\ge 1$, where our fresh-label averaging handles the derivatives too.

For the conditional scalar law given $\mathcal H$ we adapt the argument of \cite[Lemma~9.5]{AL26} to this enlarged conditioning. For one or two reference labels we pick, in disjoint fresh infinite pools of the matching type, the first prescribed numbers of labels inside norm balls of radius $\rho$ around the reference vector. Those labels exist almost surely and are $\mathcal H$-measurable from the same-type Gram entries. For a reference $v$ and a chosen neighbor $w$ the density relative to $G_a(dv)G_a(dw\mid B(v,\rho))$ before $z$-averaging is
\[
 \frac{\cosh(\beta_a z(v))\cosh(\beta_a z(w))}
 {G_a[\cosh(\beta_a z)]\,G_a[\cosh(\beta_a z)\mid B(v,\rho)]}.
\]
Its denominator is $\ge 1$ and its numerator has uniformly bounded second moment, so by the Gaussian increment bound the expected magnetization difference is $O(\rho)$. For any fixed monomial we replace its factors by distinct such neighbors with $L^1$ error $O_k(\rho)$, where products of those means share the conditional expectation of products of the distinct spins. Since our selected tuple has overlaps within $O(\rho)$ of the one- or two-group targets, Lemma~\ref{lem:patch-tests} applies by countable selection. We approximate a random branching overlap by a finite mesh via the uniform constraint width and continuity of \cite[Lemma~3.2]{AL26}, and we send $\rho$, the mesh, and the moment tolerance to $0$.

That determines all conditional moments on the compact magnetization square, so $\operatorname{arctanh}$ gives us the field law. The diagonal second moment is $Q_a$ by \cite[\S2]{AL26}, and the off-diagonal ones come from Lemma~\ref{lem:patch-tests}.
\end{proof}

By Lemma~\ref{lem:patch-finite} the identity $U_{ij}=\mathbb E[M_iM_j\mid\mathcal H]$ holds for all pairs including the diagonal, by conditional independence when $i\ne j$ and by the scalar second moment when $i=j$. Thus $U$ is positive semidefinite with diagonal $Q_{a(i)}$. Every statement about products of two actual root spins uses distinct labels unless we invoke $\epsilon_i^2=1$.

\subsection{Passing the cavity identity to spatial conditional means}

Although $U_I$ has finitely many entries, its definition~\eqref{eq:patch-U} depends on infinitely many labels. If we treated $U_I$ as a function of $L_I,X_I$ in~\eqref{eq:patch-finite-ibp}, then we would miss the derivatives from the extra labels, so we prove that those extra terms cancel in the limit.

\begin{proposition}[Marked cavity identity]\label{prop:patch}
Let $i\in I$ and let $g$ be as in Lemma~\ref{lem:patch-finite}.
For every bounded measurable $F=F(X_I,U_I)$,
\begin{equation}\label{eq:patch-ibp}
 \mathbb E[F Y_i g]=\mathbb E\left[F\left\{
 \sum_{j\in I}K^*_{ij}(\partial_j g+gM_j)
       -g\sum_{a=1}^2 n_a K^*_{i,a+}M_{a+}\right\}\right].
\end{equation}
The conditional scalar laws and spin constraints of Lemmas~\ref{lem:patch-tests} and~\ref{lem:patch-finite} hold given the two entire arrays $X,U$, and
$\mathbb E[\epsilon_i\epsilon_j\mid X,U]=U_{ij}$ for $i\ne j$.
\end{proposition}

\begin{proof}
At first we assume that $F$ is smooth and bounded on the full Euclidean coordinate space with bounded first and second derivatives, and we let all Hilbert spaces be real. Inside $H=L^2(L)$ we let $f=e_j e_k$ be one of the finitely many marks that we approximate. For any finite linear combination of the continuous features $\phi_{lp}(X')$ that we define in the next paragraph, evaluation at the sampled point $X$, which we mark with subscript $x$, is well defined pointwise and is measurable in $(L,X)$. Since $\Law((X,\epsilon)\mid L)=L$, given $L$ the second moment of such an evaluation is its squared $H$-norm, so evaluation at $X$ extends uniquely by $L^2$-continuity to all limits that we take. We take our limits in the order
\[
 m\to\infty \text{ (at fixed } \eta>0,\, r\ge1\text{)},\qquad
 \text{then } \eta\downarrow0 \text{ (at fixed } r\ge1\text{)},\qquad
 \text{then } r\to\infty .
\]

\paragraph{A finite family of features.}
For a fixed integer $r$ we pick disjoint blocks of auxiliary labels outside $I$, where every block has $r$ labels of each type. In block $l$ we let $\phi_{lp}$ run over $1$ and all monomials of degree $\le r$ in the off-diagonal coordinates of $X'$ within that block, and we keep the same list of length $d_r$ across all blocks. If we write $u\otimes v$ for the operator $w\mapsto u\langle v,w\rangle_H$, then we let
\[
 T_l=d_r^{-1}\sum_p\phi_{lp}\otimes\phi_{lp},\quad
 C_m=m^{-1}\sum_{l=1}^m T_l,\quad
 u_m(f)=C_m(C_m+\eta I_H)^{-1}f,\qquad \eta>0 .
\]
All of those operators are positive and have trace $\le 1$. By finite-dimensional regularized least squares $u_m(f)$ lies in our feature span with coefficients that are measurable functions of the feature Gram matrix and inner products with $f$. Evaluating it at $X$ therefore uses observations on the old labels and the $m$ blocks alone. Since any identity in the random space $H$ is equivalently a conditional integral against $L$ on the compact coordinate space, $L^2$ approximation from those finite formulas ensures that all limits that we construct are measurable.

As $m\to\infty$ the operators $C_m$ converge in mean squared Hilbert--Schmidt norm to a positive operator $C^{(r)}$. By exchangeability $\mathbb E\langle T_l,T_{l'}\rangle_{\rm HS}$ is constant for $l\ne l'$ and the diagonal terms are $\le 1$, so expanding the squared Hilbert--Schmidt norm of $C_m-C_{m'}$ shows that $(C_m)$ is Cauchy. If we pass to a deterministic subsequence along which $C_m\to C^{(r)}$ a.s.\ in Hilbert--Schmidt norm, then at fixed $\eta$ we have that $u_m(f)$ converges in mean square to $C^{(r)}(C^{(r)}+\eta I_H)^{-1}f$. As $\eta\downarrow 0$ by spectral calculus that limit tends to the orthogonal projection of $f$ onto $\overline{\operatorname{ran} C^{(r)}}$.

As $r\to\infty$ our projections converge to $\mathbb E_L[f\mid X']$, which is crucial since positive finite-rank operators could otherwise lose mass. For $L$-a.e.\ sample $X'$ completed with $Q_{a(i)}$ on the diagonal is a Gram array, since that holds for $X$ by Lemma~\ref{lem:patch-finite} and therefore for $X'$ by sampling. Since same-type entries are constant on the patch the distance between two vectors of one type is the same at a.e.\ spatial point. If we replace the indices of a degree-$\le r$ monomial by same-type indices within distance $\delta$, then by Cauchy--Schwarz and telescoping we shift it pointwise a.e.\ by $\le 2r\delta$.

Fix a monomial $\phi$ with $\le r$ distinct labels of each type and degree $\le r$, and fix $\delta>0$. Given the directing measures the vectors alone are independent samples from our two tilted measures, where any norm ball around a sample has positive mass. We discard the finitely many blocks meeting our specified labels, apply the conditional strong law, and intersect over countably many choices and rational radii. Almost surely a positive asymptotic fraction of disjoint blocks then realize a copy of that monomial with all specified label distances $< \delta$. If $w\in\ker C^{(r)}$ then $\langle w,C_m w\rangle_H\to 0$ along the a.s.\ converging subsequence, and that positive frequency forces $\langle w,\phi\rangle_H=0$ when we send $\delta\downarrow 0$. Thus $\overline{\operatorname{ran} C^{(r)}}$ contains all such monomials and lies inside $L^2(\sigma(X'),L)$. Since polynomial cylinder functions are dense there we can approximate $\mathbb E_L[f\mid X']$ by one of them so that our projections converge with no nested-range assumption. All projected vectors have norm $\le 1$. Convergence holds in mean square too, and $(u_m(f))_x$ tends in successive limits to $U_{jk}$.

For the cavity identity we apply~\eqref{eq:patch-finite-ibp} to the test $F_m$ that we form when we replace every $U_{jk}$ in $F$ by $(u_m(e_je_k))_x$, where $g$ still depends on the old labels alone. Besides the terms of~\eqref{eq:patch-ibp} the right-hand side carries
\begin{equation}\label{eq:patch-extra}
 \mathbb E\left[g F_m\left(\sum_{l=1}^m A_l-m A_{m+1}\right)\right],
 \qquad A_l=\sum_{j\ {\rm in\ block}\ l} b_i b_j X_{ij} M_j ,
\end{equation}
where by exchangeability a full extra block supplies the fresh terms. For this sum we let $N=m+1$, $C=C_N$, $\bar A=N^{-1}\sum_l A_l$, $C_{-l}=C+(C-T_l)/m$, and $u(C,f)=C(C+\eta I_H)^{-1}f$. If we symmetrize over the omitted block, then \eqref{eq:patch-extra} is
\[
       \mathbb E\left[g\sum_{l=1}^N(\bar A-A_l)
           F\left(X_I,\left[\left(u(C_{-l},e_je_k)\right)_x
                                \right]_{j<k,\ j,k\in I}\right)\right],
\]
where we approximate the off-diagonal marks alone. The constant term at $C$ cancels, and the directional derivative of $u$ along $B$ is
\[
        (C+\eta I_H)^{-1}B\,r_f,\qquad
                 r_f=\eta(C+\eta I_H)^{-1}f .
\]
A Taylor expansion of the displayed test leaves an error that is $O_{r,\eta,F,g,I}(1/m)$. For pointwise control at $x$ we let $C'$ be any operator on the segment from $C$ to $C_{-l}$. Since all features are bounded by $1$, both $C'$ and $C-T_l$ map $H$ to bounded functions whose sup-norms are $\le 1$ and $\le 2$. From $(C'+\eta I_H)^{-1}=\eta^{-1}(I_H-C'(C'+\eta I_H)^{-1})$ the resolvent is bounded on bounded functions by a constant that depends on $\eta$ alone, yet its $H$-norm is $\le 1/\eta$. When we apply those bounds twice to the differentiated resolvent we get uniform first- and second-derivative bounds at $x$, and $|A_l|$ is bounded for fixed $r$ with $\mathbb E|g|<\infty$.

The common $C$-term in the derivative cancels too. By Cauchy--Schwarz, the bounded derivatives of $F$, and $\mathbb E|g|^2<\infty$, we need only show that for any fixed $r$ and any $f$ as in our setup,
\begin{equation}\label{eq:patch-target}
 \lim_{\eta\downarrow0}\limsup_{N\to\infty}
 \mathbb E\left|
 \frac1N\sum_{l=1}^N(A_l-\bar A)
        \left[(C+\eta I_H)^{-1}T_l r_f\right]_x\right|^2=0 ,
\end{equation}
since the factor $N/m$ is harmless.

\paragraph{A bound using the common Gram matrix.}
For $1\le l\le N$ we let $a_l=(C+\eta I_H)^{-1}T_l r_f\in H$. For one fixed position $j_l$ of type $a$ in block $l$ we realize $(X_{j_l j_s})_{l,s}$ by unit-ball vectors $v_l$ that are chosen measurably from $L$ alone, which works since that matrix is constant on the patch. Given $\mathcal H$ the conditional second-moment matrix of $(M_{j_l})_l$ is that Gram matrix. By positive semidefiniteness of $X$, projecting the reference vector onto the span of the $v_l$ yields a vector $z_x$ with $\|z_x\|\le 1$ such that $X_{i j_l}=\langle z_x,v_l\rangle$ for all $l$. If we write $a_l(x)$ for $(a_l)_x$, then we obtain
\[
 \mathbb E\left[\left.\left|
       \frac1N\sum_l a_l(x)X_{i j_l} M_{j_l}
                       \right|^2\right|\mathcal H\right]
    =\left\|\frac1N\sum_l a_l(x) X_{i j_l} v_l\right\|^2
    \le \left\|\frac1N\sum_l a_l(x)\,v_l\otimes v_l\right\|_{\rm HS}^2 ,
\]
which we can integrate in the spatial variable given $L$.

For any vectors $w_l$ of norm $\le 1$ in a Hilbert space that are fixed given $L$, we prove that in the Hilbert tensor product,
\begin{equation}\label{eq:patch-ridge}
 \left\|\frac1N\sum_l a_l\otimes w_l\right\|^2
 \le \frac{1}{4\eta}\langle r_f,C r_f\rangle_H .
\end{equation}
For this bound we let $B$ be the operator whose columns are $\phi_{lp}/\sqrt{N d_r}$, which satisfies $BB^*=C$, and we apply $(C+\eta I_H)^{-1}B$ on the first factor to the list $\langle\phi_{lp},r_f\rangle_H w_l/\sqrt{N d_r}$. That list has squared norm $\le \langle r_f,C r_f\rangle_H$, and $(C+\eta I_H)^{-1}B$ has operator norm $\le \sup_{s\ge 0}\sqrt{s}/(s+\eta)=1/(2\sqrt\eta)$, which proves~\eqref{eq:patch-ridge}. We invoke~\eqref{eq:patch-ridge} first with $w_l=v_l\otimes v_l$ and then with scalar $w_l=1$ for the $\bar A$ term. Summing over the fixed positions in a block bounds the expectation in~\eqref{eq:patch-target} before limits by a constant depending on $(r,\beta_1,\beta_2)$ times
\[
        \mathbb E\left\langle f,
              \frac{\eta C}{(C+\eta I_H)^2} f\right\rangle_H .
\]
At fixed $\eta$ we send $N\to\infty$ to pass to $C^{(r)}$, and then we send $\eta\downarrow 0$. Since $s\mapsto \eta s/(s+\eta)^2$ is bounded by $1/4$ and tends to $0$ at any $s\ge 0$ including $s=0$, by spectral dominated convergence we get~\eqref{eq:patch-target}.

Thus~\eqref{eq:patch-extra} vanishes, and if we send $m\to\infty$, $\eta\downarrow 0$, and $r\to\infty$ in the remaining terms then we obtain~\eqref{eq:patch-ibp}. Integrability comes from our Gaussian representation with finitely many cosh factors. By uniqueness of finite signed measures on the compact array coordinates we extend~\eqref{eq:patch-ibp} to bounded measurable $F$, and we may multiply $g$ by bounded measurable functions of $(X_I,U_I)$, where the tower property gives us the conditional claims.
\end{proof}

\begin{corollary}\label{cor:patch-S-chaos}
If all mixed entries of $X$ vanish almost surely, then all mixed
entries of $U$ and all mixed limiting $S$-row overlaps vanish as well.
\end{corollary}
\begin{proof}
Under our hypothesis the two directing measures in the cavity representation have orthogonal closed linear spans almost surely. Indeed their product puts zero mass on nonorthogonal pairs by equivalence of tilted and untilted measures, and we can pass to norm supports. We reflect the isonormal process $z$ across the first span and fix its orthogonal complement. That orthogonal projection is measurable since it is the strong limit of $T(T+\delta I)^{-1}$ as $\delta\downarrow 0$ for the second-moment operator $T$ of $G_1$. Given our reduced data that reflection preserves the Gaussian law, all cosh weights, and the normalizers, yet it flips the sign of $M_iM_j$ for any mixed pair. If we test against any finite $(X_I,L_I)$ and take conditional expectations then we get $U_{ij}=0$.

Conditioning on $L$ alone gives $\int e_i e_j\,dL=0$, and since that integral is the limit of $(Sq^{ij})_o$, our mixed $S$-row averages vanish in mean square along the subsequence.
\end{proof}

\subsection{Low-temperature chaos from the two-array cavity equations}\label{subsec:low-T-chaos}

In the remaining regime $1 < \beta_1 < \beta_2$ at $h = 0$ we work on any sequence of finite simple $D$-regular graphs with $D \to \infty$, and in particular on tori $(\mathbb{Z}/L\mathbb{Z})^d$ with $L \ge 4$ in the thermodynamic-first high-dimensional limit. The kernel is $J = \sum_{j=2}^r a_j S^j$ where $a_2, \dots, a_r \ge 0$, $a_2, a_3 > 0$, $\sum_{j=2}^r a_j = 1$, and $\hat{J}(\lambda) \ge 0$ on $[-1, 1]$. For $a \in \{1, 2\}$ we let $\mu_a = \mu_{\beta_a, 0}$ be the SK Parisi measure at $(\beta_a, 0)$ and we let $Q_a = \max \operatorname{supp} \mu_a$. By~\cite[Theorem~1.1]{Lop26} we have $\operatorname{supp} \mu_a = [0, Q_a]$ with $Q_a > 0$ for both $a \in \{1, 2\}$.

For this regime we let $(X, U, \epsilon)$ be the subsequential joint limit that we built in Section~\ref{sec:patch} and Proposition~\ref{prop:patch}, where $\mathcal{R} = \sigma(X, U)$ is the completed $\sigma$-field of both off-diagonal arrays. The cavity fields and conditional spin means are $Y_i$ and $M_i = \tanh Y_i$. From Lemmas~\ref{lem:patch-tests}--\ref{lem:patch-finite} and Proposition~\ref{prop:patch} five properties hold:
\begin{enumerate}
\item[(P1)] $(X, U)$ are weakly exchangeable under separate finite permutations of the two replica sequences, both $X$ and $U$ are positive semidefinite with diagonals $X_{ii} = U_{ii} = Q_{a(i)}$, and $U_{ij} = X_{ij}$ a.s.\ for every same-type pair $a(i) = a(j)$.
\item[(P2)] For every pair of distinct labels $i \neq j$ (same-type or mixed-type),
\begin{equation}\label{eq:sec6-site-U}
 \mathbb{E}[\epsilon_i \epsilon_j \mid \mathcal{R}] = \mathbb{E}[M_i M_j \mid \mathcal{R}] = U_{ij},
 \qquad \epsilon_i^2 = 1 .
\end{equation}
\item[(P3)] (From Lemma~\ref{lem:patch-tests} and Proposition~\ref{prop:patch}.) Conditional on $\mathcal{R}$, the one-group and two-group spin moment bounds of~\cite[(9.6) and (4.19)]{AL26} hold for every same-type tuple; consequently, conditional on $\mathcal{R}$, a same-type pair $(M_1, M_2)$ (and hence $(Y_1, Y_2)$) has the two-branch SK scalar law at level $Q_a$ branching at $X_{12}$, and $\mathbb{E}[M_i^2 \mid \mathcal{R}] = Q_{a(i)}$.
\item[(P4)] The finite-label Gaussian integration-by-parts identity~\eqref{eq:patch-ibp} holds for every finite label set $I$, every $i \in I$, every bounded $(X_I, U_I)$-measurable test $F$, and every $g \in C^1(\mathbb{R}^I)$ of at most exponential growth together with its first derivatives (allowing bounded $(X_I, U_I)$-measurable coefficients).
\item[(P5)] Zero-field flip symmetry: negating any finite set of replica labels preserves the joint law of $(X, U, \epsilon)$.
\end{enumerate}

For two fixed reference labels $1, 2$ of type $a \in \{1, 2\}$ we let $Q = Q_a$ and $\varrho = X_{12}$, and we restrict at first to $\{\varrho \ge \eta\}$ for fixed $\eta > 0$. For any label $j$ we write $x_j = X_{1j}$, $y_j = X_{2j}$, $u_j = U_{1j}$, and $v_j = U_{2j}$. Given any continuous $\varphi : [-1,1]^4 \to \mathbb{R}$, we let $\varphi_j = \varphi(x_j, y_j, u_j, v_j)$ and we define
\[
 c_\varphi(\varrho) := \varphi(Q, \varrho, Q, \varrho) + \varphi(\varrho, Q, \varrho, Q) - 2\,\mathbb{E}[\varphi_{a+} \mid X_{12} = \varrho],
\]
where $a+$ is a fresh type-$a$ label so that $u_{a+} = x_{a+}$ and $v_{a+} = y_{a+}$.

\begin{lemma}[Two-array overlap identities and vanishing transfer]\label{lem:sec6-vanish}
Let $\mathcal{H}_\eta$ be the closure, under finite linear combinations with coefficients continuous in $\varrho \in [\eta, Q]$ and uniform limits on $[\eta, Q] \times [-1,1]^4$, of the generator functions
\begin{equation}\label{eq:sec6-tests}
 |s x + t y| \quad (s, t \in \mathbb{R}),
 \qquad (x - y) u,
 \qquad (y - x) v .
\end{equation}
\begin{enumerate}
\item[(a)] For every $\varphi \in \mathcal{H}_\eta$, every finite label set $I \ni \{1, 2\}$, and every bounded $(X|_I, U|_I)$-measurable test $F$ supported on $\{\varrho \ge \eta\}$,
\begin{equation}\label{eq:sec6-gh}
 \sum_{b=1}^2 n_b \beta_b\, \mathbb{E}[F \varphi_{b+}]
 = \sum_{j \in I} \beta_{a(j)} \mathbb{E}[F \varphi_j] - \beta_a \mathbb{E}[F c_\varphi(\varrho)] .
\end{equation}
\item[(b)] Suppose $\varphi \in \mathcal{H}_\eta$ satisfies $\varphi(\varrho; 0, 0, 0, 0) = 0$ for all $\varrho \in [\eta, Q]$, and on $\{\varrho \ge \eta\}$ vanishes a.s.\ at the references $j \in \{1, 2\}$ and at a fresh type-$a$ label $j = a+$. Then for every label $j$ of the opposite type $b = 3 - a$, we have $\varphi_j = 0$ a.s.\ on $\{\varrho \ge \eta\}$.
\end{enumerate}
\end{lemma}

\begin{proof}
For (a) we first take $\varphi(x, y, u, v) = |s x + t y|$, and we let $Z = s Y_1 + t Y_2$, $d_j = s X_{1j} + t X_{2j}$, and $L_\varrho(\lambda) = \mathbb{E}[e^{\lambda Z} \mid \mathcal{R}]$ for $\lambda > 0$. By~(P3) the function $L_\varrho(\lambda)$ is deterministic in $\varrho$, and by symmetry of the conditional two-branch scalar law and Jensen's inequality we have $L_\varrho(\lambda) \ge 1$. Tilting expectations by $e^{\lambda Z} / L_\varrho(\lambda)$ to form $\mathbb{E}_\lambda$ preserves the law of $(X, U)$. Next we apply~\eqref{eq:patch-ibp} to $s Y_1 + t Y_2$ with $g(Y) = e^{\lambda Z}$ and multiplier $F / L_\varrho(\lambda)$, and after we divide by $\beta_a$ we recover~\eqref{eq:sec6-gh} under $\mathbb{E}_\lambda$ with $\varphi_j$ replaced by $d_j M_j$ and $\beta_a c_\varphi(\varrho)$ replaced by
\[
 a_\lambda(\varrho) := \frac{1}{\beta_a}\Big(\frac{L'_\varrho(\lambda)}{L_\varrho(\lambda)} - \lambda \beta_a^2\big((s^2 + t^2)Q + 2st \varrho\big)\Big) .
\]
For any label $j$ we let $D_j = Y_j - \lambda \beta_a \beta_{a(j)} d_j$. If we adjoin $j$ to $I$ when needed and apply~\eqref{eq:patch-ibp} to $Y_j$ with test $D_j e^{\lambda Z}/L_\varrho(\lambda)$, then the shift term cancels and we get $\mathbb{E}_\lambda[D_j^2] \le \beta_{a(j)}^2 Q_{a(j)} + C \mathbb{E}_\lambda[|D_j|]$, which keeps $\mathbb{E}_\lambda[D_j^2]$ uniformly bounded in $\lambda > 0$. If we split at $|d_j| \le \delta$ and send $\lambda \to \infty$ prior to $\delta \downarrow 0$, then we find $\mathbb{E}_\lambda|d_j M_j - |d_j|| \to 0$. Choosing $I = \{1, 2\}$ alone shows $a_\lambda(\varrho) = \beta_a \mathbb{E}_\lambda[d_1 M_1 + d_2 M_2 - 2 d_{a+} M_{a+} \mid \varrho]$, which converges in $L^1$ to $\beta_a c_\varphi(\varrho)$. Sending $\lambda \to \infty$ proves~\eqref{eq:sec6-gh} for $|s x + t y|$.

For $\varphi(x, y, u, v) = (x - y) u$ we apply~\eqref{eq:patch-ibp} to $(Y_1 - Y_2) M_1$. By~(P3) both $\mathbb{E}[(Y_1 - Y_2)M_1 \mid \mathcal{R}]$ and the derivative term $\beta_a^2(Q - \varrho)(1 - \mathbb{E}[M_1^2 \mid \mathcal{R}])$ depend on $\varrho$ alone. For any $j \in I$ and any fresh label $b+$, we use~\eqref{eq:sec6-site-U} when $j \neq 1$ and $\mathbb{E}[M_1^2 \mid \mathcal{R}] = Q = U_{11}$ from~(P1) and~(P3) when $j = 1$. That lets us replace $(X_{1j} - X_{2j})\mathbb{E}[M_1 M_j \mid \mathcal{R}]$ by $(x_j - y_j)u_j$, and we do the same for $b+$. Taking $I = \{1, 2\}$ identifies the $\varrho$-dependent remainder as $\beta_a c_\varphi(\varrho)$, while swapping $1$ and $2$ gives $(y - x) v$. By linearity, the bound $|c_\varphi(\varrho) - c_{\tilde \varphi}(\varrho)| \le 4\|\varphi - \tilde \varphi\|_\infty$, and dominated convergence, we extend~\eqref{eq:sec6-gh} to all $\varphi \in \mathcal{H}_\eta$.

For (b) we let $b = 3 - a$. By hypothesis $c_\varphi(\varrho) = 0$ and all type-$a$ terms vanish on $\{\varrho \ge \eta\}$, so we take $I = \{1, 2, b_1\}$ with a single type-$b$ label $b_1$, apply~\eqref{eq:sec6-gh} with $F = \mathbf{1}_{\{\varrho \ge \eta\}} \varphi_{b_1}$, and divide by $\beta_b > 0$ so we get
\[
 \mathbb{E}\big[\mathbf{1}_{\{\varrho \ge \eta\}} \varphi_{b_1} \varphi_{b_2}\big] = \mathbb{E}\big[\mathbf{1}_{\{\varrho \ge \eta\}} \varphi_{b_1}^2\big],
\]
where $b_2 = b+$ is a second type-$b$ label. By exchangeability of type-$b$ labels we have $\mathbb{E}[\mathbf{1}_{\{\varrho \ge \eta\}} (\varphi_{b_1} - \varphi_{b_2})^2] = 0$, and intersecting over all countably many type-$b$ pairs gives us a full-measure event on which all $\varphi_j$ with $a(j) = b$ agree on $\{\varrho \ge \eta\}$.

Next we show that this common value is $0$. Fix an integer $M \ge 1$. Since $0 \in \operatorname{supp} \mu_b$ and $Q_b > 0$, our marginal type-$b$ array obeys the full Ghirlanda--Guerra identities and ultrametricity by Theorem~\ref{thm5:main}(b) in regime~\textup{(A)}. By the proof of~\cite[Lemma~9.6]{AL26} there are infinitely many distinct threshold classes below $1/M$ in the marginal array, which lets us pick one label from each of $M$ classes. Almost surely we therefore find $M$ distinct type-$b$ labels $j_1, \dots, j_M$ (measurable in the type-$b$ marginal array) with $|X_{j_p j_q}| < 1/M$ for all $1 \le p < q \le M$, and by~(P1) we also have $U_{j_p j_q} = X_{j_p j_q}$. We let $G_X$ and $G_U$ be the $M \times M$ principal submatrices of $X$ and $U$ on $\{j_1, \dots, j_M\}$. Their diagonals are $\le 1$ and their off-diagonal absolute row sums are $< 1$, so by Gershgorin's circle theorem we have $\|G_X\|_{\mathrm{op}} \le 2$ and $\|G_U\|_{\mathrm{op}} \le 2$. If a positive semidefinite block matrix $\begin{psmallmatrix} \alpha & w^\top \\ w & G \end{psmallmatrix} \succeq 0$ has $\alpha \le 1$, then its Schur complement gives $w^\top (G + \tau I)^{-1} w \le \alpha$ for all $\tau > 0$ and hence $\|w\|_2^2 \le \|G\|_{\mathrm{op}} \alpha \le 2$. If we apply that bound to the $(M+1) \times (M+1)$ submatrices of $X$ and $U$ formed by adjoining $1$ or $2$ to $\{j_1, \dots, j_M\}$, then we obtain
\[
 \sum_{p=1}^M \big(x_{j_p}^2 + y_{j_p}^2 + u_{j_p}^2 + v_{j_p}^2\big) \le 8 .
\]
There is thus some $p \in \{1, \dots, M\}$ with $\max(|x_{j_p}|, |y_{j_p}|, |u_{j_p}|, |v_{j_p}|) \le \sqrt{8/M}$. Since $\varphi_{b_1} = \varphi_{j_p}$ a.s.\ on $\{\varrho \ge \eta\}$, continuity of $\varphi$ and $\varphi(\varrho; 0, 0, 0, 0) = 0$ force $\varphi_{b_1} = 0$ a.s.\ on $\{\varrho \ge \eta\}$ as we send $M \to \infty$.
\end{proof}

\begin{proposition}[Cross-temperature overlap geometry]\label{prop:sec6-triple}
Almost surely, for every same-type reference pair $(1, 2)$ of type $a$ with $\varrho = X_{12} > 0$ and every label $j$ of type $b = 3 - a$, writing $(x, y, u, v) = (X_{1j}, X_{2j}, U_{1j}, U_{2j})$:
\begin{enumerate}
\item[(a)] Either $x = y = 0$, or $xy > 0$ with $\varrho|x| \le Q_a |y|$ and $\varrho|y| \le Q_a |x|$.
\item[(b)] Whenever $x \neq 0$ (equivalently $y \neq 0$), both $u$ and $v$ are nonzero with the common sign of $x$ and $y$, and
\begin{equation}\label{eq:sec6-umin}
 u \neq v \quad\Longrightarrow\quad \min(|u|, |v|) = \varrho .
\end{equation}
\item[(c)] \emph{(Single-reference sign preservation.)} For every label $1$ of type $a$ and every label $j$ of type $b = 3 - a$, if $X_{1j} \neq 0$ then $U_{1j} \neq 0$ and has the same sign as $X_{1j}$.
\end{enumerate}
\end{proposition}

\begin{proof}
For rational $\eta > 0$ we restrict to $\{\varrho \ge \eta\}$. By marginal signed ultrametricity and $|x|, |y| \le Q_a$ for type-$a$ triples from Theorem~\ref{thm5:main}(b) in regime~\textup{(A)} and~\cite[(7.4)]{AL26}, the three linear combinations of absolute linear forms
\[
 |x| + |y| - |x + y|, \qquad (\varrho|x| - Q_a|y|)_+, \qquad (\varrho|y| - Q_a|x|)_+
\]
(which we rewrite via $2\max(|s|, |t|) = |s+t| + |s-t|$) vanish on the references and on a.e.\ fresh type-$a$ label. By Lemma~\ref{lem:sec6-vanish}(b) we then obtain~(a) on $\{\varrho \ge \eta\}$.

Next we define
\[
 \Delta(x, y) := \max\big\{\min(|x|, |y|),\; (\varrho/Q_a)\max(|x|, |y|)\big\},
 \qquad
 H_1(x, y) := \frac{(x - y) \varrho x}{\Delta(x, y)}
\]
for $(x, y) \neq (0, 0)$, where we put $H_1(0, 0) = 0$. On $[\eta, Q_a] \times [-1,1]^2$ the function $H_1$ is continuous, even in $(x, y)$, and positively $1$-homogeneous, so by the sector-interpolation argument of~\cite[proof of Lemma~9.9]{AL26} we have $H_1 \in \mathcal{H}_\eta$. For any type-$a$ triple we have $u = x$, and if $x \neq y$ then signed ultrametricity gives $\Delta(x, y) = \varrho$. Hence $H_1(x, y) - (x - y)u = 0$ holds on the references and on a.e.\ type-$a$ label. By Lemma~\ref{lem:sec6-vanish}(b) and the symmetric identity swapping $1$ and $2$, we find that whenever $x \neq y$,
\begin{equation}\label{eq:sec6-unequal}
 (u, v) = \frac{\varrho}{\min(|x|, |y|)}\, (x, y) .
\end{equation}
If we intersect over countably many rational $\eta \downarrow 0$, all triples, and all deterministic sign flips via~(P5), then we get~(a) and~\eqref{eq:sec6-unequal} a.s.\ at once.

Suppose now that $x = y \neq 0$, and let us pick rational $0 < \ell < b' < \min(\varrho, |x|^2)$. Since $\operatorname{supp} \mu_a = [0, Q_a]$, by~\cite[Lemma~9.10]{AL26} there are infinitely many oriented type-$a$ labels $i_1, i_2, \dots$ whose mutual overlaps and overlaps with $1$ (and hence with $2$ by signed ultrametricity) lie in $[\ell, b')$. On the first $k$ labels, their $k \times k$ Gram matrix in $X$ has operator norm $\le Q_a + k b'$. By the Schur complement we have $\frac{1}{k}\sum_{p=1}^k X_{i_p, j}^2 \le (Q_a/k + b') Q_b < |x|^2$ once $k$ is large enough. We pick one such label $3$ with $|X_{3j}| < |x|$ and we apply~\eqref{eq:sec6-unequal} to $(1, 3)$ and $(2, 3)$ with $j$, which yields $u = v = \frac{X_{13}}{|X_{3j}|} x$ (nonzero with the sign of $x$). Combined with~\eqref{eq:sec6-unequal}, which gives $\min(|u|, |v|) = \varrho$ when $x \neq y$, that proves~(b). If we repeat the same third-label step with $0 < \ell < b' < \min(Q_a, |X_{1j}|^2)$ around a single reference $1$, then we prove~(c).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:temp-chaos}]
If $\beta_1 \le 1$, then Proposition~\ref{prop:temp-chaos-ht} proves both limits, so we assume $1 < \beta_1 < \beta_2$. First we show that in any subsequential joint limit $(X, U, \epsilon)$ from Proposition~\ref{prop:patch} (built on Theorem~\ref{thm5:main} in regime~\textup{(A)}), we have $X_{12} = 0$ a.s.\ for a cross-temperature pair $(1, 2)$ of types $1$ and $2$.

Suppose for contradiction that $\mathbb{P}(X_{12} \neq 0) > 0$. By~(P5) and Proposition~\ref{prop:sec6-triple}(c) there is a deterministic $s_0 \in (0, 1)$ such that the event $A = \{X_{12} > 0,\; U_{12} > s_0\}$ has $\mathbb{P}(A) > 0$. Via~(P5) we first intersect the full-measure sets on which~(P3) and Proposition~\ref{prop:sec6-triple} hold across all countably many deterministic finite tuples, rational tolerances, and deterministic sign flips, prior to any $\mathcal{R}$-measurable label selection. Since $\operatorname{supp} \mu_a = [0, Q_a]$ with $Q_a > 0$ for both $a \in \{1, 2\}$ by~\cite[Theorem~1.1]{Lop26}, we fix a deterministic $q \in (0, \min(Q_1, Q_2, s_0^2))$. For any integer $k \ge 1$ and small $\delta > 0$ we pick rational $0 < \ell < q < b' < \min(Q_1, Q_2, s_0^2)$ with $\max(q - \ell, b' - q) < \delta$, so that $\mu_a([\ell, b')) > 0$ for both $a \in \{1, 2\}$.

By~\cite[Lemma~9.10]{AL26}, almost surely on $A$ there are infinitely many type-$1$ labels $i_1, i_2, \dots$ with signs $s_r = \operatorname{sgn}(X_{1, i_r}) \in \{-1, 1\}$ such that $s_r X_{1, i_r} \in [\ell, b')$ and $s_r s_{r'} X_{i_r, i_{r'}} \in [\ell, b')$ for $r \neq r'$. By Proposition~\ref{prop:sec6-triple} after the deterministic sign flip $s_r$ on $i_r$, we obtain $s_r X_{i_r, 2} > 0$ and $s_r U_{i_r, 2} \in \{U_{12}, s_r X_{1, i_r}\}$. We check that at most $M \le (s_0^2 - b')^{-1}$ of those labels can obey $s_r U_{i_r, 2} = U_{12} > s_0$. If $M$ labels did so, then the $M \times M$ principal submatrix of $(s_r s_{r'} U_{i_r, i_{r'}})$ would have diagonal $Q_1 \le 1$ and off-diagonal entries $s_r s_{r'} X_{i_r, i_{r'}} \in [\ell, b')$. Its operator norm would be $\le 1 + M b'$. By the Schur complement in $U$, we would get $M s_0^2 \le (1 + M b') Q_2 \le 1 + M b'$ and hence $M \le (s_0^2 - b')^{-1}$. We discard those finitely many labels and keep the first $k$ remaining labels $i_{1,1}, \dots, i_{1,k}$ with their signs $s_{1,r} \in \{-1, 1\}$. Those labels obey $s_{1,r} U_{i_{1,r}, 2} = s_{1,r} X_{1, i_{1,r}} \in [\ell, b')$. Repeating that selection around reference $2$, we get $k$ type-$2$ labels $i_{2,1}, \dots, i_{2,k}$ with signs $s_{2,r} \in \{-1, 1\}$ whose reoriented mutual overlaps and overlaps with $2$ lie in $[\ell, b')$. They also obey $s_{2,r} U_{1, i_{2,r}} = s_{2,r} X_{2, i_{2,r}} \in [\ell, b')$.

Next we let $\widetilde{X}_{pq} = s_p s_q X_{pq}$, $\widetilde{U}_{pq} = s_p s_q U_{pq}$, and $\widetilde{\epsilon}_p = s_p \epsilon_p$ on our selected labels, where $s_1 = s_2 = 1$. For any cross pair $(i_{1, r}, i_{2, s})$, Proposition~\ref{prop:sec6-triple}(a) applied to the reoriented type-$2$ pair $(2, i_{2, s})$ and label $i_{1, r}$ yields $\widetilde{X}_{i_{1, r}, i_{2, s}} > 0$ since $\widetilde{X}_{i_{1,r}, 2} > 0$. We also verify $\widetilde{U}_{i_{1,r}, i_{2,s}} \ge \ell > q - \delta$. If instead $\widetilde{U}_{i_{1,r}, i_{2,s}} < \ell$, then when we compare $(\widetilde{U}_{2, i_{1,r}}, \widetilde{U}_{i_{1,r}, i_{2,s}})$ against the reoriented type-$2$ pair $(2, i_{2,s})$ whose overlap is $\widetilde{X}_{2, i_{2,s}} \in [\ell, b')$, we would get $\widetilde{U}_{i_{1,r}, i_{2,s}} < \ell \le \widetilde{U}_{2, i_{1,r}}$. Those two entries would be unequal with minimum $\widetilde{U}_{i_{1,r}, i_{2,s}} < \ell \le \widetilde{X}_{2, i_{2,s}}$, in contradiction to~\eqref{eq:sec6-umin}. Since we scan labels in order on the common full-measure set, all label and sign choices are $\mathcal{R}$-measurable.

Here we let $B_{a, k} = k^{-1} \sum_{r=1}^k \widetilde{\epsilon}_{(a, i_{a, r})} \in [-1, 1]$ be the reoriented spin average. By~\eqref{eq:sec6-site-U} and $U = X$ on same-type off-diagonal pairs, almost surely on $A$ we have
\[
 \mathbb{E}\big[(B_{1, k} - B_{2, k})^2 \mid \mathcal{R}\big]
 \le \frac{2}{k} + 2\Big(1 - \frac{1}{k}\Big)(q + \delta) - 2(q - \delta)
 \le \frac{2}{k} + 4\delta .
\]
For any fixed degree $p \ge 1$ and accuracy $e > 0$ we choose $\delta > 0$ below the tolerance of~(P3) for both temperatures, and when we count ordered $p$-tuples with repeated indices we obtain almost surely on $A$ that
\[
 \big|\mathbb{E}[B_{a, k}^p \mid \mathcal{R}] - c_{a, p}(q)\big| \le e + \frac{p(p-1)}{k},
\]
where $c_{a, p}(q) = \mathbb{E}_{\mathrm{sc}}[m_a(q)^p]$ is the scalar Parisi moment at level $q$ from~\cite[\S9.1]{AL26}. Since $|x^p - y^p| \le p|x - y|$ on $[-1, 1]$, by conditional Cauchy--Schwarz we have
\[
 |c_{1, p}(q) - c_{2, p}(q)| \le 2e + \frac{2p(p-1)}{k} + p\sqrt{\frac{2}{k} + 4\delta}
\]
on the positive-probability event $A$. If we send $k \to \infty$, then $\delta \downarrow 0$, and then $e \downarrow 0$, we obtain $c_{1, p}(q) = c_{2, p}(q)$ for all $p \ge 1$, so $\operatorname{Law}(|m_1(q)|) = \operatorname{Law}(|m_2(q)|)$. By~\cite[Lemma~9.3]{AL26} that forces $\beta_1 = \beta_2$, which contradicts $\beta_1 < \beta_2$.

Thus $X_{12} = 0$ a.s.\ in any subsequential limit, and by exchangeability $X_{ij} = 0$ a.s.\ for all mixed-temperature pairs $(i, j)$. By compactness and boundedness we obtain $\mathbb{E}\langle ((J q^{12})_o)^2 \rangle \to 0$. By Corollary~\ref{cor:patch-S-chaos} and Proposition~\ref{prop:patch} we also get $U_{ij} = 0$ a.s.\ and $\mathbb{E}\langle ((S q^{12})_o)^2 \rangle \to 0$ along every subsequence, and therefore along the full sequence.
\end{proof}

\end{document}